\documentclass[10pt]{article}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.1in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl,longtable,multicol}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An Integrality Gap Below 1.73 for the Bidirected Cut Relaxation of the Steiner Tree Problem},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{condition}[theorem]{Condition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\posb}[1]{\left(#1\right)_+}
\newcommand{\qb}{\bar q}
\newcommand{\xs}{x_*}
\newcommand{\Rt}{\mathcal{R}}
\newcommand{\Ds}{D_*}
\newcommand{\LC}{\mathcal{C}}
\newcommand{\LU}{\mathcal{U}}
\newcommand{\LW}{\mathcal{W}}
\newcommand{\G}[2]{\Gamma_{#1}[#2]}
\newcommand{\Ga}[3]{\Gamma^{#2}_{#1}[#3]}
\newcommand{\Gp}[2]{\Gamma^{+}_{#1}[#2]}
\newcommand{\bfl}{b_{\mathrm{fl}}}
\newcommand{\bmix}{b_{\mathrm{mix}}}
\newcommand{\bint}{\beta^{\mathrm{int}}}
\newcommand{\gmax}{\gamma_{\max}}
\newcommand{\dt}{\tilde\delta}
\newcommand{\Lg}{\mathsf{D}}
\newcommand{\Sh}{\mathsf{N}}
\newcommand{\Jfour}{J_4}
\newcommand{\mainfrac}{\frac{56765223603616009101619}{32812500000000000000000}}

\allowdisplaybreaks

\title{\Large\bfseries An Integrality Gap Below $1.73$ for the\\
Bidirected Cut Relaxation of the Steiner Tree Problem}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 90C27, 68W25; Secondary 05C05, 90C05. The accompanying standalone exact-arithmetic verifier (\texttt{verify\_bcr\_173.py}) is available at \url{https://github.com/Civitasmass/steiner-bcr-gap-173}.}\\
\normalsize Independent Researcher}
\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
The bidirected cut relaxation is a classical linear programming relaxation of the Steiner tree problem in undirected graphs. For decades the best known upper bound on its integrality gap was $2$. Byrka, Grandoni, and Traub lowered this to $1.9988$, and Paschmanns and Traub to $1.898$. We prove that for every finite instance with nonnegative edge costs the optimum Steiner tree costs at most $1.729987766967\ldots$ times the value of the relaxation, and hence that the integrality gap is below $1.73$.

The proof describes an instance by the profile of savings along a relative greedy sequence of contractions. It combines the cost of the greedy tree, a second tree bound obtained by rounding a linear program over components with at most four terminals, and a large family of lower bounds on the relaxation derived from directed cut growth. Each growth schedule is a layered ultrametric that prices every portion of the profile according to its saving. To certify such schedules we track the internal structure of the groups of terminals that jointly pay for edges, and we exclude collisions of several groups by averaging comparisons over the layers. The decisive ingredient in the transition between small and moderate savings is a one-sided averaging argument that exploits the history of a single group. The final combination of $103$ schedules is certified in exact rational arithmetic. We also prove two obstructions showing the limits of this approach, including that no combination within the present family of inequalities yields a factor below $1109/645\approx1.71938$.
\end{abstract}

\section{Introduction and technical overview}\label{sec:intro}

In the Steiner tree problem one is given an undirected graph with nonnegative edge costs and a set $R$ of terminals, and one seeks a cheapest connected subgraph containing $R$~\cite{HRW92}. The problem is APX-hard~\cite{CC08}. A minimum spanning tree in the metric closure on the terminals is a $2$-approximation~\cite{KMB81}, and a long line of work~\cite{Zel93,Zel96,KZ97,HP99,PS00,RZ05} led to the factor $\ln4+\varepsilon$ via hypergraphic relaxations over components~\cite{CKP10,GORZ12,BGRS13,TZ25}, while a recent preprint of Li, Zeng, Zhang, and Zhang~\cite{LZZZ26} reports a $1.288$-approximation via a set partitioning LP; all of these strong relaxations have exponentially many variables.

\subsection{The integrality gap of the bidirected cut relaxation}

The \emph{bidirected cut relaxation} (BCR) is the most prominent compact alternative. Every edge is replaced by two opposite arcs of the same cost, a root terminal is fixed, and one buys fractional arc capacities so that every cut separating some terminal from the root carries at least one unit. The relaxation goes back to the work of Edmonds and Fulkerson on branchings~\cite{Edm67,Ful74}, which shows that it is exact when every vertex is a terminal, and it underlies Wong's dual ascent method~\cite{Wong84}. Its value does not depend on the root, and several other formulations are equivalent to it~\cite{GM93}.

Determining the integrality gap of BCR, the supremum of the ratio between the optimum $\OPT$ and the relaxation value $B$, is a question that has been open for about three decades. The undirected cut relaxation has gap exactly $2$~\cite{AKR95,GW95}, and the same upper bound of $2$ for BCR follows because a terminal spanning tree costs at most $2B$. For special classes better bounds were found: on quasi-bipartite instances Rajagopalan and Vazirani~\cite{RV99} proved $3/2$ and Chakrabarty, Devanur, and Vazirani~\cite{CDV11} proved $4/3$; Feldmann, K\"onemann, Olver, and Sanit\`a~\cite{FKOS16} later showed that BCR coincides with the hypergraphic relaxation on quasi-bipartite and even Steiner-claw-free instances (those with no Steiner vertex having three Steiner neighbors), which transfers the bounds $73/60$ for quasi-bipartite instances~\cite{GORZ12} and $991/732$ for Steiner-claw-free instances~\cite{HJS26}. On the lower side, the known gaps rose from $8/7$ (see~\cite{KPT11}) to $36/31$~\cite{BGRS13} and $6/5$~\cite{Vic20}; recent preprints report certified lower bounds of $1.22291$~\cite{Vats26} and $1.22809$~\cite{Chiang26}, and our companion paper~\cite{Qian27bcra2} raises this to above $1.24287496$.

For general graphs the bound of $2$ stood until Byrka, Grandoni, and Traub~\cite{BGT24,BGT26} proved $1.9988$ by a directed analogue of moat growing. Paschmanns and Traub~\cite{PT26} gave a sharper analysis of this approach and obtained $1.898$. They also showed that the gap is at most $12/7$ on instances where a terminal spanning tree is optimal (and likewise for the ratio $H_\infty/B$ between the hypergraphic relaxation and BCR), and that no dual solution in their class of merge-plan-based growth procedures certifies a smaller factor on such instances; in our companion paper~\cite{Qian27bcra2}, cross-height symmetric-decay pricing brings both bounds below $12/7$ and indeed below $\pi/2$ (to less than $1.56816654$). A generalization of BCR to Steiner forest was studied in~\cite{BGTF26}, and recent preprints~\cite{LA26,ABL26} report integrality gaps below $2$ for Steiner forest as well.

\subsection{Results}

\begin{theorem}\label{thm:main}
For every finite undirected Steiner tree instance with nonnegative edge costs, let $B$ be the optimum value of the bidirected cut relaxation and $\OPT$ the minimum cost of a Steiner tree. Then
\[
  \OPT\ \le\ \mainfrac\,B\ =\ 1.729987766967\ldots\,B .
\]
In particular $\OPT<\tfrac{173}{100}B$ whenever $B>0$.
\end{theorem}

The result is existential. Like the analysis in~\cite{PT26}, it uses a greedy procedure over all subsets of terminals, and we do not address its running time. The numerical part of the proof is a finite certificate checked in exact rational arithmetic by a short standalone program.

We complement Theorem~\ref{thm:main} with two obstructions that measure how far the method can go.
\begin{itemize}
\item Every growth schedule admissible in our framework has its leading coefficient at most $7/12$, and even an idealized version of the framework in which all costs of averaging vanish cannot prove a factor below $1109/645=1.7193798\ldots$ (Theorem~\ref{thm:obstr1}).
\item The static cut constructions that we use to convert four-terminal prices into dual solutions obey the trade-off $4\mathsf S\le2\mathsf R+\mathsf K$ among their scale, price, and radius parameters; for schemes that exclude a fourth active tip using only the lower bound $U_i\ge(\mathsf S/\mathsf R)\dist_i$ on stops, we have $\mathsf K/\mathsf S\ge8/5$, and our parameters $(\mathsf S,\mathsf K,\mathsf R)=(5,8,6)$ attain the smallest ratio $\mathsf K/\mathsf S$ in that class and the largest floor $5/12$ at that ratio (Theorem~\ref{thm:obstr3}).
\end{itemize}

\subsection{Technical overview}

\paragraph{A common currency: the savings profile.}
Write $M$ for the cost of a terminal spanning tree. Contracting a set of terminals reduces $M$ by some amount $m$, the \emph{drop}. If connecting that set costs $(1-x)m$, the contraction has \emph{saving} $x\in(0,1/2]$. Running the relative greedy algorithm~\cite{Zel96} over all terminal sets decomposes $M$ into pieces $(x,m)$ and produces a tree of cost $\sum(1-x)m$. Every inequality we prove has the form $\OPT\le\alpha B+\sum f(x)\,m$ or $B\ge\sum\beta(x)\,m$. A weighted sum of such inequalities in which the coefficients of $m$ cancel at every $x$ bounds $\OPT/B$.

The analyses of~\cite{BGT24,PT26} organize each dual construction around a single threshold on the saving. We instead let one construction price the entire profile simultaneously, with coefficients that vary along $x$, and we add a second upper bound on $\OPT$ of a different shape.

\paragraph{A second tree bound.}
After performing the greedy contractions with saving above $1/7$, we consider a linear program that fractionally connects the remaining terminals with components on at most four terminals. Its dual yields an ultrametric $Y$ on the terminals whose value $\Jfour$ equals the optimum of the program and which is dominated by connection costs on sets of at most four terminals. A rounding argument in the language of subspace arrangements, which controls the cost of completing a partial solution, gives a tree of cost at most $(3\Jfour+4M')/7$, where $M'$ is the remaining spanning tree cost. To relate $\Jfour$ to $B$ we build a dual packing from a \emph{prefix-stop map}: each point of the graph is sent to a union of paths in the hierarchy tree of $Y$, each path descending toward one terminal and stopping at a height comparable to the distance from that terminal. The outcome is $\OPT\le\tfrac{24}{35}B+\sum\bigl[\tfrac47-(x-\tfrac17)_+\bigr]m$, which is much flatter in $x$ than the greedy bound.

\paragraph{Layered growth schedules.}
For each threshold $g$, the contractions with saving above $g$ define a bottleneck ultrametric $D_g$ on the terminals with the property that connecting any set costs at least $1-g$ times its spanning tree weight under $D_g$. A \emph{growth plan} fixes thresholds $g_0<\cdots<g_n$ and denominators $A=L_0\le\cdots\le L_n$ and forms the ultrametric $p=\max_iD_{g_i}/L_i$. Its value is at least $\sum m/L_{i(x)}$, so mass with saving $x$ is credited at rate $1/L_{i(x)}$. We then run directed cut growth in which two groups of terminals merge at the time given by $p$. If no group ever reaches a foreign terminal, the growth produces a dual packing of that value.

The difficulty is that $p$ itself need not be dominated by connection costs: only the individual layers $D_{g_i}$ carry such a guarantee, and guarantees at later layers are weaker.

\paragraph{Anchors and credit.}
In directed growth several groups may pay jointly for an edge, so the frontier advances faster than time. Following~\cite{PT26}, we show that all paths stay \emph{safe}, meaning that at most two groups pay for any segment. The witness for a point reached at time $t$ is an \emph{anchor}: a set of terminals whose nearest member may lie up to an \emph{excess} $e$ beyond distance $t$. An anchor with positive excess was formed when two groups paid together, and it therefore contains terminals on both sides of some split. Comparing the cost of a connector through several anchors with the value that a layer assigns to them, the internal structure of an anchor earns \emph{credit} proportional to $e$. Early layers offer large value on the links between anchors; later layers reveal more internal structure. We balance the two by averaging each comparison over a probability distribution on layers, and we prove by induction that the averaged credit is at least a prescribed multiple of the excess.

\paragraph{Collisions of forks.}
The critical configuration arises when three groups arrive at one point and two of them arrive along paths that were themselves accelerated by an earlier meeting. Each such arrival is witnessed by a \emph{fork} consisting of two anchors. The cost of connecting three of the four anchors grows with the \emph{slack} between the meeting time and the arrival time, and this slack is controlled only up to half the excess of the fork. We give four tests, each certifying at a given layer that such a collision is impossible. They differ in how they pay for the excess: by light averaging, by heavy averaging that cancels all excesses, or by inspecting the history of one anchor.

\paragraph{One-sided last-split averaging.}
The balanced averaged test randomizes between the two available triples of anchors and must cancel the excess of both forks. This forces an average tail weight of $5/2$ on later layers, which is expensive in the middle range of savings. The \emph{one-sided} test (Theorem~\ref{thm:onesided}) lowers this weight by exploiting an asymmetry. One anchor of the short fork (which is retained with probability $1-\tau>1/2$ and evaluated with the smaller multiplier $b_2$) appears in both triples and collects credit twice. The other appears once but can be charged without any cap on height. For that anchor we look at its \emph{last split}, the layer at which its two constituent groups separate. If the split is early, the anchor earns a bonus that covers the missing credit. If the split is late, a separate comparison at that layer caps the anchor's excess. Either way the tail weight drops strictly below $5/2$. In every certified plan this test takes over in the transition band of savings between roughly $0.045$ and $0.085$, where it outperforms both the lightly averaged tests and balanced averaging. Raising the admissible thresholds in this band lifts the coefficients of the plans precisely where the combination is tight, and this is how the certified factor passes below $1.73$.

\paragraph{Combination.}
We combine $103$ plans, comprising $479{,}032$ layers, with $15$ simple static bounds. Between consecutive breakpoints the residual coefficient is convex, so checking both one-sided limits at every breakpoint certifies the bound for all real savings.

\subsection{Organization}
Section~\ref{sec:prelim} introduces the greedy sequence and layered ultrametrics. Section~\ref{sec:four} derives the four-terminal bound, with two ingredients deferred to Appendices~\ref{app:pricing} and~\ref{app:static}. Sections~\ref{sec:growth}--\ref{sec:tests} prove the growth inequality. Section~\ref{sec:cert} assembles the certificate, Section~\ref{sec:obstr} proves the obstructions, and Section~\ref{sec:concl} concludes.

\section{Preliminaries and the greedy purchase sequence}\label{sec:prelim}

\subsection{The relaxation and its dual}

An instance of the Steiner tree problem consists of a finite undirected graph with nonnegative edge costs and a set $R$ of \emph{terminals}. We write $\OPT$ for the minimum cost of a connected subgraph containing $R$.

Fix a root terminal $o\in R$ and replace each edge by two oppositely directed arcs, each carrying the cost of the edge. The \emph{bidirected cut relaxation} asks for nonnegative arc capacities of minimum total cost such that every vertex set $U$ with $U\cap R\ne\varnothing$ and $o\notin U$ has outgoing capacity at least one. Its optimum value is denoted $B$; it does not depend on the choice of $o$~\cite{GM93}. We use only the following consequence of weak duality: if nonnegative weights are assigned to such sets $U$ so that, for every arc, the total weight of the sets that the arc leaves is at most the arc's cost, then the sum of all weights is at most $B$. Such an assignment is a \emph{dual packing}.

\paragraph{Standing reductions.}
We assume that all terminals lie in one connected component, since otherwise the relaxation is infeasible and there is no Steiner tree. Other components are discarded, and edges of cost zero are contracted. Cuts of the contracted graph lift to cuts of the original graph and trees expand, both at no extra cost. If at most one terminal remains, then $\OPT=B=0$. Edge costs need not satisfy the triangle inequality, because actual edge and walk lengths are used only as upper bounds on connector costs, and no restriction is placed on the degree of Steiner vertices.

We regard the graph as a metric graph whose edges are filled in as intervals, and we write $\dist$ for shortest-path distance. For a nonempty set $S$ of terminals, $c(S)$ is the minimum cost of a connected subgraph containing $S$ (a \emph{connector}), and $c(S,v)$ is the minimum cost when the point $v$ must also be included. Subdividing edges changes none of these costs, since nonterminal leaves can be pruned and subdivision vertices of degree two suppressed. Throughout, $(z)_+=\max(z,0)$.

\subsection{Ultrametrics and their values}

An \emph{ultrametric} on $R$ is a symmetric function $D\ge 0$ with $D(u,u)=0$ satisfying the strong triangle inequality $D(u,w)\le\max\{D(u,v),D(v,w)\}$. Distinct terminals may have distance zero. The pointwise maximum of finitely many ultrametrics is again an ultrametric. For a nonempty $S\subseteq R$, let $V_D(S)$ be the weight of a minimum spanning tree of $S$ under $D$, and let $\diam_D S$ be the largest distance in $S$.

\begin{lemma}[Counting classes]\label{lem:count}
For every ultrametric $D$ and nonempty $S\subseteq R$,
\[
  V_D(S)=\int_0^\infty \bigl(\#\{\text{classes of the relation } D\le z \text{ meeting } S\}-1\bigr)\,dz .
\]
\end{lemma}

\begin{proof}
Kruskal's algorithm, processing pairs in increasing order of $D$, has joined exactly the pairs with $D\le z$ after considering all pairs of that weight, and this relation restricts exactly to $S$. An edge of weight $w$ contributes to the integrand on $[0,w)$.
\end{proof}

We say that $X$ and $Y$ are \emph{separated through $t$} in $D$ if $D(x,y)\ge t$ for all $x\in X$ and $y\in Y$.

\begin{lemma}[Separation increment]\label{lem:sep}
If $\diam_D X<t$ and $X,Y$ are nonempty and separated through $t$ in $D$, then
\begin{equation}\label{eq:sep}
  V_D(X\cup Y)\ \ge\ V_D(X)+V_D(Y)+t .
\end{equation}
\end{lemma}

\begin{proof}
For $z<t$ the classes meeting $X$ and $Y$ are disjoint, so the integrand for $X\cup Y$ exceeds the sum of the two integrands by one. For $z\ge t$ the set $X$ meets a single class, its own integrand vanishes, and the integrand for the union is at least that for $Y$.
\end{proof}

\subsection{Bottleneck distances and the greedy sequence}

The \emph{bottleneck ultrametric} $\Ds(u,v)$ is the least possible value of the longest step on a chain of terminals from $u$ to $v$, where each step is measured by $\dist$. Concatenating chains proves the strong triangle inequality, and $V_{\Ds}(R)=M$ is the cost of a minimum spanning tree in the metric closure on the terminals.

A family of \emph{free joins} identifies prescribed sets of terminals at zero cost. Adding these zero-cost steps to the chains gives a new bottleneck ultrametric $D\le\Ds$. Its threshold partitions agree with those of the metric on the quotient graph, because a path in the quotient splits into original paths between free joins. Joining a further set $S$ for free decreases the current spanning tree cost by exactly $V_D(S)$, the \emph{drop} of $S$: at each threshold the number of classes falls by the number of classes meeting $S$, less one. Additional earlier joins can only coarsen the partitions and therefore can only decrease the drop of $S$.

\paragraph{The greedy sequence.}
Consider as candidates all sets $S\subseteq R$ with $|S|\ge 2$. Repeatedly select a candidate minimizing the ratio $c(S)/V_D(S)$ of its \emph{original} connector cost to its positive current drop, breaking ties by a fixed rule. If this ratio is below one, buy a minimum connector for $S$ and join $S$ for free. Otherwise stop and complete the solution by a minimum spanning tree of the quotient. For each purchase let $m$ be its drop and $1-x$ its ratio; we call $x\in(0,1/2]$ the \emph{saving}. Record the weight of the final spanning tree as mass $m$ at $x=0$, so that $\sum m=M$. All sums $\sum(\cdots)m$ below range over this fixed finite list of pairs $(x,m)$. For $g\in[0,1/2]$, let $D_g$ be the bottleneck ultrametric obtained from exactly the purchases with $x>g$.

\begin{lemma}[Greedy sequence]\label{lem:greedy}
The ratios of successive purchases are nondecreasing and lie in $[1/2,1)$. Moreover, for every $g\in[0,1/2]$ and every nonempty $S\subseteq R$,
\begin{equation}\label{eq:greedy}
  \OPT\le\sum(1-x)\,m,\qquad V_{D_g}(R)=\sum_{x\le g}m,\qquad c(S)\ge(1-g)\,V_{D_g}(S).
\end{equation}
\end{lemma}

\begin{proof}
Since drops are nonincreasing along the sequence, the minimum ratio is nondecreasing. Doubling the edges of a minimum connector for $S$ and shortcutting gives a closed walk through $S$ of length at most $2c(S)$, so $V_{\Ds}(S)\le 2c(S)$ and every ratio is at least $1/2$. The bought connectors together with the lifted edges of the final spanning tree connect $R$ at cost $\sum(1-x)m$, which gives the first claim. The second claim holds because each purchase with $x>g$ removed exactly its drop $m$ from $M$. For the third, consider the state after all purchases with $x>g$. Every candidate with positive drop then has ratio at least $1-g$, either because the next purchase has saving at most $g$ or because the sequence has stopped with all ratios at least one.
\end{proof}

This is the relative greedy algorithm of Zelikovsky~\cite{Zel96}, applied to all terminal sets, as also used by Paschmanns and Traub~\cite{PT26}. We use it only as an analytical device, so the exponential number of candidates is immaterial.

\subsection{Layered ultrametrics}

\begin{lemma}[Refinement count]\label{lem:refine}
Let two partitions of a finite set have $u$ and $v$ classes, and let their finest common coarsening have $w$ classes. Their common refinement has at least $u+v-w$ classes.
\end{lemma}

\begin{proof}
Form the bipartite graph whose vertices are the classes of the two partitions and whose edges are their nonempty intersections. It has $u+v$ vertices and $w$ connected components, hence at least $u+v-w$ edges.
\end{proof}

\begin{lemma}[Layered value]\label{lem:layer}
Let $0\le g_0<g_1<\cdots<g_n=1/2$ and let $0<L_0\le L_1\le\cdots\le L_n$. Then
\begin{equation}\label{eq:layer}
  V_{\max_i D_{g_i}/L_i}(R)\ \ge\ \sum\frac{m}{L_{i(x)}},\qquad i(x)=\min\{i:x\le g_i\}.
\end{equation}
\end{lemma}

\begin{proof}
At height $z$, the classes of $\max_{i\le j}D_{g_i}/L_i\le z$ form the common refinement of the classes of $D_{g_i}\le L_iz$ for $i\le j$. Add index $j\ge1$ to the maximum over $i<j$. The coarsening generated by the old partition and the partition for $D_{g_j}$ at $L_jz$ contains every free join used by $D_{g_{j-1}}$ (through the old partition) and every original step of length at most $L_jz$ (through the new one). Hence this coarsening has at most as many classes as $D_{g_{j-1}}$ at threshold $L_jz$. By Lemma~\ref{lem:refine}, the number of classes increases by at least the difference between the counts for $D_{g_j}$ and $D_{g_{j-1}}$ at $L_jz$. Integrating over $z$ and applying Lemma~\ref{lem:count} shows that the value increases by at least $\bigl(V_{D_{g_j}}(R)-V_{D_{g_{j-1}}}(R)\bigr)/L_j$. Summing over $j$, starting from $V_{D_{g_0}}(R)/L_0$, and using~\eqref{eq:greedy} gives~\eqref{eq:layer}. Note that $D_{1/2}=\Ds$.
\end{proof}

\section{The four-terminal tree bound and static cutoffs}\label{sec:four}

This section derives three families of inequalities from two auxiliary results whose proofs occupy Appendices~\ref{app:pricing} and~\ref{app:static}.

\begin{proposition}[Four-terminal pricing and rounding]\label{prop:pricing}
Consider any instance with terminal set $R'$, connector costs $c'$, and terminal spanning tree cost $M'$. There is an ultrametric $Y$ on $R'$ with value $\Jfour=V_Y(R')$ such that $V_Y(S)\le c'(S)$ whenever $2\le|S|\le4$, and there is a Steiner tree of cost at most $(3\Jfour+4M')/7$.
\end{proposition}

The ultrametric $Y$ is read off a laminar optimal dual of a linear program over components with at most four terminals, and the tree comes from a rounding of that program that controls the cost of completing the rounded solution.

\begin{proposition}[Prefix-stop map]\label{prop:static}
Let $p$ be an ultrametric on $R$ such that $c(S)\ge\tfrac85V_p(S)$ whenever $2\le|S|\le4$, and consider the hierarchy tree of $p$ with leaves at height $0$ and joins at height $p$. There are continuous, piecewise linear functions $U_i$ on the metric graph, one for each class $i$ of terminals at $p$-distance zero, with the following properties, where $\dist_i$ denotes the distance to class $i$.
\begin{enumerate}
\item[(i)] $\tfrac56\dist_i\le U_i\le\dist_i$, and each $U_i$ is $1$-Lipschitz.
\item[(ii)] Assign one coordinate to each edge of the hierarchy and let it record the length of the union, on that edge, of the paths descending from the top of the hierarchy toward each class $i$ and stopping at height $U_i$. Along every segment, the vector $z$ of coordinate changes satisfies $\max\bigl(\sum z^+,\ \sum(-z)^+\bigr)\le$ the length of the segment.
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:static} is Theorem~\ref{thm:static} applied to the rescaled ultrametric $p/5$. The asymmetric norm in (ii) is exactly the load that a family of superlevel cuts places on the two arcs of an edge.

\begin{lemma}[From coordinates to cuts]\label{lem:coords}
Suppose finitely many nonnegative functions on the vertices vanish at the root $o$, each attains its maximum at a terminal, and for every edge $\{u,v\}$ the sum of the positive parts of the differences from $u$ to $v$, in either direction, is at most the edge cost. Then the sum of the maxima is at most $B$.
\end{lemma}

\begin{proof}
For each function $f$ and each pair of consecutive values $s<s'$ that $f$ takes, assign weight $s'-s$ to the set $\{v:f(v)\ge s'\}$. This set contains a terminal and excludes $o$. The total weight leaving along the arc $(u,v)$ is the sum of $\pos{f(u)-f(v)}$ over all functions.
\end{proof}

\subsection{Lifting a quotient ultrametric}

\begin{lemma}[Lift]\label{lem:lift}
Let $Y$ be an ultrametric on $R$ with $V_Y(S)\le c(S)$ for $2\le|S|\le4$, and put $p=\tfrac58Y$ and $Q=\max(p,\tfrac5{12}\Ds)$. Then $B\ge V_Q(R)$.
\end{lemma}

\begin{proof}
The hypothesis of Proposition~\ref{prop:static} holds for $p$. For each terminal $i$, write $\delta_i=\dist(i,\cdot)$ and let $U_{[i]}$ be the stop of its zero class $[i]$ under $p$. Give $i$ the individual stop $\hat U_i=\max\{U_{[i]},\tfrac56\delta_i\}$. The minimum of $\hat U_i$ over $i\in[i]$ is again $U_{[i]}$.

Consider the prefix map on the hierarchy of $Q$ with stops $\hat U_i$. At a given point, order the terminals by increasing stop. The first terminal contributes the interval from the top of the hierarchy down to its stop, and each later terminal contributes the interval from its least $Q$-distance to an earlier terminal down to its stop, if that interval is nonempty. Suppose a later terminal $j$ makes a positive contribution, with least $Q$-distance $q_j=\min_iQ(i,j)$ to earlier terminals. For every earlier terminal $i$, both stops satisfy $\hat U_i\le\hat U_j<q_j\le Q(i,j)$, so $\Ds(i,j)\le\delta_i+\delta_j<\tfrac{12}5Q(i,j)$ and therefore $Q(i,j)=p(i,j)$. In particular $q_j=\min_ip(i,j)>0$, so $j$ is the first member of its class $[j]$ in the order, whence $\hat U_j=U_{[j]}$, and its contribution coincides with the contribution of $[j]$ in the map on $p$. The stop of the first terminal is likewise the smallest stop of the map on $p$.

On each piece where the order is fixed and all stops are affine, the moving tips lie on distinct hierarchy edges. The vector of tip speeds is therefore a subcollection of the tip speeds of the map on $p$, and the norm bound passes to subcollections because the norm equals $\max_J|\sum_{k\in J}z_k|$. If only the first tip moves, its individual Lipschitz bound suffices.

At a terminal $i$ we have $\hat U_i=0$, and every other stop satisfies $\hat U_j\ge\tfrac56\dist(i,j)\ge Q(i,j)$, so the map at $i$ is exactly the path from the top to $i$. Deleting the coordinates on the path to the root leaves coordinates that vanish at $o$ and attain their full length at a descendant terminal. Their total length is $V_Q(R)$, as one sees by inserting the root first. Lemma~\ref{lem:coords} completes the proof.
\end{proof}

\begin{corollary}\label{cor:lift}
In Lemma~\ref{lem:lift}, suppose $Y$ vanishes inside the classes of a family of free joins whose quotient has terminal spanning tree cost $M'$. Then
\[
  B\ \ge\ \tfrac58V_Y(R)+\tfrac5{12}(M-M').
\]
\end{corollary}

\begin{proof}
At height $z$, the coarsening generated by the classes of $p\le z$ and of $\tfrac5{12}\Ds\le z$ contains all free joins and all original steps of length at most $\tfrac{12}5z$. By Lemma~\ref{lem:refine}, adding the second layer increases the number of classes by at least the difference between the class counts of $\Ds$ and of the joined bottleneck ultrametric at $\tfrac{12}5z$. Integrate over $z$.
\end{proof}

\subsection{The three resulting inequalities}

\begin{lemma}[Four-terminal tree bound]\label{lem:four}
\begin{equation}\label{eq:four}
  \OPT\ \le\ \frac{24}{35}B+\sum\Bigl[\frac47-\posb{x-\tfrac17}\Bigr]m .
\end{equation}
\end{lemma}

\begin{proof}
Buy the prefix of the greedy sequence consisting of the purchases with $x>1/7$, and let $M'=\sum_{x\le1/7}m$ be the spanning tree cost of the resulting quotient. Apply Proposition~\ref{prop:pricing} to the quotient and lift $Y$ to $R$ by setting $Y=0$ inside joined classes. Every connector in the original graph projects to a connector in the quotient, so $V_Y(S)\le c(S)$ for $2\le|S|\le4$, and Corollary~\ref{cor:lift} gives $\Jfour\le\tfrac85B-\tfrac23(M-M')$. Expanding the rounded quotient tree and adding the cost of the prefix,
\[
  \OPT\le\sum_{x>1/7}(1-x)m+\tfrac37\Jfour+\tfrac47M'
  \le\tfrac{24}{35}B+\sum_{x\le1/7}\tfrac47m+\sum_{x>1/7}\bigl(1-x-\tfrac27\bigr)m,
\]
which is~\eqref{eq:four}.
\end{proof}

\begin{remark}
With a general cutoff $g$ in place of $1/7$, the coefficient of $m$ is $4/7$ for $x\le g$ and $5/7-x$ for $x>g$. The choice $g=1/7$ attains the smaller of the two at every saving, so no mixture of cutoffs strengthens~\eqref{eq:four}.
\end{remark}

\begin{lemma}[Static cutoffs]\label{lem:static}
For every $g\in[0,1/3]$,
\begin{equation}\label{eq:static}
  B\ \ge\ \sum\beta^{\mathrm{st}}_g(x)\,m,\qquad
  \beta^{\mathrm{st}}_g(x)=\begin{cases}\tfrac58(1-g),&x\le g,\\ \tfrac5{12},&x>g.\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The ultrametric $Y=(1-g)D_g$ satisfies the hypothesis of Lemma~\ref{lem:lift} by~\eqref{eq:greedy}. Apply Corollary~\ref{cor:lift} with the free joins of $D_g$, for which $V_Y(R)=(1-g)M'$ and $M'=\sum_{x\le g}m$.
\end{proof}

\begin{lemma}[Classical bound]\label{lem:two}
$M=\sum m\le 2B$.
\end{lemma}

\begin{proof}
Use the prefix map on the hierarchy of $\Ds/2$ with each stop equal to the distance to the corresponding terminal. By the triangle inequality, two terminals cannot both have stops strictly below half their bottleneck distance, so at most one tip moves at a time, with speed at most one. The final paragraph of the proof of Lemma~\ref{lem:lift} then gives $B\ge V_{\Ds/2}(R)=M/2$.
\end{proof}

\section{Growth plans and directed cut growth}\label{sec:growth}

Sections~\ref{sec:growth}--\ref{sec:tests} prove a family of lower bounds on $B$ of the form $B\ge\sum\beta(x)m$, where the coefficient $\beta(x)$ is large for small savings and decreases as the saving grows. Each such bound comes from a \emph{growth plan}: a finite list of numerical parameters that determines a layered ultrametric on the terminals and the bookkeeping used to certify that directed cut growth along this ultrametric succeeds.

\subsection{Parameters of a plan}

A plan specifies \emph{primary levels} $i=0,\dots,h$ with thresholds $0\le g_0<g_1<\cdots<g_h<1/2$ and strictly increasing denominators $A=L_0<L_1<\cdots<L_h$. Write
\[
  d_i=1-\tfrac{L_i}2,\qquad d=d_0=1-\tfrac A2,\qquad k=A(1-g_h),\qquad a_j=A(1-g_j).
\]
The quantity $d_i$ is the slack, per unit of price, between the time at which two parts of the growth may meet and half their guaranteed distance; it is negative when $L_i>2$. The plan also fixes a cap $\qb$ on contact slack, a coverage factor $H$, a discount $\xi$ on ordinary credit, and two multipliers $\bfl\le\bmix$. Put $\xs=1-(1+2\qb)/A$ and $N_0=3\qb-2d$.

\begin{condition}[Global conditions]\label{cond:global}
\begin{gather*}
  0<d\le\qb<1/3,\qquad \qb\le2d,\qquad 1<H<2,\qquad L_h<2H,\qquad g_h<\xs<1/2,\\
  k>1+2\qb,\qquad k\ge4/3,\qquad k\ge1+d,\qquad 3k\ge4+2d,\\
  1/2<\xi<1,\qquad 1/\xi<\bfl\le\bmix\le3/2 .
\end{gather*}
\end{condition}

\subsection{The rate test}

Credit rates, introduced in Section~\ref{sec:anchors}, are limited by the available price surplus $K$. For a rate $\gamma\ge0$ and a real number $K$, the \emph{rate test} $\Rt(\gamma,K)$ holds if
\begin{equation}\label{eq:ratetest}
  K\ge\gamma\qb\qquad\text{or}\qquad\Bigl[\gamma>2\ \text{ and }\ K\ge\Phi(\gamma)\Bigr],\qquad
  \Phi(\gamma)=\gamma\Bigl(d+\frac{3(\qb-d)}{2\gamma-1}\Bigr).
\end{equation}
The shape of $\Phi$ is dictated by the projection estimate of Section~\ref{sec:above}.

\begin{lemma}\label{lem:rate}
On $[2,\infty)$ the function $\Phi$ is strictly increasing and convex, with $\Phi(2)=2\qb$. Consequently, if $\Rt(\gamma,K)$ holds, then $\Rt(\gamma',K')$ holds for all $0\le\gamma'\le\gamma$ and $K'\ge K$. The largest admissible rate is $\gmax(K)=K/\qb$ for $0\le K\le2\qb$ and $\gmax(K)=\Phi^{-1}(K)$ for $K>2\qb$, where $\Phi^{-1}(K)$ is the larger root of
\[
  2d\gamma^2+(3\qb-4d-2K)\gamma+K=0 .
\]
\end{lemma}

\begin{proof}
For $\gamma\ge2$, using $\qb-d\le d$,
\[
  \Phi'(\gamma)=d-\frac{3(\qb-d)}{(2\gamma-1)^2}\ge d-\frac d3=\frac{2d}3>0,\qquad
  \Phi''(\gamma)=\frac{12(\qb-d)}{(2\gamma-1)^3}\ge0 .
\]
Also $\Phi(2)=2d+2(\qb-d)=2\qb$, and $\Phi(\gamma)\le\gamma\qb$ for $\gamma\ge2$. If the second alternative of~\eqref{eq:ratetest} holds, then $K\ge\Phi(\gamma)>2\qb$, so every $\gamma'\le2$ passes the first alternative and every $\gamma'\in(2,\gamma]$ passes the second. Clearing the denominator $2\gamma-1$ in $\Phi(\gamma)=K$ gives the quadratic.
\end{proof}

\subsection{The coefficient function}

For $x\in[g_h,\xs]$ let $\gamma(x)=\Phi^{-1}\bigl(A(1-x)-1\bigr)\ge2$; this is defined because $A(1-\xs)-1=2\qb=\Phi(2)$. Define
\begin{equation}\label{eq:bint}
  \bint(x)=\frac12-\frac{x}{2(\gamma(x)+1)}
\end{equation}
and the coefficient of the plan,
\begin{equation}\label{eq:beta}
  \beta(x)=\begin{cases}
    1/L_i,\quad i=\min\{j:x\le g_j\},&x\le g_h,\\
    \bint(x),&g_h<x\le\xs,\\
    1/(2H),&x>\xs .
  \end{cases}
\end{equation}

\begin{condition}[Intermediate block]\label{cond:inter}
$\bint(g_h)\le1/L_h$ and $\bint(\xs)=\tfrac12-\tfrac{\xs}6\ge1/(2H)$.
\end{condition}

\begin{lemma}[Monotonicity and concavity]\label{lem:concave}
Under Conditions~\ref{cond:global} and~\ref{cond:inter}, $\bint$ is strictly decreasing and strictly concave on $[g_h,\xs]$, and $\beta$ is nonincreasing on $[0,1/2]$.
\end{lemma}

\begin{proof}
Let $\psi(x)=\gamma(x)+1$. Since $\Phi'>0$ and $\Phi''\ge0$, the inverse satisfies $(\Phi^{-1})'>0$ and $(\Phi^{-1})''\le0$, so
\[
  \psi'(x)=-A(\Phi^{-1})'<0,\qquad \psi''(x)=A^2(\Phi^{-1})''\le0 .
\]
For $\chi(x)=x/\psi(x)$ we obtain
\[
  \chi'=\frac{\psi-x\psi'}{\psi^2}>0,\qquad
  \chi''=\frac{-x\psi''\psi-2\psi'(\psi-x\psi')}{\psi^3}>0 .
\]
Hence $\bint=\tfrac12-\tfrac12\chi$ is strictly decreasing and strictly concave. Condition~\ref{cond:inter} gives monotonicity of $\beta$ across $g_h$ and $\xs$, and monotonicity on $[0,g_h]$ follows from $L_0<\cdots<L_h$.
\end{proof}

The remaining conditions on a plan are local to its levels. They are stated where they are used: Conditions~\ref{cond:local} and~\ref{cond:threearm}, the projection and small-cutoff conditions (Conditions~\ref{cond:proj} and~\ref{cond:small}), the coverage condition~\eqref{eq:Hcond}, and one collision test per level from Section~\ref{sec:tests}. A plan satisfying all of them is \emph{admissible}.

\begin{theorem}[Growth inequality]\label{thm:growth}
Every admissible plan satisfies
\begin{equation}\label{eq:growth}
  B\ \ge\ \sum\beta(x)\,m .
\end{equation}
\end{theorem}

The proof of Theorem~\ref{thm:growth} occupies the rest of this section and Sections~\ref{sec:anchors}--\ref{sec:tests}.

\subsection{Prices}

After the primary block, insert as \emph{intermediate levels} $j=h+1,\dots,n-1$ all distinct savings $x\in(g_h,\xs]$ that carry positive mass in the greedy sequence, in increasing order, with $g_j=x$ and $L_j=1/\bint(x)$. Finish with the level $g_n=1/2$, $L_n=2H$. By Lemma~\ref{lem:concave} the denominators $L_0,\dots,L_n$ are nondecreasing, and $1/L_{i(x)}=\beta(x)$ for every saving $x$ of positive mass. Each intermediate level satisfies $a_j\ge1+2\qb$ and, writing $\gamma_j=\gamma(g_j)$,
\begin{equation}\label{eq:inter}
  (1-g_j)L_j+\gamma_j(L_j-2)=2,\qquad\text{that is,}\qquad L_j=\frac{2(\gamma_j+1)}{\gamma_j+1-g_j}.
\end{equation}
The argument of Section~\ref{sec:interclass} needs the left side of the first identity to be at least $2$, equivalently $L_j\ge2(\gamma_j+1)/(\gamma_j+1-g_j)$ or $1/L_j\le\bint(g_j)$; our choice attains equality.

Fix $0<\theta<1$ and set
\[
  D_j=\theta D_{g_j},\qquad p_j=\max_{i\le j}D_i/L_i,\qquad p=p_n .
\]
Both families are nondecreasing in $j$. By~\eqref{eq:greedy},
\begin{equation}\label{eq:strict}
  c(E)>(1-g_j)V_{D_j}(E)\qquad\text{whenever }V_{D_j}(E)>0 .
\end{equation}
Moreover $D_j\ge Ap_j$, because $D_j\ge D_i\ge A D_i/L_i$ for $i\le j$, and physical distances dominate every $D_j$. A pair of terminals is \emph{primary} if $p_h=p$ on that pair. We will prove $B\ge V_p(R)$. Letting $\theta\uparrow1$ and applying Lemma~\ref{lem:layer} then proves~\eqref{eq:growth}.

\subsection{Directed growth on a subdivision}

We follow the framework of directed dual growth with a prescribed merge schedule introduced by Byrka, Grandoni, and Traub~\cite{BGT24,BGT26} and developed by Paschmanns and Traub~\cite{PT26}, from whom we also take the notion of safe paths below.

At time $t>0$ the \emph{parts} are the classes of the relation $p<t$; at time $0$ they are the singletons. A part is active on an interval that excludes its positive creation time and includes the time at which it merges. The parts over all times form a laminar family, and we speak of ancestors and descendants accordingly, allowing equality unless we say strict.

Each active part, including the one containing the root, raises at unit rate the dual weight of the set of vertices reachable from it along tight arcs. An arc is tight once the charges accumulated on it equal its length, and tight arcs stay tight because reachable sets are closed under them. The process stops at the last merge. We will show that no active part ever reaches a terminal outside itself. Then at each time exactly one part contains the root, and integrating the number of remaining parts gives a dual packing of value $V_p(R)$.

To make payment arguments valid also for simultaneous events, we realize the process on a finite subdivision. On each original edge track two advances, one from each end. Until they meet, each advance grows at a rate equal to the number of active parts reaching its starting end, even if some of them also reach the other end. Afterwards the rate counts only parts reaching the starting end and missing the opposite end. An advance stops when it has traversed the whole edge. Reachability among original vertices uses completed traversals. Events are merges, meetings of advances, completions, and the end of the process; all simultaneous completions are closed before rates are recomputed. There are finitely many events. Cut every edge at the positions of both advances at every event, and bisect any final untouched middle interval.

This subdivision implements ordinary directed cut growth. An interior point can be entered only along a tight prefix from an endpoint. Before the advances meet, the head of the segment being charged cannot be reached from the opposite side during the charging interval. After they meet, the parts with access to that head from the other side are exactly those at the opposite endpoint. The advance rates are therefore the actual charges, and the following two properties hold.
\begin{enumerate}
\item[(G1)] Every charged direction of a segment is charged during a single time interval by a fixed collection of parts and becomes tight at the end of that interval.
\item[(G2)] As soon as both endpoints of a segment have been reached, one of its directions is tight.
\end{enumerate}
Restricting the grown sets to the original vertices gives a dual packing on the original graph, since an original arc leaving a restricted set contains at least one segment leaving the set in the same direction.

\subsection{Arrival times, payers, and safe paths}

For a fixed set $S$ of terminals let $T_S(v)$ be the first time at which $v$ is reachable from $S$ along tight arcs, whether or not $S$ is active, and let $F(v)=T_R(v)$ be the \emph{first time} of $v$. Unreached vertices have infinite times. Reachability at an event includes all newly tight arcs.

If both endpoints of a segment have finite first times, these times differ, because charging can begin only after one endpoint is reached. By (G2) the direction from the earlier to the later endpoint, the \emph{first direction}, becomes tight exactly at the later time. Its payers are the parts reaching the earlier endpoint just after its first time, and every terminal reaching the earlier endpoint at its first time reaches the later endpoint at its first time. We interpolate $F$ linearly along such segments.

A payer $S$ on the arc $(v,w)$ pays exactly on $(T_S(v),T_S(w)]$. If $S$ had reached $v$ before becoming active while $w$ was unreached, a descendant would have paid earlier, contrary to (G1); the end of the interval is forced by tightness. Distinct payers on the same segment, in either direction, are disjoint: payers of one direction are contemporaneous, a later ancestor of a payer already has access to the first tail and cannot pay in reverse, and a descendant cannot become active later. In particular, reverse charges can start only after the first direction is tight.

An \emph{active path} from $S$ to $v$ at time $t$ requires that $S$ be active at $t=T_S(v)$. It starts at a terminal of $S$, has nondecreasing $T_S$, and traverses each arc after it has become tight, that is, by the time $T_S$ at its head. Such paths exist: in a path tight at $t$, take the last vertex reached before $t$, replace the prefix recursively, keep the remaining suffix, and erase cycles. The starting terminal reaches each vertex of the path at the indicated time, so every prefix is an active path for the descendant containing the starting terminal at the prefix time, with the same arrival times.

\begin{definition}[Safety]
A step of an active path is \emph{safe} for $S$ if, up to the instant at which its arc becomes tight, at most two parts have paid on that segment in both directions combined and at most one of them is disjoint from $S$. A path is safe if all its steps are. Safety for a part implies safety for its ancestors.
\end{definition}

\subsection{Structure of the induction}

We proceed chronologically through the event times of the subdivision. At each time $t$ we
\begin{enumerate}
\item construct witnesses for all safe active paths arriving at $t$ (Section~\ref{sec:forks});
\item rule out the existence of a first unsafe active path at $t$ (Sections~\ref{sec:collide} and~\ref{sec:tests});
\item construct one anchor for each incoming first direction at every vertex with $F(v)=t$, and establish coverage and the intermediate classes there (Section~\ref{sec:construct}).
\end{enumerate}
Steps 1 and 2 use only anchors, coverage, and intermediate classes established strictly before $t$. At time $0$ only terminals are reached, and each is its own anchor. Section~\ref{sec:anchors} states the invariants that the induction maintains.

\section{Anchors, credit, and averaging laws}\label{sec:anchors}

\subsection{Anchors and credit}

\begin{definition}[Anchor]
An \emph{anchor} at a vertex $v$ with first time $m=F(v)$ is a nonempty set $X$ of terminals, all reaching $v$ by time $m$, together with a number $e_X\ge0$, its \emph{excess}, such that $\dist(X,v)\le m+e_X$.
\end{definition}

The excess measures how much farther the nearest terminal of $X$ may be than the elapsed time. In exchange, an anchor with positive excess carries internal structure that can be charged against~\eqref{eq:strict}. For a level $j$, the \emph{ordinary credit} of the anchor is
\begin{equation}\label{eq:credit}
  \G{j}{X}=\max_{\varnothing\ne U\subseteq X}\bigl\{m+(1-g_j)A\,V_{p_j}(U)-c(U,v)\bigr\}.
\end{equation}
For a cutoff $\alpha\in[0,\infty]$, the \emph{clipped credit} $\Ga{j}{\alpha}{X}$ is defined by the same formula with the ultrametric $Ap_j$ replaced by $\min(D_j,\alpha)$. The \emph{full credit} is $\Gp{j}{X}=\Ga{j}{\infty}{X}$. Taking $U$ to be a nearest representative shows that all three credits are at least $-e_X$. The anchor point and time are implicit in the bracket notation.

\subsection{Laws over the primary levels}

A single level rarely provides both a large price surplus and a large credit. We therefore average comparisons over probability distributions on the primary levels, called \emph{laws}. A law \emph{starting at} $i$ is supported on $\{i,\dots,h\}$ and is specified by its tail $\Prob(j\ge l)$ for $i<l\le h$.

The plan chooses two positive nonincreasing sequences $w_i,v_i$ on the primary levels, with $w_{h+1}=v_{h+1}=0$, and defines the tail integrals
\[
  P_i=\sum_{l>i}w_l(g_l-g_{l-1}),\qquad J_i=\sum_{l>i}v_l(g_l-g_{l-1}).
\]
It also chooses, at each level, a local contact price $q_i\in[d,\qb]$ and rates $c_i,c_i^+,c'_i,c_i^*$. Set
\begin{align*}
  s_i&=1-g_i-P_i/w_i, & \sigma_i&=1-g_i-J_i/v_i,\\
  s_i^*&=1-g_i-(1+c_i^*)P_i, & h_i&=\frac{A(1-g_i-J_i)-1}{q_i+AJ_i},\\
  n_i&=1-g_i-(1+h_i)J_i, & r_i&=1-\frac{L_i(h_i+n_i)}{2(h_i+1)},\\
  R_i^0&=2-2r_i-L_is_i^* .
\end{align*}
By construction $An_i-1=q_ih_i$. Table~\ref{tab:laws} lists the laws. Each law places mass equal to the drop of its tail on every $l>i$ and the remaining mass on $i$; for instance $\LU_i$ places $\tfrac32(w_l-w_{l+1})$ on $l>i$ and $1-\tfrac32w_{i+1}$ on $i$. Summing successive differences shows that the mean of $1-g_j$ is as tabulated. Conditioning any law built from $w$ on $j\ge l>i$ gives $\LC_l$, and conditioning any law built from $v$ gives $\LC'_l$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
Law & Tail $\Prob(j\ge l)$ & Mean of $1-g_j$ & Ordinary rate & Clipped rate\\
\midrule
$\LC_i^*$ & $(1+c_i^*)w_l$ & $s_i^*$ & $c_i^*$ & ---\\
$\LC_i$ & $w_l/w_i$ & $s_i$ & $c_i$ & ---\\
$\LU_i$ & $\tfrac32w_l$ & $1-g_i-\tfrac32P_i$ & $1/2$ & ---\\
$\LC'_i$ & $v_l/v_i$ & $\sigma_i$ & $c'_i$ & $c_i^+$\\
$\LW_i(b)$ & $bv_l$ & $1-g_i-bJ_i$ & $\xi b-1$ & $b-1$\\
\bottomrule
\end{tabular}
\caption{Laws starting at level $i$. The tail is given for $i<l\le h$.}\label{tab:laws}
\end{table}

\begin{condition}[Local conditions]\label{cond:local}
At every primary level $i$,
\begin{gather*}
  c_i>2,\qquad w_i(1+c_i)\le1,\qquad \Rt(c_i,As_i-1),\\
  c_i^+\ge1,\qquad v_i(1+c_i^+)\le1,\qquad \Rt(c_i^+,A\sigma_i-1),\\
  c'_i\ge1,\qquad v_i(1+c'_i)\le\xi,\qquad \Rt(c'_i,A\sigma_i-1),\qquad v_i\le1/4,\\
  h_i>2,\qquad (1+h_i)v_{i+1}\le1,\qquad d\le q_i\le\qb,\qquad \Rt(h_i,An_i-1),\\
  c_i^*>2,\qquad (1+c_i^*)w_{i+1}\le1,\qquad \Rt(c_i^*,As_i^*-1),\\
  0<r_i\le\qb,\qquad r_i\ge d_i,\qquad R_i^0\ge0 .
\end{gather*}
\end{condition}

\begin{condition}[Three-arm inequality]\label{cond:threearm}
At every primary level $i$, $\ (1-g_i-\tfrac32P_i)(A+L_i)\ge3+d$.
\end{condition}

These conditions ensure that all tails in Table~\ref{tab:laws} are probabilities; for $\LU_i$ note that $\tfrac32w_{i+1}\le(1+c_i^*)w_{i+1}\le1$, and for $\LW_i(b)$ each use requires $bv_{i+1}\le1$.

\subsection{Credit guarantees}

Call a cutoff $\alpha$ \emph{admissible} for an anchor $X$ at time $m$ if $\alpha\ge\max\{2m,A\diam_pX\}$. The induction maintains the following guarantees for every anchor $X$ and every primary level $i$.
\begin{enumerate}
\item[(C1)] \emph{Ordinary credit.} For each law in Table~\ref{tab:laws} with ordinary rate $\gamma$, $\E\,\G{j}{X}\ge\gamma e_X$.
\item[(C2)] \emph{Clipped credit.} For every admissible cutoff $\alpha$,
\begin{equation}\label{eq:clip}
  \E_{\LC'_i}\Ga{j}{\alpha}{X}\ge c_i^+e_X,\qquad \E_{\LW_i(b)}\Ga{j}{\alpha}{X}\ge(b-1)e_X .
\end{equation}
\item[(C3)] \emph{Small cutoffs.} If level $i$ uses the direct test of Section~\ref{sec:direct} with multiplier $b\in[1,3/2]$, then for every $\alpha\ge A\diam_pX$,
\begin{equation}\label{eq:small}
  \E_{\LW_i(b)}\Ga{j}{\alpha}{X}\ge(b-1)e_X-\ell(b)\pos{2m-\alpha},\qquad
  \ell(b)=\begin{cases}1/4,&b\ge\bmix,\\ b/(4\bmix),&b<\bmix.\end{cases}
\end{equation}
\item[(C4)] \emph{Intermediate credit.} For each intermediate level $j$, $\G{j}{X}\ge\gamma_je_X$.
\end{enumerate}
Guarantees (C1) and (C2) for $\LW_i(b)$ are claimed for $b=1+h_i$, for every $b\in[0,1+h_i]$, and for every $b>1+h_i$ used by a collision test at level $i$; in the last case the test requires $bv_{i+1}\le1$ and $\Rt(b-1,A(1-g_i-bJ_i)-1)$.

\begin{lemma}[Mixing]\label{lem:mix}
Let $0\le b\le b'$ and suppose $\LW_i(b')$ is a law. Then $\LW_i(b)=\vartheta\,\LW_i(b')+(1-\vartheta)\,\delta_i$ coordinatewise, where $\vartheta=b/b'$ and $\delta_i$ is the point mass at $i$. Consequently (C1) and (C2) for $\LW_i(b')$ imply (C1) and (C2) for $\LW_i(b)$, and (C3) for $b'=\bmix$ implies (C3) for every $b\in[1,\bmix)$.
\end{lemma}

\begin{proof}
The tails agree: $\vartheta b'v_l=bv_l$. Under $\delta_i$ every credit is at least $-e_X$. Hence the expected clipped credit under $\LW_i(b)$ is at least $\vartheta(b'-1)e_X-(1-\vartheta)e_X=(b-1)e_X$, and the expected ordinary credit is at least $\vartheta(\xi b'-1)e_X-(1-\vartheta)e_X=(\xi b-1)e_X$. For (C3) the loss term $\tfrac14\pos{2m-\alpha}$ is scaled by $\vartheta=b/\bmix$.
\end{proof}

It therefore suffices to prove (C1) and (C2) directly for $\LW_i(b)$ with $b\ge1+h_i$, and (C3) directly for $b\in[\bmix,3/2]$. In particular the possibly negative ordinary rate of a law with small $b$ never has to be established directly.

All guarantees hold for singleton anchors at time $0$, which have zero excess. Extending an anchor along a first-direction step whose length equals the increase in first time preserves every guarantee: the step is added to each connector, the excess is unchanged, the set of admissible cutoffs can only shrink, and the loss allowed in~\eqref{eq:small} at a fixed cutoff can only grow. Section~\ref{sec:construct} supplies one anchor for each incoming first direction, whose members reached the tail of that step at its first time and whose excess satisfies $e_X\le(H-1)m$.

Every anchor that is not a singleton was created at the end of a \emph{double suffix} associated with a primary level $l$, called the \emph{last split} of the anchor (Section~\ref{sec:construct}). For such anchors a further guarantee, the last-split bonus, is proved in Section~\ref{sec:bonus}.

\subsection{Coverage and intermediate classes}

The induction also maintains two geometric invariants.
\begin{enumerate}
\item[(I1)] $\dist(R,v)\le HF(v)$ at every reached point, including interior points of first-direction segments with $F$ interpolated linearly.
\item[(I2)] For each intermediate level $j$ and each vertex of positive first time $m$, all terminals reaching that vertex by time $m$ lie in a single class of the relation $D_j<L_jm$.
\end{enumerate}
More precisely, Section~\ref{sec:interclass} shows that the class propagates from the tail to the head of every first-direction step.

\begin{lemma}[Primarity]\label{lem:primary}
Let $s>0$ and consider a walk along segments whose first directions are already covered by (I1) and (I2) and on which $F\le s$. If two terminals joined by this walk satisfy $p\ge s$, then the pair is primary.
\end{lemma}

\begin{proof}
For each intermediate $j$, the classes of $D_j<L_js$ agree across every step of the walk regardless of orientation, so $D_j<L_js$ between the endpoints. The closed balls of radius $Hs$ around the terminals cover the walk, and a chain of intersecting balls gives $\Ds\le2Hs$, hence $D_n/(2H)<s$. Thus no level after $h$ attains the value $p\ge s$.
\end{proof}

\subsection{The comparison inequality}

All contradictions in the proof compare the cost of joining several anchors with the value that~\eqref{eq:strict} assigns to them.

\begin{lemma}[Comparison]\label{lem:compare}
Let several anchors be given, each at its own point and time, and let $j$ be a level. Choose in each anchor $X$ a subset attaining $\G{j}{X}$. Suppose that for all choices of nonempty subsets the value $V_{p_j}$ of their union exceeds the sum of their individual values by at least $\nu>0$. Then the length of any network joining the anchor points, plus the sum of the anchor times, strictly exceeds
\begin{equation}\label{eq:compare}
  (1-g_j)\bigl\{A\nu+(L_i-A)\nu_0\bigr\}+\sum_X\G{j}{X}.
\end{equation}
Here the term $(L_i-A)\nu_0$, the \emph{bonus}, is available when one prescribed separation through $\nu_0>0$ between two of the anchors is first attained in $p_i$ at a level $i\le j$. Without such a prescribed separation the bonus is omitted.
\end{lemma}

\begin{proof}
Joining the chosen connectors through the network gives a connector for the union. By~\eqref{eq:strict} and the definition of ordinary credit, it suffices to show $V_{D_j}(\text{union})\ge AV_{p_j}(\text{union})+(L_i-A)\nu_0$. Without the bonus this is $D_j\ge Ap_j$. With the bonus, take a pair realizing the prescribed separation. Its price $\pi\ge\nu_0$ in $p_j$ is attained at some level $i'\in[i,j]$, so its $D_j$-distance is at least $L_i\pi$. In a minimum spanning tree of the union under $D_j$, delete an edge of weight at least $L_i\pi$ on the path between the two terminals. Reinserting the pair at weight $\pi$ reconnects the tree, so the remaining edges have total $p_j$-weight at least $V_{p_j}-\pi$ and total $D_j$-weight at least $A(V_{p_j}-\pi)$. Adding $L_i\pi\ge A\pi+(L_i-A)\nu_0$ proves the claim.
\end{proof}

When several separations are prescribed, $i$ is the first level at which all of them hold in $p_i$, and at least one of them is newly attained there. If the internal diameters on both sides of a prescribed separation are below the requested height, then the separation holds or fails simultaneously for all cross pairs, and hence for arbitrary nonempty subsets. We use the bonus only in that situation. Larger credits than the ordinary ones are justified case by case by counting classes of $D_j$.

Because~\eqref{eq:compare} is strict, a weak reverse inequality, possibly after averaging over a law, yields a contradiction.

\begin{lemma}[Contact bound]\label{lem:contact}
Let $l$ be a primary level and $\pi>0$. Suppose two anchors $X,Y$ at a common point of time $m$ have internal $p$-diameters below $\pi$ and are separated through $L_l\pi$ in $D_l$. Put $e=e_X+e_Y$. Then
\begin{equation}\label{eq:contact}
  m>(1-r_l)\pi .
\end{equation}
Moreover, if $2m\le L_l\pi$, then $2m>L_ln_l\pi+h_le$. In all cases $L_l\pi\le2m+e$.
\end{lemma}

\begin{proof}
The last inequality compares the physical separation with the distances of nearest representatives. If $2m>L_l\pi$, then~\eqref{eq:contact} follows from $r_l\ge d_l$. Otherwise the cutoff $\alpha=L_l\pi$ is admissible for both anchors. For every primary $j\ge l$ we have $D_j\ge D_l$, so by class counting the union of the two chosen subsets has $D_j$-value at least the sum of their values clipped at $\alpha$, plus $\alpha$. Joining the connectors and averaging under $\LW_l(1+h_l)$ gives $2m>L_ln_l\pi+h_le$ by~\eqref{eq:clip}. Substituting $e\ge L_l\pi-2m$ yields $2(1+h_l)m>L_l(h_l+n_l)\pi$, which is~\eqref{eq:contact}.
\end{proof}

The hypotheses hold in particular when the two anchors have a common primary cross price $\pi$ that is first attained at level $l$.

\section{Witnesses on safe paths}\label{sec:forks}

\subsection{Simple witnesses and forks}

Consider an active path from a part $S$ arriving at $v$ at time $t$, and put $f=F(v)$.

\begin{definition}[Witness]
A \emph{witness} for this arrival is one of the following.
\begin{itemize}
\item A \emph{simple witness}: an anchor $X\subseteq S$ at $v$, with $f=t$.
\item A \emph{fork}: two anchors, the \emph{main arm} $X\subseteq S$ and the \emph{helper} $Y\subseteq R\setminus S$, at a common origin of first time $m<t$, such that all cross pairs between $X$ and $Y$ are primary, both arms have $p$-diameter below $t$, and there is a directed walk from the origin to $v$ whose arcs are tight by time $t$ in the direction from the origin to $v$, along which $F\le t$, and whose length is at most
\begin{equation}\label{eq:walk}
  2t+f-3m .
\end{equation}
\end{itemize}
\end{definition}

Both arms of a fork are anchors already constructed at the origin. We will also maintain that the helper lies in a single part at time $f$.

\begin{lemma}[Fork estimates]\label{lem:fork}
Let a fork arrive at time $t$ with origin time $m$, and put $\delta=t-m$ and $e=e_X+e_Y$.
\begin{enumerate}
\item[(i)] $m>(1-\qb)t$. In particular $f>0$.
\item[(ii)] $\delta\le dt+e/2$. If all cross distances satisfy $D_i\ge L_it$ for a primary level $i$, then $\delta\le d_it+e/2$.
\item[(iii)] In~\eqref{eq:compare}, the full fork contributes at most $t+f+\delta$ to the left side and a single arm contributes at most $f+2\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
The cross price is at least $t$ and is primary, so Lemma~\ref{lem:contact} at the level attaining it gives $m>(1-\qb)t$. Since the walk has nonnegative length, $f\ge3m-2t>(1-3\qb)t\ge0$. Part (ii) is the physical separation $At\le2m+e$, or $L_it\le2m+e$. Part (iii) adds~\eqref{eq:walk} to two copies or one copy of $m$.
\end{proof}

\subsection{The three-arm comparison}

\begin{lemma}[Three-arm comparison]\label{lem:three}
Consider several anchors and a list of prescribed separations, each between anchors whose diameters are below the requested height, and let $i$ be the first level at which $p_i$ satisfies all of them, with $i\le h$. Suppose that for every primary $j\ge i$ the increment in Lemma~\ref{lem:compare} is at least $T+u$ and every prescribed height is at least $u$, where $0<u\le T$. If the left side of~\eqref{eq:compare} is at most
\[
  (1+d)T+2u+e/2,
\]
where $e$ is the total excess of anchors included in the comparison, we have a contradiction.
\end{lemma}

\begin{proof}
Average~\eqref{eq:compare} over $\LU_i$ with $\nu=T+u$ and $\nu_0=u$. The ordinary rate $1/2$ cancels $e/2$. Writing $\bar s=1-g_i-\tfrac32P_i$, we need $\bar s(AT+L_iu)\ge(1+d)T+2u$. At $u=T$ this is Condition~\ref{cond:threearm}. At $u=0$ it follows from $A\bar s\ge k\ge1+d$, since $\bar s$ is an average of values $1-g_j\ge1-g_h$. Interpolate linearly in $u$.
\end{proof}

The lemma covers three simple arms meeting at the same time with no excess term. As a second example, suppose a new anchor at time $s$ is separated through $s$ in $p_h$ from both arms of an earlier fork that ends at the same point with $t=f=s$, and the new anchor lies in a part active at $s$. All three diameters are below $s$, and the lemma applies with $T=u=s$ at the first level separating the three arms through $s$: applying Lemma~\ref{lem:sep} first to the two fork arms ($+s$) and then to the new anchor ($+s$) gives increment at least $2s$, while Lemma~\ref{lem:fork}(ii)--(iii) bounds the left side of~\eqref{eq:compare} by $s+(2s+\delta)\le3s+ds+e/2$, where $e$ is the total excess of the three anchors. The same works if the new anchor lies in a part active at a larger time $T'\ge s$ and is separated from both arms through $T'$ in $p_h$, with diameter below $T'$: prescribe the two new separations through $T'$ and the separation inside the fork through $s$, and keep $T=u=s$ in the cost comparison; for every primary $j\ge i$, joining the two fork arms first by Lemma~\ref{lem:sep} adds $s$, and then adding the new anchor (using its diameter below $T'$) adds $T'\ge s$, so the increment is at least $s+T'\ge2s$ while every prescribed height is at least $s$.

\subsection{The helper lies in one part}

This argument uses the internal structure of anchors, which is established in Section~\ref{sec:construct} and is needed here only for anchors constructed earlier. We record the relevant facts.

\begin{remark}[Structure of a nonsingleton anchor]\label{rem:structure}
A nonsingleton anchor at time $m$ has a last double suffix ending at some time $u\le m$, followed by single steps of total length $m-u$. At time $u$ the anchor is the union of two sets lying in distinct parts, with common primary cross price $\pi\ge u$; both sets have diameter below $u$. Associated with this split are two earlier anchors $X',Y'$ at a common point of time $r\le s\le u$, joined by a walk of length at most $3(s-r)$ to the start of the double suffix, whose time is $s$. The double suffix has length $2(u-s)$. The anchors $X'$ and $Y'$ have diameters below $u$, have primary cross price $\pi$, and lie in the same respective parts at time $u$ as the two sets of the union, although one of them may use different representatives.
\end{remark}

\begin{lemma}\label{lem:onepart}
The helper of a fork arriving at time $t$ lies in a single part at time $f$.
\end{lemma}

\begin{proof}
Suppose the helper $Y$ meets two parts at time $f$. Then its last split has $\pi\ge f$, because each of its two constituent sets has diameter below $u\le\pi$. Apply Remark~\ref{rem:structure} and compare $X',Y'$ with the main arm $X$ at the origin of time $m$. The main arm is separated from both through $t$ in $p_h$: the contact of the fork is primary, and changing representatives within a part at time $u\le m<t$ preserves the separation. Prescribe these two separations through $t$ and the separation of $X',Y'$ through $\pi$. The first level $i$ satisfying them is primary. For $j\ge i$ the increment is at least $t+\pi$, by applying~\eqref{eq:sep} to $X',Y'$ and then adding $X$, and the bonus height is at least $\min(t,\pi)$.

Let $e'$ be the total excess of $X'$ and $Y'$. The left side of~\eqref{eq:compare} is at most
\[
  m+2r+3(s-r)+2(u-s)+(m-u)=2m+u+s-r\le2m+u+d\pi+e'/2,
\]
using $s\le u$ and $r\ge(1-d)\pi-e'/2$ from physical separation. Average over $\LU_i$ to cancel $e'/2$. If $\pi\le t$, then $3m\le2t+f\le2t+\pi$ and $u\le\pi$ bound the remaining cost by $\tfrac43t+(\tfrac53+d)\pi$. If $\pi\ge t$, it is at most $3t+d\pi\le\tfrac43\pi+(\tfrac53+d)t$, since $d<4/3$. In both cases, writing $M_1\ge M_2$ for the two heights, the cost is at most $\tfrac43M_1+(\tfrac53+d)M_2$. The mean $\bar s(AM_1+L_iM_2)$ covers this: at $M_2=0$ by $k\ge4/3$, at $M_2=M_1$ by Condition~\ref{cond:threearm}, and in between by linearity.
\end{proof}

\subsection{Constructing witnesses}

\begin{lemma}[Existence of witnesses]\label{lem:witness}
Every safe active path arriving at time $t$ has a witness with the properties stated above.
\end{lemma}

\begin{proof}
Let $z$ be the first vertex of the path that is reached from outside $S$ no later than from $S$, if there is one. Before $z$, the part $S$ is strictly ahead of all outsiders and therefore reaches each vertex at its first time. Both sides arrive at $z$ at time $F(z)$. Indeed, suppose the outside arrived strictly earlier. If the predecessor of $z$ has smaller first time, the arrival of $S$ there would propagate to $z$ at $F(z)$; if the predecessor has larger first time, the outside arrival would propagate back from $z$ to the predecessor. Either contradicts the choice of $z$. The path starts inside $S$. Beyond $z$ the outside remains no later than $S$, by tightness. If $z\ne v$, then $s=F(z)<t$, since the step leaving $z$ needs positive charging time after $s$.

On the suffix after $z$, every step satisfies
\begin{equation}\label{eq:suffix}
  \text{length}\le2\Delta T_S+\Delta F .
\end{equation}
No strict ancestor of $S$ is active by time $t$, so every payer is inside $S$ or disjoint from it. If $F$ increases, an outside part pays in the first direction. With one payer the length is $\Delta F$. With two payers, safety puts the other inside $S$, so $S$ reaches both endpoints at their first times and the length is $2\Delta F$. If $F$ decreases, an outside part paid in reverse from the endpoint of smaller first time, and safety allows only that payer and one forward payer inside $S$. The length is then $-\Delta F$ and $\Delta T_S$ is at least the length, because the forward payer starts no earlier than $S$ reaches the tail and stops when the arc is tight, which is when $S$ reaches the head. Summing~\eqref{eq:suffix} from $z$, where $T_S(z)=F(z)=s$, bounds the suffix length by $2t+f-3s$.

\emph{No proper $z$.} A path of length zero at time $0$ uses its singleton. Otherwise the tail of the last step was reached by $S$ at its first time, strictly before any outsider. By the observation above the head is also reached at its first time, which is later than that of the tail. The payers of the last step are inside $S$ and active at $t$, so $S$ is the only payer. Extend the anchor supplied for an incoming step at the tail (or the terminal itself if the tail is a terminal), whose members lie in $S$, keeping its excess. This is a simple witness.

\emph{Proper $z$.} Take an outside terminal reaching $z$ at time $s$ and an earlier witness for its part active at $s$.

If that witness has a helper meeting $S$, the helper lies inside $S$ by Lemma~\ref{lem:onepart} at time $s$. Swap the two arms of the earlier fork and append the suffix to its walk. The earlier bound $2s+s-3m$ and the suffix bound $2t+f-3s$ add up to~\eqref{eq:walk}.

Otherwise let $X$ be the anchor supplied for the incoming step at $z$. That step has increasing first times, and the members of $X$ reached its tail at first time, ahead of all outsiders, so $X\subseteq S$. If the outside witness is simple, with anchor $Y$, then $X$ and $Y$ are separated through $t$ and are primary together by Lemma~\ref{lem:primary} applied to the earlier coverage. They form a fork with origin $z$, using the suffix from $z$ to $v$ as its walk. If the outside witness is a fork with both arms outside $S$, then $X$ is separated from both arms through $t$, again primarily by Lemma~\ref{lem:primary} applied to the earlier covered walks to $z$ (along which $F\le s<t$), and the second example after Lemma~\ref{lem:three} (with $T'=t$) gives a contradiction.

In every fork produced, every arc of the suffix from $z$ to $v$ is tight by time $t$ in the forward direction with $F\le T_S\le t$, so the walk (concatenated with the earlier fork's walk when present, which satisfies the same with $s<t$) satisfies the definition, and Lemma~\ref{lem:onepart} applies. All inductive appeals concern strictly earlier times.
\end{proof}

\section{Constructing anchors}\label{sec:construct}

We now carry out the third step of the induction at time $t$, assuming that every active path arriving by time $t$ is safe. (The exclusion of unsafe paths in Sections~\ref{sec:collide} and~\ref{sec:tests} relies only on anchors built strictly before $t$; we present the construction first because the collision tests refer to its structure.)

\subsection{The double suffix}

Fix a vertex with first time $t>0$ and one of its incoming first directions. Trace first directions backwards until a terminal is reached, obtaining a path of strictly increasing first times. Every payer of a step on this path has an active path ending in that step, obtained by appending the step to an active path to the tail. By safety, each step therefore has length one or two times its increase in first time; we call it \emph{single} or \emph{double}.

If the last step is single, extend an anchor supplied at its tail, or the singleton at time $0$.

Otherwise let $\mathsf{P}$ and $\mathsf{Q}$ be the two payers of the last step, and mark every payer along the path by its ancestor at time $t$. Every mark is $\mathsf{P}$ or $\mathsf{Q}$, because a terminal arriving at first time anywhere on the path propagates to the last tail at its first time, so that its part at time $t$ participates in the last payment. Take the maximal suffix of steps carrying both marks; these are double steps. Let $\zeta$ be the first vertex of this suffix and $s=F(\zeta)<t$. Some step precedes $\zeta$, since the path starts at a single terminal, and that step carries only one mark, say $\mathsf{P}$.

Let $Z$ be the anchor supplied for the preceding step at $\zeta$. Its members reached the tail of that step at first time and were represented in its payment, so $Z\subseteq\mathsf{P}$, even if two earlier payers merged at time $s$. Some terminal of $\mathsf{Q}$ reached $\zeta$ at time $s$. Take the witness of its part active at $s$, with main arm $X$.
\begin{itemize}
\item If the witness is simple, put $m=s$ and $Y=Z$. Then $X$ and $Y$ have a primary contact at $\zeta$, by separation through $t$ and Lemma~\ref{lem:primary}.
\item If the witness is a fork with origin time $m$ and helper $Y$, then $Y$ lies inside $\mathsf{P}$ or is disjoint from it, by Lemma~\ref{lem:onepart}. If $Y$ were disjoint from $\mathsf{P}$, then $Z\subseteq\mathsf{P}$ would be separated from both $X$ and $Y$ through $t$, and these separations would be primary by Lemma~\ref{lem:primary} applied to the covered walks through $\zeta$ (along which $F\le s<t$); the second example after Lemma~\ref{lem:three} (with $T'=t$) then gives a contradiction. Hence $Y\subseteq\mathsf{P}$, and the cross price of $X,Y$ is at least $t$ because $X\subseteq\mathsf{Q}$.
\end{itemize}
In both cases a directed walk from the contact point of $X,Y$ to $\zeta$, of length at most $3(s-m)$, with arcs tight by time $s$ in that direction and $F\le s$, joins them.

Let $\pi\ge t$ be the common cross price between $\mathsf{P}$ and $\mathsf{Q}$, and let $l\le h$ be the first level attaining $\pi$ on $X,Y$. Since the internal diameters of $\mathsf{P}$ and $\mathsf{Q}$ are below $t$, the same price and the same first level serve for all cross pairs. The new anchor at time $t$ is
\[
  W=(Z\cup Y)\cup X,
\]
and $l$ is its \emph{last split}. All members of $W$ reached $\zeta$ by time $s$ and propagate along the suffix to the last tail. This is the structure described in Remark~\ref{rem:structure}, with $(X',Y',r,u)$ there equal to $(X,Y,m,t)$ here.

\subsection{Normalized quantities}

Put
\[
  y=\frac{s-m}t,\qquad z=\frac{t-s}t,\qquad \varrho=y+z=\frac{t-m}t .
\]
By Lemma~\ref{lem:contact}, $y,z\ge0$ and $\varrho\le r_l\le\qb$. Divide the excesses of $Z,X,Y$ by $t$ to obtain $e_1,e_2,e_3$, put $\mu=\min(e_1,e_2+2y)$, and assign
\begin{equation}\label{eq:excess}
  e_W/t=z+\mu .
\end{equation}
This is legitimate: the route through $Z$ has length at most $s+e_1t$ up to $\zeta$, the route through $X$ at most $m+e_2t+3(s-m)$, and the suffix has length $2zt$. The nearest representatives of $X$ and $Y$ are at distance at least $L_lt$, so
\begin{equation}\label{eq:e23}
  e_2+e_3\ge2(\varrho-d_l).
\end{equation}

\subsection{Two projections}

In this subsection $\widetilde\Gamma_j$ stands for ordinary credit or for clipped credit at a fixed cutoff $\alpha\ge A\diam_pW=A\pi$, possibly infinite. Thus $\alpha\ge At$, and $\alpha$ dominates $A$ times the diameter of each child.

\emph{First projection.} For $j\ge l$, join the chosen subsets of $Z$ and $X$ at $\zeta$ and continue along the suffix; for $j<l$, keep only $Z$. In ordinary credit the link between $Z$ and $X$ is worth at least $At$. In clipped credit we keep the clipped value of $Z$; as $D_j(Z,X)\ge L_lt$, the child $X$ can add its value up to $\min(\alpha,L_lt)$ together with a link of that height, and in any case its ordinary value, since $\diam_{p_j}X<t$. With $\Lambda=A$ for ordinary credit and $\Lambda=\min(\alpha/t,L_l)$ for clipped credit,
\begin{equation}\label{eq:proj1}
  \widetilde\Gamma_j[W]\ \ge\
  \begin{cases}
    \widetilde\Gamma_j[Z]+\G{j}{X}+\bigl((1-g_j)\Lambda-1-2y\bigr)t,&j\ge l,\\
    \widetilde\Gamma_j[Z]-zt,&j<l .
  \end{cases}
\end{equation}
The charges for time and network are at most $s+m+3(s-m)+2zt=(2+2y)t$ and $s+2zt=(1+z)t$.

\emph{Second projection.} Keep $X$ throughout and, for $j\ge l$, join $Y$ to it at the contact. The charges are $2m+3(s-m)+2zt=(2+y)t$ and $m+3(s-m)+2zt=(1+z+2y)t$, so
\begin{equation}\label{eq:proj2}
  \widetilde\Gamma_j[W]\ \ge\
  \begin{cases}
    \widetilde\Gamma_j[X]+\G{j}{Y}+\bigl((1-g_j)\Lambda-1-y\bigr)t,&j\ge l,\\
    \widetilde\Gamma_j[X]-(z+2y)t,&j<l .
  \end{cases}
\end{equation}
In both projections the ordinary credit of the added child ($X$ in the first, $Y$ in the second) may be replaced by its clipped credit at cutoff $\min(\alpha,L_lt)$. Both added children sit at time $m$.

\subsection{Laws starting at or above the split}\label{sec:above}

Consider a law starting at $i\ge l$, or the point mass at an intermediate level, with required rate $\gamma\ge0$, and let $K_0=A\,\E(1-g_j)-1$. For the primary laws treated directly, $K_0\ge k-1>2\qb$ and $\Rt(\gamma,K_0)$ holds: by Condition~\ref{cond:local}, by the requirements of the collision tests, for $\LU_i$ because $\gamma=1/2$, and for (C3) because $\gamma\le1/2$. For the ordinary rate $\xi b-1$ of $\LW_i(b)$ with $b\ge1+h_i$, the test passes from the larger clipped rate $b-1$ by Lemma~\ref{lem:rate}. For an intermediate level, $K_0=a_j-1\ge2\qb$ and $\gamma=\gamma_j$ satisfies $\Phi(\gamma_j)=K_0$.

Subtract $\gamma e_W$ from the mean of~\eqref{eq:proj1} and divide by $t$. The result is at least
\[
  K_0-2y-\gamma z+\gamma(e_1-\mu)+\gamma'e_2,
\]
where $\gamma'=\gamma$ for ordinary credit and $\gamma'$ is the ordinary rate of the same law for clipped credit. In (C3) the loss on $Z$ is at most the loss allowed for $W$. For every law treated directly except those of (C3) we have $\gamma'\ge0$. For (C3) with $b\in[\bmix,3/2]$ we also have $\gamma'=\xi b-1>0$, because $\bmix\ge\bfl>1/\xi$. This proves the guarantee whenever $K_0\ge\gamma\varrho$, and in particular for all laws with $\gamma\le2$.

In the remaining case $\gamma>2$ and $K_0<\gamma\varrho$, so $\Rt(\gamma,K_0)$ gives $K_0\ge\Phi(\gamma)\ge\gamma d$ and hence $\varrho>d$. Then $2m\le At\le\min(\alpha,L_lt)$, so for clipped credit the added child in either projection earns the same rate $\gamma$ at cutoff $\min(\alpha,L_lt)$, while the link $\Lambda\ge A$ remains available. Averaging~\eqref{eq:proj1} and~\eqref{eq:proj2} gives a surplus of at least
\[
  K_0-\tfrac32y-\gamma\varrho+\tfrac\gamma2(e_1+e_2+2y-2\mu)+\tfrac\gamma2(e_2+e_3).
\]
The better of the first projection and this average is therefore at least
\[
  K_0-\gamma\varrho+\max\bigl\{(\gamma-2)y,\ \gamma(\varrho-d)-\tfrac32y\bigr\}.
\]
The maximum is minimized where the two lines cross, with value $\gamma(\varrho-d)(\gamma-2)/(\gamma-\tfrac12)$. The surplus is thus at least $K_0-\gamma\bigl(d+3(\varrho-d)/(2\gamma-1)\bigr)\ge K_0-\Phi(\gamma)\ge0$.

\subsection{Laws starting below the split}\label{sec:below}

Now let the law start at $i<l$, let $\varsigma=\Prob(j\ge l)$, and let $\gamma$ be its required rate. Conditioned on $j\ge l$, the law is $\LC_l$ or $\LC'_l$. We use one of the three rows of Table~\ref{tab:rows}, evaluated at level $l$, with the caps
\[
  \lambda_1=\frac23,\qquad \lambda_2=\frac{2(\bmix-1)}{\bmix},\qquad \lambda_3=\min\Bigl\{\xi,\ 2\Bigl(\xi-\frac13\Bigr)\Bigr\}.
\]
In each row $K$ is (a lower bound for) the conditional mean of $(1-g_j)\Lambda-1$ and $\chi$ is the conditional rate of the added child. For clipped credit we use $\Lambda=\min(2,L_l)$ for now, which is available when $\alpha\ge2t$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llllll@{}}
\toprule
Row & $\rho$ & $K$ & $\chi$ & $\eta$ & $\lambda$\\
\midrule
$w$-laws, ordinary & $w_l$ & $As_l-1$ & $c_l$ & $1$ & $\lambda_1$\\
$v$-laws, clipped & $v_l$ & $\min(2,L_l)\sigma_l-1$ & $c_l^+$ & $1$ & $\lambda_2$\\
$v$-laws, ordinary & $v_l$ & $A\sigma_l-1$ & $c'_l$ & $\xi$ & $\lambda_3$\\
\bottomrule
\end{tabular}
\caption{Parameters of the projection inequality at the split level $l$.}\label{tab:rows}
\end{table}

\begin{condition}[Projection inequality]\label{cond:proj}
For each primary level $l$ and each row of Table~\ref{tab:rows}, we have $K>2r_l$, $\rho(1+\chi)\le\eta$, and for all $y,z\ge0$ with $y+z\le r_l$,
\begin{equation}\label{eq:proj}
  \max\Bigl\{\ \rho(K-2y+z)-\eta z+\min\{\rho\chi,\lambda\}\pos{z-2y-d_l},\quad
  \rho\bigl(K-\tfrac y2+z+\chi(y+z-d_l)\bigr)-\eta(y+z)\ \Bigr\}\ \ge\ 0 .
\end{equation}
\end{condition}

\begin{lemma}\label{lem:rows}
Every law treated directly satisfies $\varsigma\ge(1+\gamma)\rho/\eta$ and $2\eta\gamma/(1+\gamma)\ge\lambda$ in its row.
\end{lemma}

\begin{proof}
In the first row, $\LU_i$ has $\varsigma=\tfrac32w_l$ and $\gamma=1/2$, giving equality in both; $\LC_i^*$ has $\varsigma=(1+c_i^*)w_l$; $\LC_i$ has $\varsigma=w_l/w_i\ge(1+c_i)w_l$; and $2\gamma/(1+\gamma)>4/3$ when $\gamma>2$. In the second row, $\LC'_i$ has $\varsigma=v_l/v_i\ge(1+c_i^+)v_l$ and $2c_i^+/(1+c_i^+)\ge1>\lambda_2$, while $\LW_i(b)$ with $b\ge\bmix$ has $\varsigma=bv_l$, $\gamma=b-1$, and $2(b-1)/b\ge\lambda_2$. In the third row, $\LC'_i$ has $\varsigma=v_l/v_i\ge(1+c'_i)v_l/\xi$ and $2\xi c'_i/(1+c'_i)\ge\xi\ge\lambda_3$, while $\LW_i(b)$ with $b\ge1+h_i>3$ has $\varsigma=bv_l=(1+\gamma)v_l/\xi$ and $2\xi\gamma/(1+\gamma)=2(\xi-1/b)>2(\xi-1/3)\ge\lambda_3$.
\end{proof}

For the clipped row, if $\varrho\ge d_l$ then both contact children satisfy $2m\le L_lt$, and they earn clipped credit at rate $c_l^+$ with cutoff $\min(\alpha,L_lt)$ whenever $\alpha\ge2m$. If $\varrho<d_l$, we use only that their conditional mean ordinary credit is nonnegative. Then the positive part in the first expression of~\eqref{eq:proj} vanishes and the term $\chi(\varrho-d_l)$ in the second is negative, so it is legitimate to run the following derivation with $\chi=0$ and then pass to the weaker expressions of the row.

Subtracting $\gamma e_W$ from the mean of~\eqref{eq:proj1} and dividing by $t$ leaves at least
\[
  \varsigma(K-2y+z)-(1+\gamma)z+\gamma(e_1-\mu)+\varsigma\chi e_2 .
\]
The nearest representatives of $Z$ and $X$ can be joined through $\zeta$ at normalized cost at most $2-2z+2y+e_1+e_2$, and their distance is at least $L_l$. Hence
\[
  (e_1-\mu)+2e_2\ \ge\ e_1+e_2-2y\ \ge\ 2(z-2y-d_l),
\]
where both $e_1-\mu$ and $e_2$ are nonnegative. Multiply the surplus by $\eta/(1+\gamma)$. The coefficient of $e_1-\mu$ becomes $\eta\gamma/(1+\gamma)$ and that of $e_2$ is at least $\rho\chi$, so the last two terms contribute at least $\min\{\lambda,\rho\chi\}\pos{z-2y-d_l}$. Using $\varsigma\eta/(1+\gamma)\ge\rho$ and $K-2y+z>0$, we obtain at least the first expression in~\eqref{eq:proj}.

Similarly,~\eqref{eq:proj2} leaves at least
\[
  \varsigma(K+y+z)-(1+\gamma)(z+2y)+\gamma(e_2+2y-\mu)+\varsigma\chi e_3 .
\]
Average the two surpluses. The terms $\gamma(e_1-\mu)$ and $\gamma(e_2+2y-\mu)$ have nonnegative sum. Multiplying by $\eta/(1+\gamma)$ and using~\eqref{eq:e23} and $K-y/2+z+\chi(\varrho-d_l)>0$ gives at least the second expression in~\eqref{eq:proj}. Both estimates hold for the same anchor, so Condition~\ref{cond:proj} establishes the guarantee.

\paragraph{Reduction to the boundary.}
We record how~\eqref{eq:proj} is decided by finitely many evaluations. Fix $y$. As $z$ increases, the first expression changes at rate at most $\rho-\eta+\rho\chi\le0$ and the second at rate $\rho(1+\chi)-\eta\le0$, by the hypothesis $\rho(1+\chi)\le\eta$. Both expressions, and hence their maximum, are therefore nonincreasing in $z$, and it suffices to treat the boundary $z=r_l-y$, $0\le y\le r_l$. There, with
\[
  \omega_0=\rho(K+r_l)-\eta r_l,\qquad \omega_1=\eta-3\rho,\qquad \omega_2=\min\{\rho\chi,\lambda\},\qquad \Delta_l=r_l-d_l\ge0,
\]
the two expressions become
\[
  \phi_1(y)=\omega_0+\omega_1y+\omega_2\pos{\Delta_l-3y},\qquad \phi_2(y)=\omega_0+\rho\chi\Delta_l-\tfrac32\rho y .
\]
At $y=r_l$ we have $\phi_1(r_l)=\rho(K-2r_l)>0$. If $\omega_0\ge0$ and $\omega_1\ge0$, then $\phi_1\ge0$ everywhere; if $\omega_1<0$, then again $\phi_1(y)\ge\omega_0+\omega_1r_l>0$. So assume $\omega_0<0$. Because $K>2r_l$ we have $\omega_0+\omega_1r_l>0$, which forces $\omega_1>0$. Let $y_0=\min(r_l,\Delta_l/3)$.
\begin{itemize}
\item On $[y_0,r_l]$, $\phi_1$ increases and $\phi_2$ decreases, so $\max\{\phi_1,\phi_2\}$ is minimized at their intersection $y=\rho\chi\Delta_l/(\omega_1+\tfrac32\rho)$, clamped to the interval.
\item On $[0,y_0]$, $\phi_1$ has slope $\omega_1-3\omega_2$. If this slope is nonpositive, both functions are nonincreasing and the minimum is at $y_0$. Otherwise the slopes have opposite signs and the minimum is at $y=\min\{y_0,(\rho\chi-\omega_2)\Delta_l/(\omega_1-3\omega_2+\tfrac32\rho)\}$.
\end{itemize}
Checking these two points decides~\eqref{eq:proj} exactly.

\subsection{Small cutoffs}

It remains to prove (C3) for $\LW_i(b)$ with $b\in[\bmix,3/2]$, $i<l$, and $\alpha<2t$. The direct test ensures $\varsigma=bv_l\le bv_{i+1}\le1/4$. Write $\alpha/t=2-\epsilon$ with $\epsilon>0$. Per unit of $t$, the loss allowance of $W$ is $\epsilon/4$, and retaining $Z$ in~\eqref{eq:proj1} loses at most $\pos{\epsilon-2z}/4$; retaining $X$ in~\eqref{eq:proj2} loses no more.

If $\epsilon\le2z$, the children incur no loss, and $2m\le2s\le\alpha$, so the added children keep the clipped rate $c_l^+$. Reducing the link from $\min(2,L_l)$ to $\Lambda=\min(2-\epsilon,L_l)$ costs at most $\varsigma\epsilon\le\epsilon/4$, which the allowance covers. The two estimates above apply.

If $\epsilon>2z$, use~\eqref{eq:proj1} alone with $\Lambda=A$ and the ordinary rate $c'_l$ on $X$. After paying the loss on $Z$, an allowance of $z/2$ remains. Dividing the surplus by $b$ and bounding $(e_1-\mu)+2e_2$ as before, it suffices that
\begin{equation}\label{eq:smallproj}
  v_l(A\sigma_l-1-2y+z)-\eta(b)\,z+\min\{v_lc'_l,\lambda(b)\}\pos{z-2y-d_l}\ \ge\ 0,
  \qquad \eta(b)=1-\frac1{2b},\quad \lambda(b)=\frac{2(b-1)}b .
\end{equation}

\begin{condition}[Small-cutoff inequality]\label{cond:small}
At every primary level $l$ and for both $b=\bmix$ and $b=3/2$, writing $\omega_b=v_l(A\sigma_l-1+r_l)-\eta(b)r_l$,
\[
  \omega_b+\min\{v_lc'_l,\lambda(b)\}(r_l-d_l)\ge0,\qquad
  3\omega_b+\bigl(\eta(b)-3v_l\bigr)\min\{3r_l,\,r_l-d_l\}\ge0 .
\]
\end{condition}

\begin{lemma}\label{lem:small}
Condition~\ref{cond:small} implies~\eqref{eq:smallproj} for all $b\in[\bmix,3/2]$ and all $y,z\ge0$ with $y+z\le r_l$.
\end{lemma}

\begin{proof}
In the variable $1/b$, both $\eta=1-\tfrac12b^{-1}$ and $\lambda=2-2b^{-1}$ are affine. The left sides in Condition~\ref{cond:small} are affine functions, or minima of affine functions, of $1/b$, hence concave, and nonnegativity at the two endpoints extends to the interval. Now fix $b$. For fixed $z$ the left side of~\eqref{eq:smallproj} decreases with $y$, so take $y+z=r_l$. As a function of $y$ it is then piecewise linear with a single breakpoint at $y=\min\{r_l,(r_l-d_l)/3\}$. The two displayed inequalities are its values at $y=0$ and (three times its value) at the breakpoint, and at $y=r_l$ it equals $v_l(A\sigma_l-1-2r_l)>0$ by Condition~\ref{cond:proj}.
\end{proof}

This completes the proof of (C1)--(C4).

\subsection{Coverage}

Compare the two children $Z$ and $X$ at $\zeta$, bringing $X$ along the walk of length at most $3(s-m)$. Their normalized charge is $2-2z+2y$. For every $j\ge l$, both children have $A\diam_{p_j}<At\le L_lt$ and are separated through $L_l\pi\ge L_lt$ in $D_j$; counting classes of $D_j$ below $L_lt$ via Lemma~\ref{lem:count} (where $\min(D_j,L_lt)\ge Ap_j$ on each child since $D_j\ge Ap_j$) gives $V_{D_j}(U_1\cup U_2)\ge AV_{p_j}(U_1)+AV_{p_j}(U_2)+L_lt$ for all nonempty $U_1\subseteq Z$ and $U_2\subseteq X$ (equivalently, apply Lemma~\ref{lem:compare} with $\nu=\nu_0=\pi$). Averaging over $\LC_l^*$ with ordinary credits therefore gives $c_l^*(e_1+e_2)\le2-2z+2y-L_ls_l^*$. If $L_l\ge2$, then $L_lt\ge2t\ge\max(2s,2m)$ and both diameters are below $t$, so both children may instead keep clipped credit at cutoff $L_lt$ under $\LW_l(1+h_l)$, which gives $h_l(e_1+e_2)\le2-2z+2y-L_ln_l$.

Accordingly, define the \emph{coverage rate} $\hat c_l$ and \emph{coverage slack} $\hat R_l$ to be $(h_l,\,2-2r_l-L_ln_l)$ when $L_l\ge2$, $h_l\ge c_l^*$, and $0\le2-2r_l-L_ln_l\le R_l^0$, and $(c_l^*,R_l^0)$ otherwise. (Any pair obtained by lowering the rate or raising the slack of a valid choice is equally valid.) In both cases $\hat c_l>2$, $\hat R_l\ge0$, and
\begin{equation}\label{eq:cov}
  e_1+e_2\ \le\ \frac{\Omega(\varrho)+4y}{\hat c_l},\qquad \Omega(\varrho)=\hat R_l+2(r_l-\varrho).
\end{equation}

\begin{condition}[Coverage]\label{cond:cov}
At every primary level $l$,
\begin{equation}\label{eq:Hcond}
  H-1\ \ge\ \begin{cases}
    r_l+\dfrac{\hat R_l}{2\hat c_l-4},&\hat c_l>4,\\[8pt]
    \dfrac{\hat R_l+4r_l}{\hat c_l},&\hat c_l\le4 .
  \end{cases}
\end{equation}
\end{condition}

\begin{lemma}\label{lem:cov}
Under Condition~\ref{cond:cov}, $e_W\le(H-1)t$, and (I1) holds at time $t$.
\end{lemma}

\begin{proof}
Write $\hat c=\hat c_l$. The minimum $\mu$ is at most $e_1$ and at most the average $\tfrac12(e_1+e_2)+y$, so by~\eqref{eq:cov}
\[
  \mu\le\bar\mu(\varrho,y):=\min\Bigl\{\frac{\Omega(\varrho)+4y}{\hat c},\ y+\frac{\Omega(\varrho)+4y}{2\hat c}\Bigr\}.
\]
Since $\hat c>2$, the bound $\varrho-y+\bar\mu(\varrho,y)$ increases with $\varrho$ at fixed $y$, so take $\varrho=r_l$. With $r=r_l$ and $\hat R=\hat R_l$ this is
\[
  \min\Bigl\{r+\frac{\hat R}{\hat c}-\Bigl(1-\frac4{\hat c}\Bigr)y,\ \ r+\frac{\hat R}{2\hat c}+\frac{2y}{\hat c}\Bigr\}.
\]
If $\hat c>4$ the two lines have slopes of opposite sign and cross at $y=\hat R/(2\hat c-4)$ with value $r+\hat R/(2\hat c-4)$. If $\hat c\le4$ both lines are nondecreasing (for $\hat c=4$ the first is constant at $r+\hat R/4$), so on $[0,r]$ their minimum is at most the value of the first line at $y=r$, namely $(\hat R+4r)/\hat c$. This proves $e_W\le(H-1)t$ and hence $\dist(R,v)\le Ht$ at the head. The route realizing~\eqref{eq:excess} ends with the final double step, so stopping at an interior point of that step saves twice the difference in interpolated time, which is enough because $H<2$. On a single step the bound at the tail extends with slope one.
\end{proof}

\subsection{The last-split bonus}\label{sec:bonus}

An anchor carries more full credit than~\eqref{eq:clip} promises when it is evaluated under a law supported entirely at or above its last split.

\begin{definition}[Bonus function]\label{def:bonus}
Fix a primary level $l$, a link surplus $K$, and a multiplier $b>1$ with $\xi b\ge1$. For $\varrho\in[0,r_l]$ put $\chi(\varrho)=b-1$ if $\varrho\ge d_l$ and $\chi(\varrho)=\xi b-1$ if $\varrho<d_l$. For $\kappa>0$ define
\[
  \Sigma_\kappa(\varrho,y,\mu)=K-(b-1+\kappa)\varrho+(b-1+\kappa-2)y-\kappa\mu+\chi(\varrho)\pos{\mu-2y}.
\]
We say that $\kappa>0$ is \emph{certified} if $\Sigma_\kappa\ge0$ for all $0\le y\le\varrho\le r_l$ and $0\le\mu\le\bar\mu(\varrho,y)$, using $\chi=b-1$ on the closed range $\varrho\in[\max(d_l,0),r_l]$ and, when $d_l>0$, $\chi=\xi b-1$ on the closed range $\varrho\in[0,d_l]$. Let $\mathcal{K}_l(K,b)$ be the largest certified $\kappa$, or $0$ if there is none.
\end{definition}

Since $\Sigma_\kappa$ is nonincreasing in $\kappa$ and nondecreasing in $K$, every $0<\kappa\le\mathcal{K}_l(K,b)$ is certified and $\mathcal{K}_l(K,b)$ is nondecreasing in $K$.

\begin{lemma}[Last-split bonus]\label{lem:bonus}
Let $X_0$ be an anchor with last split $l$, let $i\ge l$, and let $\bfl\le b\le1+h_i$. If $0<\kappa\le\mathcal{K}_l\bigl(L_l(1-g_i-bJ_i)-1,\,b\bigr)$, then
\begin{equation}\label{eq:bonus}
  \E_{\LW_i(b)}\Gp{j}{X_0}\ \ge\ (b-1+\kappa)\,e_{X_0}.
\end{equation}
\end{lemma}

\begin{proof}
Consider the double suffix at which $X_0$ was created as $W$. Every $j$ in the support of $\LW_i(b)$ satisfies $j\ge l$, so only the first case of~\eqref{eq:proj1} occurs, with $\Lambda=L_l$ because the cutoff is infinite. The retained child $Z$ earns rate $b-1$ by~\eqref{eq:clip}. The added child $X$ earns the ordinary rate $\xi b-1$, and if $\varrho\ge d_l$ it earns the clipped rate $b-1$ at cutoff $L_lt\ge2m$. With $K=L_l(1-g_i-bJ_i)-1$ and $\chi=\chi(\varrho)$, the normalized mean full credit is at least
\[
  K-2y+(b-1)e_1+\chi e_2\ \ge\ K-2y+(b-1)\mu+\chi\pos{\mu-2y}.
\]
Subtracting $(b-1+\kappa)(\varrho-y+\mu)$ leaves exactly $\Sigma_\kappa(\varrho,y,\mu)$, which is nonnegative because $\mu\le\bar\mu(\varrho,y)$ by~\eqref{eq:cov}. Later single steps preserve the inequality. Only guarantees for the strictly earlier children are used.
\end{proof}

When $i=l$ and $0<\kappa\le\mathcal{K}_l(L_l(1-g_l-bJ_l)-1,b)$ for some $b\in[\bfl,1+h_l]$, we call $(b,\kappa)$ a \emph{valid bonus pair} at $l$.

\begin{lemma}[Five-vertex formula]\label{lem:five}
Let $b>1$, $\hat c=\hat c_l>2$, and consider one range of $\varrho$ with upper endpoint $\bar\varrho>0$ and constant $\chi\ge0$. Put $\Omega=\Omega(\bar\varrho)$, $M_c=2\hat c-4$, $E_0=(\Omega+4\bar\varrho)/\hat c$, $\mu_v=\min\{E_0,E_0/2+\bar\varrho\}$, and $G_0=K-(b-1)\bar\varrho$. For $\kappa>0$, the inequality $\Sigma_\kappa\ge0$ holds throughout the range if and only if $\kappa$ is at most each of
\begin{align}
  &(\text{vertex }(0,0)) && \frac K{\bar\varrho}-(b-1),\notag\\
  &(\text{vertex }(0,\Omega/(2\hat c))) && \frac{G_0+\chi\Omega/(2\hat c)}{\bar\varrho+\Omega/(2\hat c)},\notag\\
  &(\text{vertex }(y_c,2y_c),\ \text{if }\Omega<M_c\bar\varrho) && \frac{M_cG_0+(b-3)\Omega}{M_c\bar\varrho+\Omega},\label{eq:five}\\
  &(\text{vertex }(\bar\varrho,\mu_v)) && \frac{K-2\bar\varrho+\chi\pos{\mu_v-2\bar\varrho}}{\mu_v},\notag\\
  &(\text{vertex }(\bar\varrho,2\bar\varrho),\ \text{if }\mu_v>2\bar\varrho) && \frac K{2\bar\varrho}-1,\notag
\end{align}
where $y_c=\Omega/M_c$. Consequently $\mathcal{K}_l(K,b)$ is the minimum of these bounds for $(\bar\varrho,\chi)=(r_l,b-1)$ and, if $d_l>0$, for $(\bar\varrho,\chi)=(d_l,\xi b-1)$, or $0$ if that minimum is not positive.
\end{lemma}

\begin{proof}
\emph{Monotonicity in $\varrho$.} Fix $y$ and let $\Psi(\varrho)=\min_{0\le\mu\le\bar\mu(\varrho,y)}\Sigma_\kappa(\varrho,y,\mu)$ for $\varrho\in[y,\bar\varrho]$ within the range. Put $E(\varrho,y)=(\Omega(\varrho)+4y)/\hat c$, $\bar\mu_1=y+E/2$, and $\bar\mu_2=E$. Then $\bar\mu=\bar\mu_1\ge2y$ if $E\ge2y$ and $\bar\mu=\bar\mu_2<2y$ otherwise, with $\partial_\varrho\bar\mu_1=-1/\hat c$ and $\partial_\varrho\bar\mu_2=-2/\hat c$. For fixed $(\varrho,y)$, $\Sigma_\kappa$ is piecewise linear in $\mu$, so its minimum is attained at one of the breakpoints $\mu=0$, $\mu=2y$ (if $2y\le\bar\mu$), and $\mu=\bar\mu$. Evaluating $\Sigma_\kappa$ along each candidate breakpoint gives the derivatives
\begin{align*}
  \mu=0:&\qquad \partial_\varrho\Sigma_\kappa=-(b-1+\kappa)<0,\\
  \mu=2y:&\qquad \partial_\varrho\Sigma_\kappa=-(b-1+\kappa)<0,\\
  \mu=\bar\mu_2\le2y:&\qquad \partial_\varrho\Sigma_\kappa=-(b-1+\kappa)+\frac{2\kappa}{\hat c}=-(b-1)-\kappa\Bigl(1-\frac2{\hat c}\Bigr)<0,\\
  \mu=\bar\mu_1\ge2y:&\qquad \partial_\varrho\Sigma_\kappa=-(b-1+\kappa)+\frac{\kappa-\chi}{\hat c}=-(b-1)-\frac\chi{\hat c}-\kappa\Bigl(1-\frac1{\hat c}\Bigr)<0 .
\end{align*}
On each of the finitely many intervals of $\varrho$ on which the set of candidate breakpoints is fixed, $\Psi$ is a minimum of strictly decreasing functions. As $\Psi$ is continuous, it is strictly decreasing, and it suffices to check $\varrho=\bar\varrho$.

\emph{Vertices.} At $\varrho=\bar\varrho$ the set $\{(y,\mu):0\le y\le\bar\varrho,\ 0\le\mu\le\bar\mu(\bar\varrho,y)\}$ is a convex polygon whose upper boundary bends at $y=y_c$, where $E=2y$. The line $\mu=2y$ leaves the polygon at $(y_c,2y_c)$ if $y_c<\bar\varrho$ and at $(\bar\varrho,2\bar\varrho)$ if $\mu_v>2\bar\varrho$. It cuts the polygon into at most two convex pieces on each of which $\Sigma_\kappa$ is affine, so $\Sigma_\kappa\ge0$ on the polygon if and only if this holds at every vertex of both pieces. At the five vertices listed in~\eqref{eq:five}, the coefficient $\bar\varrho-y+\mu$ of $\kappa$ is positive and solving for $\kappa$ gives the stated bound. The only other vertex is $(\bar\varrho,0)$, where $\Sigma_\kappa=K-2\bar\varrho$ does not depend on $\kappa$. If some $\kappa>0$ satisfies the listed bounds, then $K>2\bar\varrho$: this is forced by the fourth bound when $\mu_v\le2\bar\varrho$ and by the fifth otherwise. Hence no separate condition is needed there.
\end{proof}

\subsection{Intermediate classes and conclusion of the induction}\label{sec:interclass}

\begin{lemma}\label{lem:interclass}
Invariant (I2) holds at every vertex of first time $t>0$.
\end{lemma}

\begin{proof}
Fix an intermediate level $j$. Each incoming first direction at the vertex now has an anchor whose members reached the tail at the tail's earlier first time. By the invariant at the tail (or trivially at time $0$), all terminals reaching the tail at its first time lie in the same class of $D_j<L_jt$ as that anchor.

Suppose two incoming directions carry different classes, with anchors $X,Y$ and $e=e_X+e_Y$. In $D_j$ their diameters are below $L_jt$ and they are separated through $L_jt$, so for any nonempty subsets $U_X\subseteq X$ and $U_Y\subseteq Y$, Lemma~\ref{lem:sep} and $D_j\ge Ap_j$ give $V_{D_j}(U_X\cup U_Y)\ge V_{D_j}(U_X)+V_{D_j}(U_Y)+L_jt\ge AV_{p_j}(U_X)+AV_{p_j}(U_Y)+L_jt$. Joining the subsets attaining~\eqref{eq:credit} and applying (C4),~\eqref{eq:strict}, and physical separation,
\[
  2t>(1-g_j)L_jt+\gamma_je,\qquad L_jt\le2t+e .
\]
Eliminating $e$ gives $(1-g_j)L_j+\gamma_j(L_j-2)<2$. Thus any $L_j\ge2(\gamma_j+1)/(\gamma_j+1-g_j)$, that is, any $1/L_j\le\bint(g_j)$, yields a contradiction, and~\eqref{eq:inter} does so with equality. All incoming directions therefore carry the same class.

Every terminal reaching the vertex by time $t$ arrives along some path tight at $t$ whose last tail has first time strictly below $t$. Along that path up to the tail, the class of $D_j<L_jt$ is constant by the earlier invariant, so the terminal belongs to the propagated class even if it reached the tail after the tail's first time.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
Given the exclusion of unsafe paths in Sections~\ref{sec:collide} and~\ref{sec:tests}, the induction provides a witness for every active arrival. Suppose an active part reached a terminal outside itself, and consider the active descendant at the first such arrival, at some time $t>0$. The reached terminal has $f=0$. A simple witness is then impossible, and so is a fork by Lemma~\ref{lem:fork}(i). Hence no active part reaches a foreign terminal, the growth yields $B\ge V_p(R)$, and letting $\theta\uparrow1$ proves~\eqref{eq:growth}.
\end{proof}

\section{The first unsafe path}\label{sec:collide}

\subsection{Three arrivals at one vertex}

Suppose an unsafe active path exists. Let $t$ be the earliest time of such a path and choose one with the fewest steps, ending with the step $(v,w)$ and belonging to the part $S$. By minimality the prefix is safe for the descendant active upon arrival at $v$, hence safe for $S$. No strict descendant of $S$ paid on the last segment up to the time the forward arc became tight: a forward payment would have given $S$ access to $w$ before $S$ was active, and a reverse payment presupposes such access. (A positive merge time still belongs to the old parts.) The payers counted against safety are therefore $S$ itself and parts disjoint from $S$, so at least two disjoint outside parts paid by that time.

Both outside parts reached $v$ strictly before $t$ and no later than $T_S(v)$. A reverse payer moved in the first direction and so reached $v$ at $F(v)$. Forward payers start together and pay for a positive time; had $S$ reached $v$ before they started, the part then containing its arriving terminal would have paid at once.

Pass to the descendants active at the respective first arrivals at $v$, keeping the given prefix for $S$. This yields three disjoint parts $S_1,S_2,S_3$ with safe witnesses at $v$ and arrival times
\[
  t_1=T_S(v)\ \ge\ t_2\ \ge\ t_3\ \ge\ f=F(v),\qquad t_2<t .
\]
Write $X_1,X_2,X_3$ for their main arms and $Y_1,Y_2,Y_3$ for their helpers, when present. On every walk to $v$ that is tight by $t$, each tail has first time below $t$ and the final vertex has first time $f<t$, so all segments involved are already covered, even if $t_1=t$. Main arms of different witnesses are separated through the larger of their arrival times and are primary together by Lemma~\ref{lem:primary}. The same reasoning gives primarity for the other separations used below.

\subsection{Collisions with at most one fork}

If $f=0$, then $v$ is a terminal, no fork is possible by Lemma~\ref{lem:fork}(i), and at most one simple witness exists. So $f>0$. If all three witnesses are simple, apply Lemma~\ref{lem:three} with $T=u=f$ and $e=0$.

Suppose exactly one witness is a fork, arriving at time $T$ with arms $X,Y$. The two simple arms meet at $v$ at time $f$ and are separated through $f$ in $p_h$. Since $\diam_pY<f$, at least one simple arm is separated from $Y$ through $f$ already in $p_h$; select that arm. The main arm $X$ is separated from both $Y$ and the selected arm through $T$ in $p_h$. Take the first level satisfying these three separations. Adding $X$ last gives increment $T+f$ with bonus height at least $f$. By Lemma~\ref{lem:fork} the fork and the simple arm cost at most $(T+f+\delta)+f\le(1+d)T+2f+e/2$, so Lemma~\ref{lem:three} applies with $u=f$. Selecting the simple arm inside $p_h$ avoids inferring primarity at scale $f$ from walks that are covered only up to time $T$.

\subsection{Choosing two forks}

Now suppose at least two witnesses are forks. Choose $j\in\{2,3\}$ such that witness $j$ is a fork. If $Y_j\subseteq S_1$, let $a$ be the other index in $\{2,3\}$; otherwise let $a=1$, in which case $Y_j$ is disjoint from $S_1$ by Lemma~\ref{lem:onepart}. Put $T=\max(t_a,t_j)$. Then $X_a$ is separated through $T$ from both $X_j$ and $Y_j$; for $Y_j$ the separation is in fact through $t_1$, because exactly one of $X_a,Y_j$ lies in $S_1$. Both separations are primary. If witness $a$ is simple, then $t_a=f$ and $T=t_j$, and Lemma~\ref{lem:three} applies to $X_j,Y_j,X_a$ with $u=f$.

From now on both witnesses are forks, with origin times $m_j,m_a$, slacks $\delta_j=t_j-m_j$, $\delta_a=t_a-m_a$, and total excesses $e_j,e_a$. Main arms have diameter below their arrival times and helpers have diameter below $f$. Let $i\le h$ be the first level at which $p_i$ satisfies
\begin{equation}\label{eq:req}
  X_j\text{ and }Y_j\text{ separated through }t_j,\qquad X_a\text{ separated from }X_j\text{ and from }Y_j\text{ through }T .
\end{equation}

\subsection{Four separate arms}

\begin{lemma}[Four-arm comparison]\label{lem:fourarm}
Some member of $Y_a$ has $p_h$-distance strictly less than $f$ from some member of $X_j$ or of $Y_j$.
\end{lemma}

\begin{proof}
Otherwise $Y_a$ is separated through $f$ in $p_h$ from $X_j$ and $Y_j$, and also from $X_a$, since the contact of fork $a$ is primary with price at least $t_a\ge f$. Evaluate~\eqref{eq:compare} at the single level $h$, without bonus. Starting from $X_j$, add $Y_j$ through $t_j$, then $X_a$ through $T$, then $Y_a$ through $f$; by~\eqref{eq:sep} the increment is at least $T+t_j+f$. The law $\LC_h$ is the point mass at $h$, and its ordinary rate $c_h>2$ pays for $(e_j+e_a)/2$. By Lemma~\ref{lem:fork} the remaining cost of the two full forks is at most $(1+d)(t_j+t_a)+2f$. Now
\[
  k(t_j+t_a+f)-(1+d)(t_j+t_a)-2f=(k-1-d)(t_j+t_a-2f)+(3k-4-2d)f\ \ge\ 0
\]
by $t_j,t_a\ge f$ and the conditions $k\ge1+d$ and $3k\ge4+2d$. As $T\ge t_a$ and $A(1-g_h)=k$, this contradicts the strict inequality~\eqref{eq:compare}.
\end{proof}

This comparison is made at the last primary level and claims no bonus. That is appropriate here, because the hypothesis concerns $p_h$ only and the diameter of $X_j$ may exceed $f$.

\subsection{Two triples}

Let $C\in\{X_j,Y_j\}$ be an arm having a member at $p_h$-distance below $f$ from $Y_a$, and let $Z$ be the other arm of fork $j$. We work with the two triples
\begin{equation}\label{eq:triples}
  (C,Z,X_a)\qquad\text{and}\qquad(Y_a,Z,X_a).
\end{equation}
The arm appearing in only one triple, namely $C$ or $Y_a$, is the \emph{special arm} of that triple. The arms $X_a$ and $Z$ are \emph{shared}.

Because $\diam_{p_h}C\le\diam_pC<t_j$ and $\diam_{p_h}Y_a\le\diam_pY_a<f\le t_j$, the union $C\cup Y_a$ lies in one class of $p_h<t_j$. Hence for every $l\le h$, since $p_l\le p_h$, every separation through a height at least $t_j$ between $C$ and another arm in $p_l$ holds equally for $Y_a$. The same transfer works in $D_i$ at every height $\ge L_it_j$, because $D_i\le L_ip_i\le L_ip_h$. In both triples, therefore, for each primary $l\ge i$ the special arm is separated from $Z$ through $t_j$ and $X_a$ is separated from the other two arms through $T$ in $p_l$.

\paragraph{The long fork.}
We designate one fork as \emph{long}, denoted $\Lg$, and the other as \emph{short}, denoted $\Sh$.
\begin{itemize}
\item If the separation of $X_j$ and $Y_j$ in~\eqref{eq:req} fails at level $i-1$, or if $i=0$, put $\Lg=j$. Then $D_i(X_j,Y_j)\ge L_it_j$.
\item Otherwise one of the separations through $T$ fails at level $i-1$, so the corresponding $D_i$-distance is at least $L_iT$. If $D_i(X_a,Y_a)\ge L_iT$, put $\Lg=a$. If not, put $\Lg=j$; in this case $D_i(X_j,Y_j)\ge L_iT$, for if both forks had an internal $D_i$-distance below $L_iT$, those two links and the closeness of $C$ and $Y_a$ would place all four arms in one class of $D_i<L_iT$.
\end{itemize}

\paragraph{Effective times.}
It can happen that $t_a<T=t_j$, namely when $Y_j\subseteq S_1$. For the rest of the analysis we assign fork $j$ the time $t_j$ and fork $a$ the \emph{effective time} $T$, and we replace $\delta_a$ by
\begin{equation}\label{eq:dtilde}
  \dt_a=T-m_a=\delta_a+(T-t_a).
\end{equation}

\begin{lemma}[Effective slack]\label{lem:dtilde}
The following hold in all four collision tests.
\begin{enumerate}
\item[(i)] In~\eqref{eq:compare}, fork $a$ in full costs at most $T+f+\dt_a$ and one of its arms costs at most $f+2\dt_a$.
\item[(ii)] $D_l(X_a,Y_a)\ge AT$ for all $l\ge i$, and $D_l(X_a,Y_a)\ge L_iT$ for all $l\ge i$ if $\Lg=a$. Consequently $\dt_a\le dT+e_a/2$, and $\dt_a\le d_iT+e_a/2$ if $\Lg=a$.
\item[(iii)] $\dt_a<\qb T$, and $\dt_a<r_iT$ if $\Lg=a$.
\item[(iv)] Both arms of fork $a$ have $p$-diameter below $T$. If $\dt_a\ge dT$ then $2m_a\le AT$, and if $\dt_a\ge d_iT$ then $2m_a\le L_iT$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) follows from Lemma~\ref{lem:fork}(iii), since $t_a+f+\delta_a\le T+f+\dt_a$ and $f+2\delta_a\le f+2\dt_a$. For (ii), $X_a$ is separated from $C$ through $T$ in $p_i$ and $C\cup Y_a$ lies in one class of $p_h<t_j\le T$ (hence of $p_i<T$), so $p_i(X_a,Y_a)\ge T$ and $D_l\ge Ap_l\ge Ap_i$. The statement for $\Lg=a$ is the selection rule. The slack bounds are $AT\le2m_a+e_a$ and $L_iT\le2m_a+e_a$. For (iii), the actual cross price $\pi$ of fork $a$ is primary and satisfies $\pi\ge p_i(X_a,Y_a)\ge T$, and both diameters are below $t_a\le T\le\pi$; Lemma~\ref{lem:contact} at the level attaining $\pi$ gives $m_a>(1-\qb)\pi\ge(1-\qb)T$. If $\Lg=a$, apply Lemma~\ref{lem:contact} directly with level $i$ and height $T$. Part (iv) is immediate from $m_a=T-\dt_a$.
\end{proof}

The same four properties hold for fork $j$ with its own time $t_j$ and slack $\delta_j$, by Lemma~\ref{lem:fork},~\eqref{eq:req}, and Lemma~\ref{lem:contact}. From here on, $t_\Lg,t_\Sh\in\{T,t_j\}$ denote the effective times of the long and short forks, $\delta_\Lg,\delta_\Sh$ their (effective) slacks, $m_\Lg=t_\Lg-\delta_\Lg$ and $m_\Sh=t_\Sh-\delta_\Sh$ their origin times, and $e_\Lg,e_\Sh$ their total excesses. Thus $\{t_\Lg,t_\Sh\}=\{T,t_j\}$ and $0<f\le t_j\le T$.

For each fork $\mathsf{F}\in\{\Lg,\Sh\}$, write $S_{\mathsf{F}}$ for its special arm and $Z_{\mathsf{F}}$ for its shared arm. \emph{Triple~1} keeps the long fork in full and consists of $(S_\Lg,Z_\Lg,Z_\Sh)$; \emph{Triple~2} keeps the short fork in full and consists of $(S_\Sh,Z_\Sh,Z_\Lg)$. Table~\ref{tab:roles} summarizes the roles.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllllll@{}}
\toprule
 & $t_\Lg$ & $t_\Sh$ & $S_\Lg$ & $Z_\Lg$ & $S_\Sh$ & $Z_\Sh$\\
\midrule
$\Lg=a$ & $T$ & $t_j$ & $Y_a$ & $X_a$ & $C$ & $Z$\\
$\Lg=j$ & $t_j$ & $T$ & $C$ & $Z$ & $Y_a$ & $X_a$\\
\bottomrule
\end{tabular}
\caption{Roles of the four arms.}\label{tab:roles}
\end{table}

\subsection{Counting classes in a triple}

For a nonempty set $U$ and $\alpha\in[0,\infty]$ write $V^\alpha_l(U)=V_{\min(D_l,\alpha)}(U)$. Below, $U_{\mathsf{F}}$ and $U'_{\mathsf{F}}$ denote arbitrary nonempty subsets of $S_{\mathsf{F}}$ and $Z_{\mathsf{F}}$, respectively.

\begin{lemma}[Separations in $D_l$]\label{lem:geom}
Let $i\le l\le h$ and let $S_\circ\in\{C,Y_a\}$ be the special arm of either triple.
\begin{enumerate}
\item[(a)] If $\Lg=a$, $D_l(X_a,S_\circ)\ge L_iT$, $D_l(X_a,Z)\ge AT$, and $D_l(S_\circ,Z)\ge At_j$;
\item[(b)] If $\Lg=j$, $D_l(S_\circ,Z)\ge L_it_j$ and $D_l(X_a,S_\circ\cup Z)\ge AT$.
\end{enumerate}
Moreover every arm of fork $\mathsf{F}$ has $p$-diameter below $t_{\mathsf{F}}$, so that $V^{At_{\mathsf{F}}}_l$ dominates $AV_{p_l}$ on its subsets.
\end{lemma}

\begin{proof}
The bounds with factor $A$ follow from the separations in $p_i$ and $D_l\ge Ap_i$. For $\Lg=a$, $D_i(X_a,Y_a)\ge L_iT$ transfers to $D_i(X_a,C)\ge L_iT$. For $\Lg=j$, $D_i(C,Z)\ge L_it_j$ transfers to $D_i(Y_a,Z)\ge L_it_j$. Finally $D_l\ge D_i$.
\end{proof}

All counting below rests on one principle. Order three disjoint nonempty sets as $U_1,U_2,U_3$. Suppose $U_2$ is separated from $U_1$ through $\alpha_2$ in $D_l$ and $U_3$ is separated from $U_1\cup U_2$ through $\alpha_3$. At each height, count the classes met by $U_1$, then the additional classes met by $U_2$, then those added by $U_3$. This gives, for any $\alpha_2'\le\alpha_2$ and $\alpha_3'\le\alpha_3$,
\begin{equation}\label{eq:seq}
  V_{D_l}(U_1\cup U_2\cup U_3)\ \ge\ V^\infty_l(U_1)+V^{\alpha_2'}_l(U_2)+V^{\alpha_3'}_l(U_3)+\alpha_2+\alpha_3 .
\end{equation}

\begin{lemma}[Triple values]\label{lem:triples}
For every primary level $l\ge i$,
\begin{align}
  V_{D_l}(U_\Lg\cup U'_\Lg\cup U'_\Sh)\ &\ge\ V^{L_it_\Lg}_l(U_\Lg)+V^{L_it_\Lg}_l(U'_\Lg)+V^{At_\Sh}_l(U'_\Sh)+L_it_\Lg+At_\Sh,\label{eq:triple1}\\
  V_{D_l}(U_\Sh\cup U'_\Sh\cup U'_\Lg)\ &\ge\ V^\infty_l(U_\Sh)+V^{At_\Sh}_l(U'_\Sh)+AV_{p_l}(U'_\Lg)+L_it_\Lg+At_\Sh.\label{eq:triple2}
\end{align}
In particular the shared arm $Z_\Sh$ admits clipped credit at cutoff $At_\Sh$ in both triples, and the special arm $S_\Sh$ admits full credit in Triple~2.
\end{lemma}

\begin{proof}
\emph{Triple 1, $\Lg=a$.} Apply~\eqref{eq:seq} in the order $Y_a$, $X_a$ (link $L_iT$), $Z$ (link $At_j$).

\emph{Triple 1, $\Lg=j$.} If $L_it_j\le AT$, use the order $X_a$, $C$ (link $AT$, clipped at $L_it_j$), $Z$ (link $L_it_j$). If $L_it_j>AT$, use the order $C$, $Z$ (link $L_it_j$), $X_a$ (link $AT$).

\emph{Triple 2, $\Lg=a$.} Here $X_a$ must keep its value up to $AT$ while $Z$ is linked at $At_j\le AT$, so we count directly. Below $At_j$ all three sets occupy disjoint classes. On $[At_j,AT)$ the classes of $X_a$ are disjoint from those of $C\cup Z$, which contributes the internal classes of $C$ and $X_a$ plus one. On $[AT,L_iT)$ the classes of $X_a$ and $C$ are disjoint, contributing the internal classes of $C$ plus one. Above $L_iT$ keep the classes of $C$. Integrating gives~\eqref{eq:triple2}, as $V^{AT}_l\ge AV_{p_l}$ on subsets of $X_a$.

\emph{Triple 2, $\Lg=j$.} Below $\min(L_it_j,AT)$ all three sets are disjoint. Between $\min(L_it_j,AT)$ and $\max(L_it_j,AT)$, one set ($X_a$ if $L_it_j\le AT$, and $Z$ otherwise) is disjoint from the union of $Y_a$ with the remaining set; we keep the internal classes of $Y_a$ and, in the first alternative, of $X_a$, plus one. Above the maximum keep $Y_a$. The links total $L_it_j+AT$, the set from $X_a$ is counted up to $AT$, and the set from $Z$ is counted up to $\min(L_it_j,AT)\ge At_j$.
\end{proof}

Combining Lemma~\ref{lem:triples} with~\eqref{eq:strict}: if subsets are chosen in each arm of a triple to attain the indicated credits, then the cost of the triple strictly exceeds $(1-g_l)(L_it_\Lg+At_\Sh)$ plus the sum of those credits. Since each cutoff in~\eqref{eq:triple1} and~\eqref{eq:triple2} is at least $A$ times the effective time of the arm's fork, a clipped credit may always be replaced by ordinary credit on the same arm, or by the trivial bound $-e_X$ from a nearest representative. By Lemma~\ref{lem:dtilde}, the cost of Triple~1 is at most $T+2f+\delta_\Lg+2\delta_\Sh$ and that of Triple~2 at most $T+2f+\delta_\Sh+2\delta_\Lg$, and in both $T+2f\le T+2t_j$.

\section{Four tests excluding a collision of forks}\label{sec:tests}

An admissible plan assigns to each primary level $i$ one of the four tests below and satisfies its hypotheses. Each test shows that no collision of two forks can have $i$ as the first level satisfying~\eqref{eq:req}. Throughout, notation is that of Section~\ref{sec:collide}; in particular fork $a$ is always measured with effective time $T$ and effective slack $\dt_a=T-m_a$ from~\eqref{eq:dtilde}. We write $d_i^+=\pos{d_i}$. In every test the \emph{demand} $(1-g)(L_it_\Lg+At_\Sh)$, suitably averaged, is compared with the cost net of credits, and it suffices to show that demand is at least net cost.

The tests trade off in different ways. Averaging over later levels buys credit on the excesses but lowers the demand on the links. The direct test averages lightly; the balanced averaged test cancels all excesses of both forks; the last-split test does not average at all and instead exploits the history of one arm; and the one-sided averaged test combines averaging on one side with history on the other.

\subsection{A variant counting for the direct and last-split tests}

\begin{lemma}\label{lem:lone}
Consider Triple~2 at a primary level $l\ge i$.
\begin{enumerate}
\item[(i)] If $\Lg=a$, then for arbitrary nonempty subsets
\[
  V_{D_l}(U_\Sh\cup U'_\Sh\cup U'_\Lg)\ge V^\infty_l(U'_\Lg)+V^{At_j}_l(U_\Sh)+V^{At_j}_l(U'_\Sh)+L_iT+At_j .
\]
\item[(ii)] If $\Lg=j$, then
\[
  V_{D_l}(U_\Sh\cup U'_\Sh\cup U'_\Lg)\ge V^\infty_l(U'_\Lg)+V^{At_j}_l(U_\Sh)+V^{AT}_l(U'_\Sh)+L_it_j+AT .
\]
\end{enumerate}
Thus the lone arm $Z_\Lg$ of the long fork admits full credit. The cutoffs granted to the arms of the short fork are at least $A$ times their diameters, and at most one of them falls short of $At_\Sh$, by at most $A(T-t_\Lg)$.
\end{lemma}

\begin{proof}
In (i) apply~\eqref{eq:seq} in the order $X_a$, $C$ (link $L_iT$, clipped at $At_j$), $Z$ (link $At_j$), using Lemma~\ref{lem:geom}(a). Both cutoffs equal $At_\Sh=At_j$. In (ii) use the order $Z$, $Y_a$ (link $L_it_j$, clipped at $At_j$), $X_a$ (link $AT$), by Lemma~\ref{lem:geom}(b). The cutoff $At_j$ is permitted for $Y_a$ because helpers have diameter below $f\le t_j$, and its shortfall from $At_\Sh=AT$ is $A(T-t_j)$.
\end{proof}

\subsection{The direct test}\label{sec:direct}

\begin{condition}[Direct test]\label{cond:direct}
There is $b\in[1,3/2]$ with $\max(b,\bmix)v_{i+1}\le1/4$ such that, with $\bar s=1-g_i-bJ_i$, $c_{\mathrm{dir}}=d+(3-2b)(\qb-d)$, and $\ell(b)$ as in~\eqref{eq:small},
\begin{equation}\label{eq:direct}
  \bar s(A+L_i)\ge3+c_{\mathrm{dir}}+2r_i,\qquad 2+2r_i\ge L_i\bar s+\ell(b)A .
\end{equation}
\end{condition}

\begin{lemma}\label{lem:direct}
Under Condition~\ref{cond:direct}, no collision has first level $i$.
\end{lemma}

\begin{proof}
Use Triple~2 with the counting of Lemma~\ref{lem:lone}, and average~\eqref{eq:strict} over $\LW_i(b)$. Since $b\le3/2<1+h_i$, guarantees (C1)--(C3) are available for this law. The cost is at most $T+2f+\delta_\Sh+2\delta_\Lg$, and $\delta_\Lg<r_it_\Lg$ by Lemma~\ref{lem:dtilde}(iii).

\emph{The lone arm.} Full credit dominates the credit clipped at any cutoff. Choosing an admissible cutoff, for instance $\max\{2m_\Lg,A\diam_pZ_\Lg\}$, we obtain $\E\,\Gp{l}{Z_\Lg}\ge(b-1)e_{Z_\Lg}\ge0$. This is the reason for granting the lone arm full credit: its ordinary rate $\xi b-1$ may be negative when $b$ is close to $1$.

\emph{The short fork.} Each of its two cutoffs $\alpha$ is at least $A$ times the diameter of its arm, so~\eqref{eq:small} applies. Write $\pos{2m_\Sh-\alpha}\le\pos{2m_\Sh-At_\Sh}+(At_\Sh-\alpha)$. By Lemma~\ref{lem:lone} the shortfalls $At_\Sh-\alpha$ sum to at most $A(T-t_\Lg)$, and they vanish if $\Lg=a$. The mean credit on the short fork is therefore at least
\[
  (b-1)e_\Sh-4\ell(b)\pos{dt_\Sh-\delta_\Sh}-\ell(b)A(T-t_\Lg).
\]
We claim that $\delta_\Sh-(b-1)e_\Sh+4\ell(b)\pos{dt_\Sh-\delta_\Sh}\le c_{\mathrm{dir}}t_\Sh$. If $\delta_\Sh\le dt_\Sh$, the left side is at most $\delta_\Sh+(dt_\Sh-\delta_\Sh)=dt_\Sh$, because $4\ell(b)\le1$ and $b\ge1$. If $\delta_\Sh>dt_\Sh$, then $e_\Sh\ge2(\delta_\Sh-dt_\Sh)$ and the left side is at most
\[
  dt_\Sh+(3-2b)(\delta_\Sh-dt_\Sh)\le dt_\Sh+(3-2b)(\qb-d)t_\Sh=c_{\mathrm{dir}}t_\Sh,
\]
using $3-2b\ge0$ and $\delta_\Sh<\qb t_\Sh$.

\emph{Case $\Lg=j$.} Here $t_\Lg=t_j$ and $t_\Sh=T$. Using $f\le t_j$, the net cost is at most $(1+c_{\mathrm{dir}})T+(2+2r_i)t_j+\ell(b)A(T-t_j)$. The surplus
\[
  \bar s(AT+L_it_j)-(1+c_{\mathrm{dir}})T-(2+2r_i)t_j-\ell(b)A(T-t_j)
\]
is affine in $t_j$. It is nonnegative at $t_j=T$ by the first inequality of~\eqref{eq:direct}, and its slope $L_i\bar s+\ell(b)A-2-2r_i$ is nonpositive by the second. Hence it is nonnegative for all $t_j\le T$.

\emph{Case $\Lg=a$.} Here $t_\Lg=T$ and $t_\Sh=t_j$, and there is no shortfall. Using $f\le t_j$ and $c_{\mathrm{dir}}t_j\le c_{\mathrm{dir}}T$, the surplus is at least
\[
  \bar s(L_iT+At_j)-(1+c_{\mathrm{dir}}+2r_i)T-2t_j .
\]
Again this is nonnegative at $t_j=T$, and its slope $A\bar s-2$ in $t_j$ is negative because $A<2$ and $\bar s\le1$.

In both cases the averaged comparison contradicts the strict inequality~\eqref{eq:strict}.
\end{proof}

\subsection{The balanced averaged test}\label{sec:balanced}

The two averaged tests choose Triple~1 with probability $\tau$ and Triple~2 with probability $1-\tau$, and then draw a level from a law depending on the triple. Averaging the strict inequalities over this joint distribution gives a strict inequality between the mean cost and the mean of demand plus credits. The slack of the long fork then has total weight $\tau+2(1-\tau)=2-\tau$, and that of the short fork has weight $2\tau+(1-\tau)=1+\tau$.

\begin{lemma}[Charge of the long fork]\label{lem:longcharge}
Let $0<\tau<1$, evaluate Triple~1 under $\LW_i(b_1)$ with $b_1=1/\tau+1/2$, and evaluate Triple~2 under some $\LW_i(b_2)$, where $b_1,b_2\ge\bfl$ and (C1), (C2) hold for both laws. With a suitable choice of credits on the arms of the long fork, the mean of $(2-\tau)\delta_\Lg$ minus those credits is at most $(2-\tau)d_it_\Lg$.
\end{lemma}

\begin{proof}
If $\delta_\Lg\ge d_it_\Lg$, then $2m_\Lg\le L_it_\Lg$ and the cutoff $L_it_\Lg$ granted in~\eqref{eq:triple1} is admissible for both arms of the long fork. Their weighted mean credit in Triple~1 is at least $\tau(b_1-1)e_\Lg=(1-\tau/2)e_\Lg$. In Triple~2 take ordinary credit on $Z_\Lg$, whose mean is nonnegative because $\xi b_2>1$. Since $e_\Lg\ge2(\delta_\Lg-d_it_\Lg)$, the net charge is at most $(2-\tau)\delta_\Lg-(1-\tau/2)e_\Lg\le(2-\tau)d_it_\Lg$. If $\delta_\Lg<d_it_\Lg$, take ordinary credit on every arm of the long fork in both triples; its mean is nonnegative and the claim follows.
\end{proof}

\begin{condition}[Balanced averaged test]\label{cond:balanced}
There is $\tau\in(0,1/2)$ such that, with $b_1=1/\tau+1/2$, $b_2=1/(1-\tau)+1/2$, and $\bar s=1-g_i-\tfrac52J_i$,
\begin{gather}
  b\ge\bfl,\qquad bv_{i+1}\le1,\qquad \Rt\bigl(b-1,\,A(1-g_i-bJ_i)-1\bigr)\qquad\text{for }b\in\{b_1,b_2\},\label{eq:balrate}\\
  \bar s(A+L_i)\ge3+(1+\tau)d+(2-\tau)d_i,\qquad \bar sA\ge1+(1+\tau)d+(2-\tau)d_i^+ .\label{eq:balanced}
\end{gather}
\end{condition}

\begin{lemma}\label{lem:balanced}
Under Condition~\ref{cond:balanced}, no collision has first level $i$.
\end{lemma}

\begin{proof}
Evaluate Triple~1 with probability $\tau$ under $\LW_i(b_1)$ and Triple~2 with probability $1-\tau$ under $\LW_i(b_2)$, using Lemma~\ref{lem:triples}. By~\eqref{eq:balrate} both laws carry (C1) and (C2). The mean multiplier is $\tau b_1+(1-\tau)b_2=\tfrac52$, so the mean of $1-g_l$ is $\bar s$.

Charge the long fork by Lemma~\ref{lem:longcharge}. The short fork is treated in the same way with the roles reversed. If $\delta_\Sh\ge dt_\Sh$, the cutoff $At_\Sh$ is admissible for both of its arms; in Triple~2,~\eqref{eq:triple2} grants at least this cutoff to both, and the weighted credit $(1-\tau)(b_2-1)e_\Sh=\tfrac{1+\tau}2e_\Sh$ cancels the excess in $(1+\tau)\delta_\Sh\le(1+\tau)(dt_\Sh+e_\Sh/2)$. In Triple~1, and in both triples if $\delta_\Sh<dt_\Sh$, ordinary credit is nonnegative. The net charge of the short fork is at most $(1+\tau)dt_\Sh$.

Now relax to the variables $f$ and $T$. As $\{t_\Lg,t_\Sh\}=\{T,t_j\}$, $L_i\ge A$, and $t_j\ge f$, we have $L_it_\Lg+At_\Sh\ge AT+L_if$. Also $dt_\Sh\le dT$ and $d_it_\Lg\le d_i^+T+\min(0,d_i)f$. It therefore suffices that
\[
  \bar s(AT+L_if)\ \ge\ T+2f+(1+\tau)dT+(2-\tau)\bigl(d_i^+T+\min(0,d_i)f\bigr).
\]
Both sides are affine in $f\in[0,T]$, and~\eqref{eq:balanced} gives the two endpoints.
\end{proof}

\subsection{The last-split test}\label{sec:lastsplit}

The remaining two tests use the history of one arm. In their analysis we normalize lengths by the effective time of one fork and write $\Delta$ for its normalized slack and $\varepsilon_1,\varepsilon_2$ for the normalized excesses of its two arms. For a valid bonus pair $(b,\kappa)$ at a level $l$ we write $\hat q=g_l+bJ_l$, so that $1-\hat q$ is the mean of $1-g_j$ under $\LW_l(b)$.

\paragraph{Envelopes.}
For a valid bonus pair $(b,\kappa)$ at $l$ with $\kappa+b\ge2$ and for $x\ge0$, define
\begin{equation}\label{eq:envelope}
  \psi_{l,b}(x)=\posb{\min\Bigl\{\frac{\hat q-x}{\kappa+b-1},\ \frac{\hat q-bx}{\kappa}\Bigr\}},\qquad
  \hat\psi_{l,b}=\frac{2\hat q}{\kappa+b}.
\end{equation}
The function $\psi_{l,b}$ is nonincreasing in $x$.

\begin{condition}[Last-split test]\label{cond:lastsplit}
We have $r_i>d_i$ and $a_i\ge1+2\qb+2(H-1)$. Every primary level $l$ of the plan satisfies
\begin{equation}\label{eq:N0}
  \max\Bigl\{3r_l-2d_l,\ \ d_l+\frac{L_l(1-s_l^*)}{c_l^*}\Bigr\}\le N_0 .
\end{equation}
Put $\hat x_i=2(r_i-d_i)/L_i>0$. There is $\mathcal{E}_i\ge0$ such that every primary level $l>i$ has a valid bonus pair $(b,\kappa)$ with $\kappa+b\ge2$ and
\[
  \max\{\psi_{l,b}(\hat x_i),\ \hat\psi_{l,b}-\hat x_i\}\le\mathcal{E}_i,
\]
and such that
\begin{equation}\label{eq:lastsplit}
  (1-g_i)(A+L_i)\ \ge\ 3+N_0+2r_i+L_i\mathcal{E}_i .
\end{equation}
\end{condition}

\begin{lemma}\label{lem:lastsplit}
Under Condition~\ref{cond:lastsplit}, no collision has first level $i$.
\end{lemma}

\begin{proof}
Use Triple~2 at the single level $i$ with the counting of Lemma~\ref{lem:lone}. Take nearest representatives in the two arms of the short fork and full credit on the lone arm $Z_\Lg$. We prove
\begin{equation}\label{eq:lsclaims}
  \delta_\Sh+e_\Sh\le N_0t_\Sh,\qquad 2\delta_\Lg-\Gp{i}{Z_\Lg}\le(2r_i+L_i\mathcal{E}_i)\,t_\Lg .
\end{equation}

\emph{The short fork.} Let $\pi\ge t_\Sh$ be the primary cross price of the short fork and $l$ the level attaining it. Both arms have diameter below $t_\Sh$ and are separated through $L_lt_\Sh$ in $D_l$, so Lemma~\ref{lem:contact} applies at level $l$ with height $t_\Sh$. Normalize by $t_\Sh$ and write $\varepsilon=e_\Sh/t_\Sh$. Then $\Delta<r_l$ and $\varepsilon\ge2(\Delta-d_l)$. If $\Delta\ge d_l$, the lemma gives $h_l\varepsilon<2-2\Delta-L_ln_l=2(r_l-\Delta)+2h_l(r_l-d_l)$, where the identity is the definition of $r_l$. Since $h_l>2$, the resulting bound on $\Delta+\varepsilon$ increases with $\Delta$ and equals $r_l+2(r_l-d_l)=3r_l-2d_l$ at $\Delta=r_l$. If $\Delta<d_l$, compare the two arms at their origin over $\LC_l^*$ with ordinary credits and link $L_lt_\Sh$ (justified for every $j\ge l$ by class counting below $L_lt_\Sh$ as in~\eqref{eq:seq}, since both arms have $A\diam_{p_j}<At_\Sh\le L_lt_\Sh$ and are separated through $L_lt_\Sh$ in $D_j$; equivalently, apply Lemma~\ref{lem:compare} with $\nu=\nu_0=\pi$), obtaining $c_l^*\varepsilon<2-2\Delta-L_ls_l^*$. Again the bound on $\Delta+\varepsilon$ increases with $\Delta$, and at $\Delta=d_l$ it equals $d_l+L_l(1-s_l^*)/c_l^*$. Now~\eqref{eq:N0} gives the first claim.

\emph{The lone arm, early split.} From here on normalize by $t_\Lg$, so that $0<\Delta<r_i$, and let $\varepsilon_1$ and $\varepsilon_2$ belong to $Z_\Lg$ and $S_\Lg$. If $Z_\Lg$ is a singleton its excess vanishes and its credit is nonnegative. If its last split $l$ satisfies $l\le i$, apply~\eqref{eq:proj1} at $j=i$ to the double suffix that created it, with $\Lambda\ge A$ and nearest representatives in both children. Per unit of the creation time the full credit is at least $a_i-1-2y-e_1-e_2\ge a_i-1-2\qb-2(H-1)\ge0$, and later single steps preserve this. In both cases the left side of the second claim is at most $2r_it_\Lg$.

\emph{The lone arm, late split.} Let the last split be $l>i$ and take the pair $(b,\kappa)$ supplied by the condition. Compare the two arms of the long fork at their origin under $\LW_l(b)$. For every $j\ge l$ they are separated through $L_it_\Lg$ in $D_j$, so we may keep full credit on $Z_\Lg$, worth $(b-1+\kappa)\varepsilon_1$ by Lemma~\ref{lem:bonus}, and the link $L_it_\Lg$. Put $Q=L_i\hat q$ and $\beta_0=\kappa+b-1\ge1$. Then
\[
  2d_i=2r_i-L_i\hat x_i,\qquad L_i\hat\psi_{l,b}=\frac{2Q}{\kappa+b}.
\]
We use nearest representatives for $Z_\Lg$ at level $i$, so it suffices to bound $2\Delta+\varepsilon_1$ by $2r_i+L_i\mathcal{E}_i$.

Suppose first that $0\le\Delta\le d_i$, which requires $d_i>0$. Take ordinary credit on $S_\Lg$; it fits below the link because $\diam_pS_\Lg<t_\Lg$, and its mean is nonnegative because $\xi b>1$. The comparison gives
\[
  2(1-\Delta)>L_i(1-\hat q)+\beta_0\varepsilon_1,\qquad\text{that is,}\qquad \beta_0\varepsilon_1<Q+2(d_i-\Delta).
\]
Hence $2\Delta+\varepsilon_1<2\Delta+(Q+2(d_i-\Delta))/\beta_0$. Because $\kappa+b\ge2$ we have $1-1/\beta_0\ge0$, so this affine function of $\Delta$ is nondecreasing and attains its maximum on $[0,d_i]$ at $\Delta=d_i$. Moreover $2\beta_0\ge\kappa+b$, and therefore
\[
  2\Delta+\varepsilon_1<\frac{Q+2d_i}{\beta_0}+2\Bigl(1-\frac1{\beta_0}\Bigr)\Delta\ \le\ 2d_i+\frac Q{\beta_0}\ \le\ 2d_i+\frac{2Q}{\kappa+b}=2r_i+L_i(\hat\psi_{l,b}-\hat x_i).
\]

Suppose next that $\max(0,d_i)\le\Delta\le r_i$, and put $u=\Delta-d_i$, so $0\le u\le\bar u:=r_i-d_i=L_i\hat x_i/2$. Now the cutoff $L_it_\Lg$ is admissible for $S_\Lg$, and
\[
  \kappa\varepsilon_1+(b-1)(\varepsilon_1+\varepsilon_2)<Q-2u,\qquad \varepsilon_1+\varepsilon_2\ge2u .
\]
Consequently $\varepsilon_1\le\pos{\min\{\psi^{(1)}(u),\psi^{(2)}(u)\}}$ with $\psi^{(1)}(u)=(Q-2u)/\beta_0$ and $\psi^{(2)}(u)=(Q-2bu)/\kappa$. The two lines cross at $u_0=Q/(2(\kappa+b))$, where both equal $2u_0$.
\begin{itemize}
\item If $u\le u_0$, then $\psi^{(1)}(u)\ge2u\ge0$ and $2u+\psi^{(1)}(u)$ is nondecreasing, so $2u+\varepsilon_1\le4u_0=L_i\hat\psi_{l,b}$.
\item If $u\ge u_0$, then $2u+\varepsilon_1\le\max\{2u,\ 2u+\psi^{(2)}(u)\}$. The first term is at most $2\bar u$. The second is affine in $u$, equals $4u_0$ at $u=u_0$, and at $u=\bar u$ equals $2\bar u+\psi^{(2)}(\bar u)\le2\bar u+L_i\psi_{l,b}(\hat x_i)$, since $\psi^{(2)}(\bar u)\le\psi^{(1)}(\bar u)$ there.
\end{itemize}
In all cases $2\Delta+\varepsilon_1\le2r_i+L_i\max\{0,\psi_{l,b}(\hat x_i),\hat\psi_{l,b}-\hat x_i\}$. The argument nowhere assumes $d_i\ge0$ or $u_0\le\bar u$.

\emph{Endpoints.} By~\eqref{eq:lsclaims} the net cost is at most $T+2f+N_0t_\Sh+(2r_i+L_i\mathcal{E}_i)t_\Lg$. If $\Lg=j$, we need
\[
  (1-g_i)(AT+L_it_j)\ \ge\ (1+N_0)T+(2+2r_i+L_i\mathcal{E}_i)t_j .
\]
At $t_j=T$ this is~\eqref{eq:lastsplit}. At the endpoint $t_j=t_\Lg=0$ it reads $a_i\ge1+N_0$, which holds because $a_i\ge1+2\qb+2(H-1)>1+2\qb\ge1+N_0$ by $H>1$ and $\qb\le2d$. Linearity covers the interval. If $\Lg=a$, we need
\[
  (1-g_i)(L_iT+At_j)\ \ge\ (1+N_0+2r_i+L_i\mathcal{E}_i)T+2t_j,
\]
which holds at $t_j=T$ and has slope $a_i-2<0$ in $t_j$.
\end{proof}

\paragraph{Computation on a grid of knots.}
To find $\mathcal{E}_i$ without inspecting all pairs of levels, fix a finite grid of knots $0=\hat x^{(0)}<\hat x^{(1)}<\cdots$. For each knot $\hat x^{(o)}$ and each level $l$, select one valid bonus pair with $\kappa+b\ge2$, and record the suffix maxima
\[
  M^{(1)}_{i,o}=\max_{l>i}\psi_{l,b}\bigl(\hat x^{(o)}\bigr),\qquad M^{(2)}_{i,o}=\max_{l>i}\hat\psi_{l,b},
\]
with empty maxima equal to $0$. Choosing any knot $\hat x^{(o)}\le\hat x_i$, the value $\mathcal{E}_i=\max\{0,M^{(1)}_{i,o},M^{(2)}_{i,o}-\hat x_i\}$ satisfies Condition~\ref{cond:lastsplit}, because $\psi_{l,b}$ is nonincreasing. Our certificate uses $107$ knots, namely the following integer multiples of $10^{-4}$: $0,10,\dots,140$; $142,144,\dots,230$; $240,250,\dots,500$; $550,600,\dots,1200$; and $1400,1600,\dots,2400$.

\subsection{The one-sided averaged test}\label{sec:onesided}

In the balanced test the multiplier $b_2$ for Triple~2 must exceed $3/2$ in order to cancel the excess of the short fork. Two observations allow a much smaller multiplier. First, the shared arm $Z_\Sh$ is present in both triples and can collect clipped credit from both laws. Second, the special arm $S_\Sh$ has full credit in Triple~2, so the last-split bonus can supply the missing rate, or else cap its excess.

\begin{condition}[One-sided averaged test]\label{cond:onesided}
There exist $\tau\in(0,1/2)$ and $\hat u_i\in[0,\qb-d]$ with the following properties. Put
\begin{gather*}
  b_1=\frac1\tau+\frac12,\qquad b_2=\bfl,\qquad \bar b=1+\frac\tau2+(1-\tau)b_2,\qquad \bar s=1-g_i-\bar bJ_i,\\
  \gamma^{(1)}=(1-\tau)(b_2-1),\qquad \kappa^*_i=\frac{1+\tau}{2(1-\tau)}-(b_2-1),\qquad
  E^*_\Sh=(1+\tau)d+(1+\tau-2\gamma^{(1)})\hat u_i .
\end{gather*}
\begin{enumerate}
\item[(i)] $b_1\ge\bfl$, $b_2<1/(1-\tau)+1/2$, and for $b\in\{b_1,b_2\}$ we have $bv_{i+1}\le1$ and $\Rt(b-1,A(1-g_i-bJ_i)-1)$.
\item[(ii)] For every primary level $l\le i$,
\begin{equation}\label{eq:caseA}
  \mathcal{K}_l\bigl(L_l(1-g_i-b_2J_i)-1,\,b_2\bigr)\ \ge\ \kappa^*_i .
\end{equation}
\item[(iii)] Either $\hat u_i=\qb-d$, or every primary level $l>i$ has a valid bonus pair $(b,\kappa)$ with
\begin{equation}\label{eq:caseB}
  \frac{A(g_l+bJ_l)}{2(\kappa+b)}\ \le\ \hat u_i .
\end{equation}
\item[(iv)] The three endpoint inequalities hold:
\begin{equation}\label{eq:onesided}
  \bar s(A+L_i)\ge3+(2-\tau)d_i+E^*_\Sh,\qquad
  \bar sA\ge1+(2-\tau)d_i^++E^*_\Sh,\qquad
  \bar sL_i\ge1+(2-\tau)d_i^+ .
\end{equation}
\end{enumerate}
\end{condition}

\begin{theorem}[One-sided last-split averaging]\label{thm:onesided}
Under Condition~\ref{cond:onesided}, no collision has first level $i$.
\end{theorem}

\begin{proof}
Recall that fork $a$ enters with effective time $T$ and effective slack $\dt_a=T-m_a$, also when $t_a<T=t_j$; Lemma~\ref{lem:dtilde} provides the cost, separation, contact, and cutoff bounds used below for whichever of $\Lg,\Sh$ is fork $a$.

Evaluate Triple~1 with probability $\tau$ under $\LW_i(b_1)$ and Triple~2 with probability $1-\tau$ under $\LW_i(b_2)$, using Lemma~\ref{lem:triples}. Both laws carry (C1) and (C2) by (i). Since $\tau b_1+(1-\tau)b_2=\bar b$, the mean demand is $\bar s(L_it_\Lg+At_\Sh)$. The base cost is $T+2f\le T+2t_j$. By Lemma~\ref{lem:longcharge} the net charge of the long fork is at most $(2-\tau)d_it_\Lg$. The inequality $b_2<1/(1-\tau)+1/2$ is equivalent to each of $\kappa^*_i>0$ and $\gamma^{(1)}<\tfrac{1+\tau}2$; in particular $E^*_\Sh\ge(1+\tau)d$. We show that the net charge of the short fork is at most $E^*_\Sh t_\Sh$.

If $\delta_\Sh<dt_\Sh$, take ordinary credit on $Z_\Sh$ in both triples and full credit on $S_\Sh$ in Triple~2. All have nonnegative mean, and the charge is at most $(1+\tau)\delta_\Sh<(1+\tau)dt_\Sh$.

Now let $\delta_\Sh\ge dt_\Sh$ and normalize by $t_\Sh$, so that $d\le\Delta<\qb$ and $2m_\Sh\le At_\Sh$. Let $\varepsilon_1$ and $\varepsilon_2$ belong to $S_\Sh$ and $Z_\Sh$, and put $u=\Delta-d\in[0,\qb-d]$, so that $\varepsilon_1+\varepsilon_2\ge2u$. In both~\eqref{eq:triple1} and~\eqref{eq:triple2} the arm $Z_\Sh$ admits clipped credit at the admissible cutoff $At_\Sh$. Its total credit coefficient is
\[
  \gamma^{(2)}=\tau(b_1-1)+(1-\tau)(b_2-1)=\Bigl(1-\frac\tau2\Bigr)+\gamma^{(1)}\ >\ \frac{1+\tau}2\ >\ \gamma^{(1)} .
\]
If $S_\Sh$ is a singleton, then $\varepsilon_1=0$ and the charge is at most $(1+\tau)(d+u)-2\gamma^{(2)}u\le(1+\tau)d$. Otherwise let $l$ be its last split.

\emph{Case A: $l\le i$.} The law $\LW_i(b_2)$ is supported on levels $j\ge i\ge l$, and $\bfl=b_2\le3/2<1+h_i$. By~\eqref{eq:caseA} and Lemma~\ref{lem:bonus}, the weighted full credit on $S_\Sh$ is at least $(1-\tau)(b_2-1+\kappa^*_i)\varepsilon_1=\tfrac{1+\tau}2\varepsilon_1$. The charge is at most $(1+\tau)(d+u)-\tfrac{1+\tau}2(\varepsilon_1+\varepsilon_2)\le(1+\tau)d$.

\emph{Case B: $l>i$.} In Triple~2 the full credit on $S_\Sh$ contributes at least $\gamma^{(1)}\varepsilon_1$, so the charge is at most $(1+\tau)(d+u)-\gamma^{(1)}\varepsilon_1-\gamma^{(2)}\varepsilon_2$. As $\gamma^{(2)}>\gamma^{(1)}\ge0$,
\[
  \gamma^{(1)}\varepsilon_1+\gamma^{(2)}\varepsilon_2\ \ge\ 2\gamma^{(1)}u+(\gamma^{(2)}-\gamma^{(1)})\pos{2u-\varepsilon_1}.
\]
Dropping the last term bounds the charge by $(1+\tau)d+(1+\tau-2\gamma^{(1)})u$, which suffices if $u\le\hat u_i$, and in particular whenever $\hat u_i=\qb-d$.

So let $u>\hat u_i$ and take the pair $(b,\kappa)$ from~\eqref{eq:caseB}. Make a separate comparison of $S_\Sh$ and $Z_\Sh$ at their origin under $\LW_l(b)$. For $j\ge l$ we have $D_j(S_\Sh,Z_\Sh)\ge Ap_i(S_\Sh,Z_\Sh)\ge At_\Sh$, directly if $\Sh=j$ and by Lemma~\ref{lem:dtilde}(ii) if $\Sh=a$. With full credit on $S_\Sh$, clipped credit at $At_\Sh$ on $Z_\Sh$, and link $At_\Sh$,
\[
  2(1-\Delta)>A(1-\hat q)+(b-1+\kappa)\varepsilon_1+(b-1)\varepsilon_2 .
\]
With $Q=A\hat q$ and $\varepsilon_1+\varepsilon_2\ge2u$ this yields $\varepsilon_1\le\bar\varepsilon(u):=\pos{Q-2bu}/\kappa$. At $u_0=Q/(2(\kappa+b))\le\hat u_i$ we have $\bar\varepsilon(u_0)=2u_0$. For $u\ge u_0$, therefore, $\bar\varepsilon(u)\le2u$ and the charge is at most
\[
  (1+\tau)d+(1+\tau-2\gamma^{(2)})u+(\gamma^{(2)}-\gamma^{(1)})\,\bar\varepsilon(u).
\]
This function is nonincreasing in $u$, and its value at $u_0$ is $(1+\tau)d+(1+\tau-2\gamma^{(1)})u_0\le E^*_\Sh$.

\emph{Endpoints.} It remains to check $\bar s(L_it_\Lg+At_\Sh)\ge T+2t_j+(2-\tau)d_it_\Lg+E^*_\Sh t_\Sh$. Both sides are affine in $t_j\in[0,T]$, and at $t_j=T$ the inequality is the first one in~\eqref{eq:onesided}. At $t_j=0$ it reads $\bar sA\ge1+E^*_\Sh$ if $\Lg=j$ and $\bar sL_i\ge1+(2-\tau)d_i$ if $\Lg=a$, which follow from the second and third inequalities.
\end{proof}

\begin{remark}
Because $b_2$ is the same at all levels and $\mathcal{K}_l(K,b_2)$ is nondecreasing in $K$, condition~\eqref{eq:caseA} for all pairs $l\le i$ follows from one inequality per level $l$: evaluate $\mathcal{K}_l$ at the smallest value of $1-g_i-b_2J_i$ over all $i\ge l$ using this test, and compare with the largest $\kappa^*_i$ over the same range. Likewise $\hat u_i$ can be taken as a suffix maximum over $l>i$ of the smallest available ratio in~\eqref{eq:caseB}, capped at $\qb-d$.
\end{remark}

This completes the exclusion of unsafe paths and hence the proof of Theorem~\ref{thm:growth}.

\section{The combination and its exact certificate}\label{sec:cert}

\subsection{Combining the inequalities}

Let positive weights $W_{\mathrm{gr}}$ and $W_4$ be attached to the two upper bounds on $\OPT$ in~\eqref{eq:greedy} and~\eqref{eq:four}. Let a finite family of admissible growth plans be given, plan $\mathfrak p$ having coefficient $\beta_{\mathfrak p}$ and positive weight $z_{\mathfrak p}$, and let a finite family of static cutoffs $g\in[0,1/3]$ carry positive weights $z_g$. For $x\in[0,1/2]$ define the \emph{deficit}
\begin{equation}\label{eq:deficit}
  \mathfrak d(x)=W_{\mathrm{gr}}(1-x)+W_4\Bigl[\frac47-\posb{x-\tfrac17}\Bigr]-\sum_{\mathfrak p}z_{\mathfrak p}\beta_{\mathfrak p}(x)-\sum_gz_g\beta^{\mathrm{st}}_g(x).
\end{equation}

\begin{lemma}[Combination]\label{lem:combine}
If $\mathfrak D\ge0$ and $\mathfrak d(x)\le\mathfrak D$ for all $x\in[0,1/2]$, then
\begin{equation}\label{eq:combine}
  \OPT\ \le\ \frac{\sum_{\mathfrak p}z_{\mathfrak p}+\sum_gz_g+\tfrac{24}{35}W_4+2\mathfrak D}{W_{\mathrm{gr}}+W_4}\,B .
\end{equation}
\end{lemma}

\begin{proof}
Add $W_{\mathrm{gr}}$ times the first inequality of~\eqref{eq:greedy}, $W_4$ times~\eqref{eq:four}, $z_{\mathfrak p}$ times~\eqref{eq:growth} for each plan, and $z_g$ times~\eqref{eq:static} for each cutoff. The result is
\[
  (W_{\mathrm{gr}}+W_4)\OPT\le\Bigl(\sum_{\mathfrak p}z_{\mathfrak p}+\sum_gz_g+\tfrac{24}{35}W_4\Bigr)B+\sum\mathfrak d(x)\,m .
\]
The last sum is at most $\mathfrak D\sum m\le2\mathfrak DB$ by Lemma~\ref{lem:two}.
\end{proof}

\begin{lemma}[Supremum of the deficit]\label{lem:sup}
Let $\mathcal J\subset[0,1/2]$ be the finite set consisting of $0$, $1/7$, $1/2$, all thresholds $g_i$ and all $\xs$ of the plans, and all static cutoffs. Then
\[
  \sup_{x\in[0,1/2]}\mathfrak d(x)=\max\Bigl(\{\mathfrak d(0)\}\cup\{\mathfrak d(y-):y\in\mathcal J\setminus\{0\}\}\cup\{\mathfrak d(y+):y\in\mathcal J\setminus\{1/2\}\}\Bigr).
\]
\end{lemma}

\begin{proof}
On each open interval between consecutive points of $\mathcal J$, the first two terms of~\eqref{eq:deficit} are affine, every static coefficient and every primary or final coefficient of a plan is constant, and every active term $-z_{\mathfrak p}\bint(x)$ is convex by Lemma~\ref{lem:concave}. Hence $\mathfrak d$ is convex there and is bounded by the larger of the one-sided limits at the endpoints. At each $y\in\mathcal J\setminus\{0\}$ every coefficient $\beta_{\mathfrak p}$ and $\beta^{\mathrm{st}}_g$ is left-continuous by~\eqref{eq:beta} and~\eqref{eq:static}, so $\mathfrak d(y)=\mathfrak d(y-)$.
\end{proof}

\subsection{The certified plans}

The certificate consists of $103$ growth plans and $15$ static cutoffs. The plans and weights were found by numerical optimization of~\eqref{eq:combine}; only the resulting rational data enter the proof. Each plan is specified by seven integers $(a,l,r,u,e,\xi_{100},b_{100})$:
\[
  A=\frac a{20000},\qquad L_h=\frac u{20000},\qquad \qb=d+\frac e{10^6},\qquad \xi=\frac{\xi_{100}}{100},
\]
\[
  \bfl=\frac{\lceil10^{11}/\xi\rceil+10^7}{10^{11}},\qquad \bmix=\max\{\bfl,b_{100}/100\}.
\]
The denominators $L_i$ are integer multiples $n/20000$. Starting from $n=u$ one steps down by $1$ while $n\le39000$ and by $2$ otherwise, always including the endpoints of the interval. If $l<r$, the grid is the union of the grids on $[a,l]$ and $[r,u]$; otherwise it is the grid on $[a,u]$.

The per-level data are generated by a fixed deterministic procedure that runs backwards from level $h$ to level $0$ in integer arithmetic on the scale $10^{-11}$. At each level the procedure
\begin{enumerate}
\item chooses $q_i$ by a short fixed-point iteration that places $h_i$ near $\gmax(q_ih_i)$;
\item proposes, for each of the four collision tests, a threshold $g_i$ together with the test parameter ($b\in\{1,b_{\mathrm{hi}}\}$ with $b_{\mathrm{hi}}\le3/2$, a value of $\tau$ found by bisection, or a knot of the grid), and keeps the test that permits the largest threshold;
\item lowers that threshold slightly and then checks, independently of the proposal, Conditions~\ref{cond:local} and~\ref{cond:threearm} and the chosen collision test at the final threshold;
\item chooses the weights $w_i,v_i$ by bisection for the smallest values passing~\eqref{eq:proj}, sets the rates to the largest admissible values rounded down, and checks Conditions~\ref{cond:local}, \ref{cond:proj}, and~\ref{cond:small};
\item records ten candidate bonus pairs with $b$ spread over $[\bfl,1+h_i]$ and updates the suffix envelopes of Sections~\ref{sec:lastsplit} and~\ref{sec:onesided}.
\end{enumerate}
Afterwards $H$ is set to the least value allowed by~\eqref{eq:Hcond}, rounded up, and Conditions~\ref{cond:global} and~\ref{cond:inter}, the plan-wide requirements of the last-split test, and~\eqref{eq:caseA} are checked. The fixed iteration counts of the proposal are part of the specification of the plans. No claim about their convergence is needed, because every hypothesis used in the proof of Theorem~\ref{thm:growth} is asserted on the final data.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Range & Quantity & Range\\
\midrule
$A$ & $[1.74175,\,1.8102]$ & $L_h$ & $[1.8543,\,2.091]$\\
$\qb$ & $[0.1147,\,0.1450]$ & $H$ & $[1.1477,\,1.1832]$\\
$\xi$ & $[0.68,\,0.78]$ & $\bmix$ & $[1.29,\,1.48]$\\
$g_h$ & $[0.0862,\,0.1875]$ & $\xs$ & $[0.2596,\,0.3209]$\\
$k$ & $[1.422,\,1.592]$ & levels per plan & $[2247,\,5565]$\\
$c_i$ & $[3.05,\,5.40]$ & $h_i$ & $[3.05,\,5.52]$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrrll@{}}
\toprule
Collision test & Levels & Plans & Thresholds $g_i$ & Parameter\\
\midrule
Last-split (Section~\ref{sec:lastsplit}) & $65{,}893$ & $93$ & $[0,\,0.027]$ & knot index in $[12,45]$\\
Direct (Section~\ref{sec:direct}) & $132{,}506$ & $99$ & $[0.012,\,0.069]$ & $b=1$ on $107{,}223$ levels\\
One-sided (Section~\ref{sec:onesided}) & $31{,}293$ & $103$ & $[0.044,\,0.084]$ & $\tau\in[0.166,\,0.499]$\\
Balanced (Section~\ref{sec:balanced}) & $249{,}340$ & $103$ & $[0.045,\,0.188]$ & $\tau\in[0.166,\,0.282]$\\
\bottomrule
\end{tabular}
\caption{Summary of the $103$ certified growth plans ($479{,}032$ primary levels). Decimal ranges are rounded outward.}\label{tab:plans}
\end{table}

Table~\ref{tab:plans} describes the plans. Within a typical plan the tests appear in the order listed: the last-split test at the smallest savings, where a large price surplus makes the bonus generous; then the direct test; then the one-sided averaged test in the transition region; and finally the balanced averaged test, where little tail remains. The condition $3k\ge4+2d$ holds on every plan with slack at least $0.008646$. The alternative coverage rate for $L_l\ge2$ is used on $33{,}929$ levels. The static cutoffs are $g=n/20000$ for $n=1370,1380,\dots,1510$.

\subsection{Exact evaluation}

In evaluating the one-sided limits of Lemma~\ref{lem:sup}, the verifier rounds every subtracted term $z_{\mathfrak p}\beta_{\mathfrak p}$ down to an integer. On the intermediate block it uses a lower bound $\gamma'\le\gamma(x)$ for the rate, which is legitimate because $\tfrac12-x/(2(\gamma+1))$ increases with $\gamma$. At the left limit at $\xs$ it uses the final coefficient $1/(2H)$, a lower bound by Condition~\ref{cond:inter}. Each computed value therefore dominates the corresponding limit of $\mathfrak d$, and Lemma~\ref{lem:sup}, applied to the exact function, bounds $\mathfrak d$ everywhere.

\begin{proposition}[Certified combination]\label{prop:cert}
With the data in the accompanying verifier,
\begin{gather*}
  W_{\mathrm{gr}}=679571073817,\qquad W_4=320428926183,\qquad W_{\mathrm{gr}}+W_4=10^{12},\\
  \sum_{\mathfrak p}z_{\mathfrak p}=1508791637554,\qquad \sum_gz_g=1473275258,\qquad
  \mathfrak D=\frac{5312854759101619}{65625000000},
\end{gather*}
all $103$ plans are admissible, $\mathfrak d\le\mathfrak D$ on $[0,1/2]$, and the factor in~\eqref{eq:combine} equals
\[
  \mainfrac=1.729987766967\ldots<\frac{173}{100}.
\]
\end{proposition}

\begin{proof}
The standalone program \texttt{verify\_bcr\_173.py}, written in pure Python and using only integer and exact rational arithmetic, reconstructs the plans, asserts every hypothesis of admissibility at each of the $479{,}032$ primary levels, and evaluates both one-sided limits at each of the $479{,}128$ points of $\mathcal J\setminus\{0\}$ as well as $\mathfrak d(0)$. Substituting the displayed values into~\eqref{eq:combine} gives the stated fraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Lemma~\ref{lem:combine} with Proposition~\ref{prop:cert}. The strict form $\OPT<\tfrac{173}{100}B$ holds whenever $B>0$.
\end{proof}

\section{Two structural obstructions}\label{sec:obstr}

We now delimit what the ingredients of this proof can achieve. The first obstruction concerns the combination of Section~\ref{sec:cert} as a whole, and the second concerns the prefix-stop maps behind the four-terminal bound. Neither is a lower bound on the integrality gap itself.

\subsection{A limit for the present family of inequalities}

\begin{lemma}[The $12/7$ threshold]\label{lem:lock}
Every admissible growth plan satisfies $A\ge12/7$ and $H\ge1+d$.
\end{lemma}

\begin{proof}
At level $0$ we have $L_0=A$, $d_0=d$, $r_0\ge d$, and every averaged mean of $1-g_j$ is at most $1$. Each of~\eqref{eq:direct}, \eqref{eq:balanced}, \eqref{eq:lastsplit}, and~\eqref{eq:onesided} therefore implies $2A\ge3+3d=6-\tfrac32A$: use $c_{\mathrm{dir}}\ge d$, $E^*_\Sh\ge(1+\tau)d$, and $N_0=3\qb-2d\ge d$. Hence $A\ge12/7$. In~\eqref{eq:Hcond} at $l=0$, the right side is at least $r_0$ in both cases, so $H\ge1+d$.
\end{proof}

For $A\in[12/7,2]$ and $x\in[0,1/2)$ define the idealized coefficient
\begin{equation}\label{eq:ideal}
  \beta^\circ_A(x)=\min\Bigl\{\frac1A,\ \max\Bigl\{\frac1{4-A},\ \frac{1-x}{4-\tfrac32A+Ax},\ \frac12-\frac{x(2-A)}{2A(1-2x)}\Bigr\}\Bigr\}.
\end{equation}
The three arguments of the maximum are, respectively, the final coefficient with $H=1+d$, the largest primary coefficient allowed by Condition~\ref{cond:threearm} with no tail cost, and the intermediate coefficient~\eqref{eq:bint} with $\qb=d$.

\begin{lemma}\label{lem:ideal}
If $\beta$ is the coefficient of an admissible plan with first denominator $A$, then $\beta(x)\le\beta^\circ_A(x)$ for all $x\in[0,1/2)$.
\end{lemma}

\begin{proof}
Clearly $\beta\le1/A$. For $x>\xs$, $\beta(x)=1/(2H)\le1/(4-A)$. For $x\le g_h$ let $i=i(x)$. Condition~\ref{cond:threearm} gives $(1-g_i)(A+L_i)\ge4-A/2$, that is, $1/L_i\le(1-g_i)/(4-\tfrac32A+Ag_i)$, and the right side decreases in $g_i\ge x$. For $g_h<x\le\xs$, the inequality $\Phi(\gamma)\ge\gamma d$ gives $\gamma(x)+1\le(A(1-x)-1)/d+1=A(1-2x)/(2d)$, and substituting into~\eqref{eq:bint} gives the third argument.
\end{proof}

\begin{theorem}[Obstruction for the combination]\label{thm:obstr1}
Consider the system of scalar inequalities in the unknowns $\OPT$, $B=1$, and a finitely supported nonnegative measure $\sum m\,\delta_x$ on $[0,1/2]$ consisting of $\sum m\le2$, the upper bounds on $\OPT$ in~\eqref{eq:greedy} and~\eqref{eq:four}, the lower bounds~\eqref{eq:static} for all $g\in[0,1/3]$, and the lower bounds $1\ge\sum\beta^\circ_A(x)\,m$ for all $A\in[12/7,2]$. This system has a solution with
\[
  \OPT=\frac{1109}{645}=1.7193798\ldots>\frac{12}7 .
\]
Consequently no nonnegative combination of these inequalities, and in particular no choice of admissible plans and weights in Lemma~\ref{lem:combine}, proves a factor below $1109/645$.
\end{theorem}

\begin{proof}
Put mass $m_0=136/129$ at $x=0$ and mass $m_1=104/129$ at $x_1=7/40$. Then $m_0+m_1=80/43<2$. The greedy bound equals $m_0+\tfrac{33}{40}m_1=1109/645$, and the four-terminal bound equals $\tfrac{24}{35}+\tfrac47m_0+\bigl(\tfrac47-\tfrac9{280}\bigr)m_1=2593/1505$, which is larger.

For a static cutoff $g<x_1$ the right side of~\eqref{eq:static} is at most $\tfrac58m_0+\tfrac5{12}m_1=385/387$. For $g\ge x_1$ it is at most $\tfrac58\cdot\tfrac{33}{40}\cdot\tfrac{80}{43}=165/172$.

Now fix $A\in[12/7,2]$. Since $\beta^\circ_A(0)=1/A$, it suffices to bound $m_0/A+m_1\beta^\circ_A(x_1)$ by $1$, treating each argument of the maximum separately.
\begin{enumerate}
\item The function $m_0/A+m_1/(4-A)$ is convex, with values $749/774$ at $A=12/7$ and $40/43$ at $A=2$.
\item The second argument equals $33/(160-53A)$ and reaches $1/A$ at $A=80/43$. On $[12/7,80/43]$ the function $m_0/A+33m_1/(160-53A)$ is convex, with values $4256/4257$ and $1$ at the endpoints. On $[80/43,2]$ we have $(m_0+m_1)/A\le1$.
\item The third argument equals $\tfrac{33}{52}-\tfrac7{26A}$, so the corresponding function is
\[
  \frac{33}{52}m_1+\frac{m_0-\tfrac7{26}m_1}A=\frac{66}{129}+\frac{108}{129A},
\]
which decreases from the value $1$ at $A=12/7$.
\end{enumerate}
The final assertion follows because every such combination is valid on this solution, using Lemma~\ref{lem:ideal} for admissible plans.
\end{proof}

\subsection{Prefix-stop maps}

Let $\mathsf S,\mathsf K,\mathsf R$ be positive constants with $\mathsf S\le\mathsf R$. A \emph{prefix-stop scheme} with these parameters assigns to every instance and every ultrametric $p$ on its terminals satisfying $c(E)\ge\mathsf K\,V_p(E)$ for $2\le|E|\le4$ a family of continuous, piecewise linear stops $U_i$ with $(\mathsf S/\mathsf R)\dist_i\le U_i\le\dist_i$, such that the prefix map of Proposition~\ref{prop:static} on the hierarchy with joins at heights $\mathsf S\,p_{ij}$ has norm at most the length of each segment. As in Section~\ref{sec:four}, such a scheme yields the coefficient $\mathsf S/\mathsf K$ on the priced ultrametric and the floor $\mathsf S/(2\mathsf R)$ on $\Ds$. A tip is \emph{active} at a point if its stop lies strictly below the height at which its path joins those of earlier terminals.

\begin{theorem}[Limits of prefix-stop schemes]\label{thm:obstr3}
Every prefix-stop scheme satisfies
\begin{equation}\label{eq:4S}
  4\mathsf S\ \le\ 2\mathsf R+\mathsf K .
\end{equation}
In particular, if $\mathsf K<4\mathsf S$ then $\mathsf S/(2\mathsf R)\le1/(4-\mathsf K/\mathsf S)$. Suppose in addition that the scheme excludes a fourth active tip using only the lower bound $U_i\ge(\mathsf S/\mathsf R)\dist_i$ on stops---specifically, that it has at most three active tips at every point, and that at the center of a uniform four-terminal star with edge length $3\mathsf K/4$ and all splits equal to $1$, a tip is active whenever its distance is below $\mathsf R$. Then $4\mathsf R\le3\mathsf K$ and $\mathsf K/\mathsf S\ge8/5$, and when $\mathsf K/\mathsf S=8/5$ the floor satisfies $\mathsf S/(2\mathsf R)\le5/12$. Thus the scheme of Appendix~\ref{app:static}, with $(\mathsf S,\mathsf K,\mathsf R)=(5,8,6)$, attains the smallest ratio $\mathsf K/\mathsf S$ in this class and the largest floor $5/12$ at that ratio.
\end{theorem}

\begin{proof}
If $\mathsf R\le\mathsf K/2$ or $\mathsf K\ge2\mathsf S$, then~\eqref{eq:4S} follows from $\mathsf S\le\mathsf R$. Assume $\mathsf K<2\mathsf S\le2\mathsf R$. Take two terminals joined by a path of length $\mathsf K$, set $p_{12}=1$, and attach to the midpoint of the path a pendant path of length $\mathsf R-\mathsf K/2$. At the point of the pendant path at distance $t-\mathsf K/2$ from the midpoint, both distances equal $t$. The total length occupied by the prefix map is $2\mathsf S-\min(U_1,\mathsf S)-\min(U_2,\mathsf S)$. At $t=\mathsf K/2$ we have $U_1+U_2\le\mathsf K$ and each $U_i\le\mathsf K/2<\mathsf S$; at $t=\mathsf R$ both stops are at least $\mathsf S$. The occupied length therefore decreases by at least $2\mathsf S-\mathsf K$. Since the absolute change of the total occupied length is at most the norm of the coordinate changes, $2\mathsf S-\mathsf K\le\mathsf R-\mathsf K/2$, which is~\eqref{eq:4S}. Rearranging $2\mathsf R\ge4\mathsf S-\mathsf K$ gives the bound on the floor.

For the second part take four terminals at the leaves of a star whose edges have length $3\mathsf K/4$, with $p_{ij}=1$ for all pairs. A set of $s\le4$ terminals has cost $3s\mathsf K/4\ge(s-1)\mathsf K$. At the center every distance is $3\mathsf K/4$. If $3\mathsf K<4\mathsf R$, all four tips would be active there. Hence $4\mathsf R\le3\mathsf K$, and~\eqref{eq:4S} gives $4\mathsf S\le\tfrac52\mathsf K$, that is, $\mathsf K/\mathsf S\ge8/5$. Substituting $\mathsf K/\mathsf S=8/5$ into the bound on the floor gives $5/12$.
\end{proof}

The additional hypothesis matches the mechanism of Lemma~\ref{lem:B-three} in Appendix~\ref{app:static}, which excludes a fourth active tip from the lower bound $U_i\ge(\mathsf S/\mathsf R)\dist_i$ alone (without ruling out schemes that deactivate a fourth tip by raising its stop above $(\mathsf S/\mathsf R)\dist_i$).

\section{Concluding remarks}\label{sec:concl}

Theorem~\ref{thm:main} brings the upper bound on the integrality gap of the bidirected cut relaxation on general graphs close to $12/7\approx1.7143$, the value that Paschmanns and Traub~\cite{PT26} established for instances in which a terminal spanning tree is optimal and identified as the limit of merge-plan-based dual growth. The same constant reappears inside our framework as the smallest admissible leading denominator (Lemma~\ref{lem:lock}). Theorem~\ref{thm:obstr1} indicates that further tuning of plans and weights within the present family can gain at most about $0.011$.

Several directions remain open. A sharper treatment of collisions, for instance one that uses all four anchors of two colliding forks, might lower the leading denominator or the charges at moderate savings. Components with five or more terminals could strengthen the second tree bound, provided a corresponding cut construction exists. It would also be valuable to replace the computer-generated certificate by a short analytic argument, and to obtain a polynomial-time algorithm matching the bound. Finally, going substantially below $12/7$ appears to require dual solutions of a different kind. On MST-optimal instances and for the ratio $H_\infty/B$ between the hypergraphic relaxation and BCR, our companion paper~\cite{Qian27bcra2} introduces such an approach---cross-height pricing with symmetric decay---to push the upper bound below $12/7$ and indeed below $\pi/2$ (to less than $1.56816654$), while also raising the lower bound to above $1.24287496$; whether an analogous construction can be combined with savings profiles to pass below $12/7$ for general graphs remains open.

\appendix

\section{Pricing and rounding with four-terminal components}\label{app:pricing}

This appendix proves Proposition~\ref{prop:pricing}. Notation is local. Let $N$ be a terminal set with $n=|N|\ge2$, terminal spanning tree cost $M'$, and connector costs $c'_S$; for $n=1$ take all quantities to be zero. For $U\subseteq N$ put $r_S(U)=\pos{|S\cap U|-1}$, and consider the linear program
\begin{equation}\label{eq:A-lp}
  J=\min\sum_{2\le|S|\le4}c'_S\,x_S\quad\text{subject to}\quad x\ge0,\qquad
  \sum_Sr_S(U)\,x_S\le|U|-1\quad(\varnothing\ne U\subseteq N),
\end{equation}
with equality required for $U=N$. The edges of a spanning tree on $N$ are feasible, and $x_S\le1$ by the constraint for $U=S$. We will produce an ultrametric $Y$ on $N$ with $V_Y(N)=J$ and $V_Y(S)\le c'_S$ for $2\le|S|\le4$, and a Steiner tree of cost at most $(3J+4M')/7$.

\subsection{The price tree}

The dual of~\eqref{eq:A-lp} has a free variable $a$ for the equality constraint and variables $z_U\ge0$ for proper subsets $U$ with $|U|\ge2$. It maximizes $(n-1)a-\sum_U(|U|-1)z_U$ subject to
\[
  (|S|-1)a-\sum_Ur_S(U)\,z_U\le c'_S\qquad(2\le|S|\le4).
\]

\begin{lemma}\label{lem:A-laminar}
Some optimal dual solution has laminar support $\{U:z_U>0\}$.
\end{lemma}

\begin{proof}
Each function $r_S$ is supermodular, because adding an element of $S$ increases it by $0$ or $1$ and the increment is nondecreasing in the set. Fix an optimal dual solution. Among optimal solutions whose $a$ and whose total weight $\sum z_U$ are no larger, minimize $\sum_U|U|(n-|U|)z_U$. The feasible region for this choice is compact, since optimality bounds $a$ from below. If two sets $U,U'$ in the support cross, transfer the weight $\min(z_U,z_{U'})$ from both to $U\cap U'$ and $U\cup U'$, discarding a singleton intersection and decreasing $a$ by that weight if the union is $N$. Supermodularity preserves feasibility, the objective is unchanged because $(|U|-1)+(|U'|-1)=(|U\cap U'|-1)+(|U\cup U'|-1)$, and the minimized sum decreases by $2|U\setminus U'|\,|U'\setminus U|$ times the transferred weight, a contradiction.
\end{proof}

\begin{lemma}\label{lem:A-price}
There is an ultrametric $Y$ on $N$ with $V_Y(N)=J$ and $V_Y(S)\le c'_S$ whenever $2\le|S|\le4$.
\end{lemma}

\begin{proof}
Adjoin $N$ and all singletons to a laminar optimal support. Give each internal node $U$ of the resulting tree the height $\eta_U=a-\sum_{W\supseteq U}z_W$, summed over proper weighted sets. Heights are nondecreasing toward the root. Let $b_U(S)$ be the number of children of $U$ meeting $S$, less one, floored at zero. Then $b_U(S)=r_S(U)-\sum_{V\text{ child of }U}r_S(V)$, and summation by parts shows that $\sum_Ub_U(S)\eta_U$ equals the left side of the dual constraint for $S$, and equals the dual objective $J$ for $S=N$.

Replace negative heights by zero. Given $S$, retain one element of $S$ in each maximal subtree of nonpositive height that $S$ meets, together with all elements of $S$ outside such subtrees. This leaves $b_U(S)$ unchanged at every node of positive height, and the retained set $S'$ has $b_U(S')=0$ at every node of nonpositive height. Hence $\sum_Ub_U(S)\pos{\eta_U}=\sum_Ub_U(S')\eta_U\le c'_{S'}\le c'_S$ if $|S'|\ge2$, and the sum is zero otherwise.

Let $Y$ be the ultrametric in which the distance between two terminals is the clamped height of their least common ancestor. Then $V_Y(S)=\sum_Ub_U(S)\pos{\eta_U}$. Clamping cannot decrease $V_Y(N)$ below $J$. It cannot increase it either: the clamped heights define a feasible dual solution, with $a$ equal to the top height and $z_U$ equal to the difference between the height of the parent of $U$ and that of $U$, whose objective is $V_Y(N)$.
\end{proof}

Applying the bound along chains shows that $Y$ is dominated by the bottleneck ultrametric of the instance.

\subsection{A packing lemma controlling completion costs}

Let $V$ be a finite-dimensional vector space and let $(E_j)$ be a finite list of nonzero subspaces of dimension at most $r$, where $r\in\{2,3\}$. Suppose weights $x_j\ge0$ satisfy
\begin{equation}\label{eq:A-P}
  \sum_jx_j\dim(E_j\cap W)\le\dim W\quad\text{for all subspaces }W\le V,\qquad \sum_jx_j\dim E_j=\dim V .
\end{equation}
Put $\Lambda=r-1+1/r$.

\begin{lemma}[Packing]\label{lem:A-pack}
There is a finite collection of outcomes with nonnegative masses summing to $\Lambda$, each outcome selecting a subcollection of the $E_j$ in direct sum with span $I$, such that each $j$ is selected on total mass exactly $x_j$ and
\begin{equation}\label{eq:A-Q}
  \int\dim(I\cap W)\ \le\ \dim W\qquad\text{for all }W\le V .
\end{equation}
Here and below $\int$ denotes the mass-weighted sum over outcomes, without normalization.
\end{lemma}

\paragraph{Flags and tight subspaces.}
For a flag $0=U_0<\cdots<U_m=V$ write $G_i(E)=\bigl((E\cap U_i)+U_{i-1}\bigr)/U_{i-1}$. Then $\sum_i\dim G_i(E)=\dim E$ and $G_i(E\cap W)\subseteq G_i(E)\cap G_i(W)$. For fixed $E$ the function $W\mapsto\dim(E\cap W)$ is supermodular, since $(E\cap W)+(E\cap Z)\subseteq E\cap(W+Z)$. Consequently, for any nonnegative combination of such functions that is bounded above by $\dim W$, the tight subspaces (those attaining equality) are closed under sums and intersections, and for tight $W,Z$ the displayed inclusion is an equality for every summand of positive weight.

Now fix a maximal flag of tight subspaces for such a combination and any tight subspace $W$. By maximality, at each step either $W\cap U_i\subseteq U_{i-1}$ or $(W\cap U_i)+U_{i-1}=U_i$. In the second case, equality in the inclusion for the tight pair $(W\cap U_i,U_{i-1})$ gives $G_i(E_j\cap W)=G_i(E_j)$ for every summand of positive weight. In the first case $G_i(E_j\cap W)=0$. We call this the \emph{tight-row dichotomy}.

\begin{proof}[Proof of Lemma~\ref{lem:A-pack}]
We induct on $\sum_j(\dim E_j-1)$ over the whole list. Only finitely many distinct constraints occur in~\eqref{eq:A-P}, and $x_j\le1$ by taking $W=E_j$, so the solutions form a polytope. Mixing the outcome collections of extreme points, we may assume that $x$ is an extreme point and, dropping zero weights, that all $x_j>0$. Choose a maximal flag of tight subspaces for~\eqref{eq:A-P} and put $d_i=\dim U_i-\dim U_{i-1}$. By the tight-row dichotomy every tight constraint, restricted to the support, is a sum of the rows $j\mapsto\dim G_i(E_j)$. These rows span a space of dimension equal to the number of columns, so there are at most $m$ columns and the columns are linearly independent.

\emph{Pure columns.} Call a column \emph{pure} if exactly one $G_i(E_j)$ is nonzero. At most one pure column occupies a given step. If all columns are pure, there is exactly one per step, with $\dim E_j=d_i$ and $x_j=1$. They are independent by the flag. Select all of them on mass $1$ and nothing on mass $\Lambda-1$. This covers the base of the induction.

Otherwise some impure column has weight $x\ge1/r$. Indeed, if $p$ columns are pure, they contribute at most the sum of the $d_i$ of their steps to $\sum_jx_j\dim E_j=\sum_id_i$. The remaining at most $m-p$ columns, each of dimension at most $r$, must contribute at least $m-p>0$.

\emph{Splitting.} Replace $V$ by $\bigoplus_iU_i/U_{i-1}$ and each $E_j$ by $\bigoplus_iG_i(E_j)$. In each summand~\eqref{eq:A-P} holds, by subtracting the tight constraint at $U_{i-1}$ from the constraint at the preimage of a subspace of $U_i/U_{i-1}$. In the direct sum it suffices to test product subspaces $\bigoplus_iW_i$: for an arbitrary subspace, passing to the product of its successive images along the coordinate flag preserves its dimension and can only increase its intersections with product subspaces.

A solution for the product columns yields one for the original columns. Independence of the images in every quotient implies independence of the selected subspaces, and the successive images of a selected span contain the sums of the images and therefore equal them by dimension. Testing~\eqref{eq:A-Q} on the product of the images of $W$ gives~\eqref{eq:A-Q} at $W$.

In the product problem, split the chosen impure column $B_0$, of dimension $k$ and weight $x$, into its nonzero components in the individual summands, each with weight $x$. This preserves~\eqref{eq:A-P} on product tests and strictly decreases the induction parameter. Apply the induction hypothesis and remove the pieces of $B_0$ from every outcome. All spans are product subspaces, and the pieces were independent of the retained span $I$, so on every product test
\[
  \int\dim(I\cap W)+x\dim(B_0\cap W)\le\dim W .
\]
(Splitting along the summands is essential; splitting a two-dimensional component inside one summand into lines would not justify this step.) The inequality extends to arbitrary $W$ as before, with equality at $W=V$.

\emph{Reinsertion.} Reinsert the whole column $B_0$ on total mass $u\in[0,x]$, maintaining
\begin{equation}\label{eq:A-R}
  \int\dim(I\cap W)+(x-u)\dim(B_0\cap W)\ \le\ \dim W,
\end{equation}
where the spans $I$ now include inserted copies. Each outcome whose span is independent of $B_0$ may be divided between keeping it and inserting $B_0$. Maximize $u$ subject to~\eqref{eq:A-R}; this is a linear program with finitely many distinct constraints. Suppose the maximum satisfies $u<x$, and choose a maximal flag of tight subspaces for~\eqref{eq:A-R}, with maps again denoted $G_i$ and $B_i=G_i(B_0)$. This flag need not respect the product structure.

Subtracting the tight constraint at $U_{i-1}$ from the constraint at $U_{i-1}+(B_0\cap U_i)$, the difference of the intersection dimensions for a span $I$ is exactly $\dim(G_i(I)\cap B_i)$. Outcomes containing $B_0$ contribute $\dim B_i$ each, and the reservation contributes $(x-u)\dim B_i$. Summing over $i$,
\[
  \int_{\text{without }B_0}\ \sum_i\dim(G_i(I)\cap B_i)\ \le\ (1-x)k .
\]
Hence the mass of outcomes without $B_0$ on which all these intersections vanish is at least $\Lambda-u-(1-x)k\ge x-u>0$, because $k-(k-1)x\le r-(r-1)/r=\Lambda$. Pick such an outcome of positive mass. Then $I\cap B_0=0$.

Inserting $B_0$ there preserves every tight constraint of~\eqref{eq:A-R}. Indeed both $I$ and $B_0$ carry positive weight in~\eqref{eq:A-R}, so by the tight-row dichotomy, for any tight $W$ the images $G_i(I\cap W)$ and $G_i(B_0\cap W)$ are full on the same steps and zero on the others. On a full step $G_i(I+B_0)=G_i(I)\oplus B_i$, and on a zero step $G_i(W)=0$. Summing dimensions, $\dim((I+B_0)\cap W)=\dim(I\cap W)+\dim(B_0\cap W)$. All other constraints have positive slack, so transferring a small positive mass increases $u$, a contradiction. Thus $u=x$, and~\eqref{eq:A-R} becomes~\eqref{eq:A-Q}.
\end{proof}

\subsection{Rounding}

\begin{lemma}\label{lem:A-round}
There is a Steiner tree for $N$ of cost at most $(3J+4M')/7$.
\end{lemma}

\begin{proof}
Let $V\subseteq\mathbb R^N$ be the space of vectors with coordinate sum zero, and for each $S$ let $E_S\subseteq V$ consist of the vectors supported on $S$, so $\dim E_S=|S|-1$. We check that an optimal solution of~\eqref{eq:A-lp} satisfies~\eqref{eq:A-P} for every subspace $W\le V$. Consider the images of the standard basis vectors in $\mathbb R^N/W$. They span a space of dimension $n-\dim W$, and none vanishes. Choose a basis among them and partition $N$ according to the last nonzero coordinate with respect to this basis. There are $n-\dim W$ nonempty parts, and representatives of distinct parts have linearly independent images. The image of $E_S$ therefore has dimension at least the number of parts meeting $S$, less one, which gives
\[
  \dim(E_S\cap W)\le\sum_{P\text{ a part}}r_S(P).
\]
Summing the constraints of~\eqref{eq:A-lp} over the parts yields~\eqref{eq:A-P}.

Apply Lemma~\ref{lem:A-pack} with $r=3$, so $\Lambda=7/3$. In each outcome buy the connectors of the selected sets and complete by a minimum spanning tree of the quotient. For a threshold $\theta$, let $W_\theta$ be spanned by the differences of terminals at bottleneck distance at most $\theta$, and put $d=\dim V$. Then $d-\dim(I+W_\theta)$ is the number of components, less one, after the selected sets are joined. Since $\int\dim I=d$, inequality~\eqref{eq:A-Q} gives
\[
  \int\bigl[d-\dim(I+W_\theta)\bigr]=\Lambda d-d-\Lambda\dim W_\theta+\int\dim(I\cap W_\theta)\le(\Lambda-1)(d-\dim W_\theta).
\]
Integrating over $\theta$, the total completion cost is at most $(\Lambda-1)M'$, while the total purchase cost is $J$. Some outcome costs at most the average $J/\Lambda+(1-1/\Lambda)M'=(3J+4M')/7$.
\end{proof}

\section{The prefix-stop map}\label{app:static}

Notation in this appendix is local. We work on the metric graph of an instance, write $d_i$ for the distance from the current point to terminal $i$, $d(x,y)$ for the distance between points, and $p_{ij}$ for the value of an ultrametric $p$, called the \emph{split} of $i$ and $j$. For a finite vector $z$ put
\[
  \mathcal N(z)=\max\Bigl(\sum_kz_k^+,\ \sum_k(-z_k)^+\Bigr)=\max_J\Bigl|\sum_{k\in J}z_k\Bigr| .
\]
The \emph{heights} of a set of terminals are the edge weights of its minimum spanning tree under $p$; inserting terminals in any order and recording each one's least split to its predecessors produces the same multiset. The open (closed) ball of radius $a$ about $i$ is $\{l:p_{il}<a\}$ ($\{l:p_{il}\le a\}$).

\begin{theorem}\label{thm:static}
Let $p$ be an ultrametric on the terminal set $\mathcal R$ such that
\begin{equation}\label{eq:B1}
  c(E)\ \ge\ 8\,V_p(E)\qquad\text{whenever }2\le|E|\le4 .
\end{equation}
Consider the hierarchy tree of $p$ with leaves at height $0$ and joins at heights $5p_{ij}$. There are continuous, piecewise linear, $1$-Lipschitz functions $U_i$ on the metric graph with $\tfrac56d_i\le U_i\le d_i$ such that the following holds. For each $i$ take the path descending from the top of the hierarchy toward $i$ and stopping at height $U_i$, and let the coordinate of each hierarchy edge be the length occupied on it by the union of these paths. Then along every segment the vector of coordinate changes has norm $\mathcal N$ at most the length of the segment. In particular $B\ge5V_p(\mathcal R)$.
\end{theorem}

In the parameters of Theorem~\ref{thm:obstr3} this is $(\mathsf S,\mathsf K,\mathsf R)=(5,8,6)$. Terminals at split zero may be merged into one label whose distance is the distance to the nearest member; every application of~\eqref{eq:B1} can then use realizing members of distinct classes. We therefore assume all splits are positive.

\subsection{Definition of the stops}

For a triple of labels with heights $H\ge h$ put $F=8H+12h$. Let $m_i(h)$ be the least distance $d_l$ over the open ball of radius $h$ about $i$. For a distinguished label $i$ and competitors $j,k$ define
\begin{equation}\label{eq:B2}
\begin{gathered}
  A_{i;jk}=\tfrac12(F-d_j-d_k),\qquad C_{i;jk}=\tfrac12\bigl(F-m_i(h)-\max(d_j,d_k)\bigr),\\
  E_{i;jk}(y)=\max_{x:\ A_{i;jk}(x)\ge4h}\bigl\{A_{i;jk}(x)-d(x,y)\bigr\},\qquad
  Z_i=\max\Bigl(0,\ \max_{j,k}\min(E_{i;jk},C_{i;jk})\Bigr).
\end{gathered}
\end{equation}
The set $\{x:A_{i;jk}(x)\ge4h\}$ is the \emph{source} of the triple; triples with empty source are omitted. We call $\min(A_{i;jk},C_{i;jk})$ the \emph{raw minimum}. Since $A_{i;jk}$ is $1$-Lipschitz, $E=A$ on the source and $E\le A$ everywhere. Next put
\begin{equation}\label{eq:B3}
\begin{gathered}
  P_{ij}=\tfrac14(3d_i+8p_{ij}-d_j),\qquad
  W_{ij}=\min\Bigl(P_{ij},\ \tfrac12\bigl(d_i+8p_{ij}-\min(4p_{ij},Z_j)\bigr)\Bigr),\\
  U_i=\max\Bigl(\tfrac56d_i,\ \tfrac12(d_i+Z_i),\ \max_{j\ne i}W_{ij}\Bigr).
\end{gathered}
\end{equation}
The second entry of $W_{ij}$ is at least $\tfrac12(d_i+4p_{ij})$.

All these functions are continuous, piecewise linear, and $1$-Lipschitz. For $E_{i;jk}$, the source meets each edge in a finite union of closed intervals, and off the source the maximum is attained at a boundary point of the source. On the source,~\eqref{eq:B1} gives $d_i+d_j+d_k\ge8(H+h)=F-4h$, so $2A\le d_i+4h$ and, as $A\ge4h$, $A\le d_i$. Transport preserves $E\le d_i$. The pair inequality $d_i+d_j\ge8p_{ij}$ gives $P_{ij}\le d_i$. Hence
\begin{equation}\label{eq:B4}
  \tfrac56d_i\ \le\ U_i\ \le\ d_i .
\end{equation}

It is convenient to write each candidate for $U_i$ as $\tfrac12(u+q)$ with $u=d_i$ and to call $q$ its \emph{potential}. The singleton potential is $\tfrac23u$, and for $v=d_j$ and $a=p_{ij}$ the pair potential is
\begin{equation}\label{eq:B6}
  B_{ij}=\min\Bigl\{\tfrac12(u+8a-v),\ 8a-\min(4a,Z_j)\Bigr\}.
\end{equation}
We call the first entry the \emph{ordinary} pair potential.

\subsection{Active tips}

At each point order the labels by increasing distance, breaking ties by a fixed rule.

\begin{lemma}\label{lem:B5}
If $i$ is earliest in the closed ball of radius $a=p_{ij}$ about $j$, then
\begin{equation}\label{eq:B5}
  U_i\le\max(5a,U_j),\qquad\text{and}\qquad U_j<5a\ \Longrightarrow\ U_i<5a .
\end{equation}
\end{lemma}

\begin{proof}
Write $u=d_i\le v=d_j$. The singleton entry of $i$ is at most that of $j$. For a pair entry of $i$ with a competitor outside the ball, replacing $i$ by $j$ keeps the split and does not decrease the entry. With a competitor inside the ball, the entry is at most $\tfrac14(2u+8a)\le W_{ji}$.

Consider a triple contributing to $Z_i$. If $h>a$, replace $i$ by $j$; heights, source, and open ball are unchanged. If $h\le a$, keep the triple when it contains $j$, and otherwise insert $j$ and remove a label $l$ of the triple closest to $j$, say at split $e$. Inserting $j$ adds the height $e$ and removing $l$ deletes a height at most $e$, so both sorted heights weakly increase. The new smaller height is at most $a$ if $i$ remains. If $i$ is the removed label, then both other labels have split at least $a$ from $j$, including the case of a tie at exactly $a$; inserting $j$ adds height $a$ and removing $i$ deletes height $a$, so the heights are unchanged and the smaller one is still at most $a$. Make $j$ the distinguished label. Any removed label had distance at least $u$, so the sorted competitor distances do not increase; the old $m_i(h)$ equals $u$ and the new one is at most $v$. Thus the new $A$ is at least the old one and the new $C$ is smaller by at most $\tfrac12(v-u)$. On the new source, the increase of the leading distance from $u$ to $v$ compensates. Off the new source, the old entry is below $4a$, so the old stop it induces is strictly below $\tfrac12(v+4a)\le\max(\tfrac56v,5a)\le\max(U_j,5a)$.
\end{proof}

Let the \emph{insertion height} $a_i$ of $i$ be its least split to an earlier label, or the top split for the first label. By~\eqref{eq:B5}, applied to the earliest label of the corresponding ball, the length added by $i$ is $\pos{5a_i-U_i}$. Call $i$ \emph{active} if this is positive. Any two active labels have both stops strictly below five times their split: for the earlier one, either it has a predecessor within that split or~\eqref{eq:B5} applies. On open pieces where the order is fixed and all functions are affine, the tips of active labels move on distinct hierarchy edges.

\begin{lemma}\label{lem:B-three}
At most three labels are active. If an active label has a predecessor in some open ball about it, then the earliest label of that ball is active. In particular, when exactly two labels are active, each is earliest in its open ball at their split.
\end{lemma}

\begin{proof}
Suppose four labels with heights $H\ge h\ge b$ are active, and insert a closest pair first. Each distance is less than six times every split incident to that label, so the four distances sum to less than $6(2b+h+H)\le8(b+h+H)$, contradicting~\eqref{eq:B1}. For the second claim apply~\eqref{eq:B5} at the split between the two labels; the earliest label has a stop below five times that split and no predecessor in the open ball.
\end{proof}

\subsection{A four-label comparison}

\begin{lemma}\label{lem:B7}
Let $i,j$ be active at split $a$, with $j$ earliest in its open ball of radius $a$, and write $u=d_i$, $v=d_j$. Consider a triple $i;k,l$ contributing to $Z_i$ and not containing $j$.
\begin{enumerate}
\item[(i)] If a competitor lies in the open ball of radius $a$ about $j$, replace a competitor closest to $j$ by $j$. The entry is then at most the raw minimum of the new triple, whose smaller height is at most $a$. If this raw minimum is at least $4a$, the new triple is on its source and attains it.
\item[(ii)] Otherwise the entry is at most $u+v-8a$, which is strictly below both $4a$ and $\tfrac12(u+8a-v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The replaced competitor has distance at least $v$. As in Lemma~\ref{lem:B5} both heights weakly increase, and the open ball defining $m_i$ can only grow, so the new $A$ and $C$ dominate the old ones.

(ii) Adding $j$ increases $V_p$ of the triple by $a$. For a source point $x$ of $i;k,l$ put $t=d(x,y)$ and $s=d_k(x)+d_l(x)$. Joining $i,j$ at $y$, joining $k,l$ at $x$, and connecting $x$ to $y$, we get from~\eqref{eq:B1} and the source condition
\[
  u+v+t+s\ge F-4h+8a,\qquad s\le F-8h .
\]
Using $t\ge F-4h+8a-u-v-s$,
\begin{equation}\label{eq:B7}
  \tfrac12(F-s)-t\ \le\ u+v-8a-\tfrac12(F-8h-s)\ \le\ u+v-8a .
\end{equation}
The comparisons follow from $u,v<6a$.
\end{proof}

\subsection{Two active labels}

Let only $i$ and $j$ be active, rescale so that $p_{ij}=1$, and write $u=d_i$, $v=d_j$, both below $6$. The mutual pair potential exceeds the singleton potential, since $\tfrac23u<4$ and $\tfrac u3+v<8$.

\begin{lemma}\label{lem:B8}
$2U_i-u=\max(B_{ij},Z_i)$.
\end{lemma}

\begin{proof}
Suppose a third label $k$ has $B_{ik}>\max(B_{ij},Z_i)$. Put $w=d_k$, $c=p_{ik}$, $b=p_{jk}$, and $P=\tfrac12(u+8c-w)\ge B_{ik}$.

\emph{Case $c<1$.} Then $w\ge u$, so $P\le4c<4$ and $B_{ij}=\tfrac12(u+8-v)$. Hence $w<v-8(1-c)$ and $v-u>8(1-c)$, and both $u+v$ and $v+w$ are below $12-8(1-c)\le8+4c$. The triple $i;j,k$ has $F=8+12c$, lies on its source, and satisfies $A\ge P$ and $C\ge A$, contradicting $P>Z_i$.

\emph{Case $c,b\ge1$.} Then $c=b$, and $P>B_{ij}$ gives $w<8(c-1)+\max(u,v)$. So $v+w<8c+4$ and the triple $i;j,k$, with $F=8c+12$, is on its source. Also $A>P$ because $u+v<12$. If $w\ge v$, then $2C\ge F-u-w>2P$. If $u\le w<v$, then $C\ge A$. If $w<\min(u,v)$, the triples for both $i$ and $j$ are on their sources and give potentials at least $\tfrac12(F-u-v)$, whence $U_i+U_j\ge F/2\ge10$, which is impossible.

\emph{Case $b<1$.} Then $c=1$ and $w\ge v$, so $P\le\tfrac12(u+8-v)$. Thus the second entry of $B_{ij}$ is binding and at least $4$, which forces
\begin{equation}\label{eq:B9}
  u>w,\qquad 2Z_j>8-u+w\ge8-u+v .
\end{equation}
It suffices to show $Z_k\ge Z_j$. Take a triple attaining $Z_j$, with heights $H'\ge h'$. If $h'>b$, substituting $k$ for $j$ changes nothing. Let $h'\le b$. By Lemma~\ref{lem:B7}(ii) with the roles of $i$ and $j$ exchanged, the triple contains a competitor $l$ in the open unit ball about $i$, so $p_{jl}=1$; call the other competitor $m$. Because $h'\le b<1=p_{jl}$, the smaller height $h'$ must join $m$ to either $j$ or $l$, which forces $H'=1$ and places $m$ in one of the two open unit balls (about $j$ or about $i$). Since $i$ and $j$ are earliest in their open unit balls and $u>w\ge v$, we have $d_l\ge u$ and $d_m\ge v$. The raw bound gives
\[
  8-u+w<2Z_j\le8+12h'-d_l-d_m\le8+12b-u-v,
\]
so $v+w<12b$, $v<6b$, and $u+v<6+6b\le8+4b$. Hence the triple $k;i,j$ is on its source and its $A$ is at least $Z_j$. Its value $2C=8+12b-u-m_k(b)$ is at least $2Z_j$ if $d_m\ge w$ or $p_{km}<b$. Otherwise $d_m<w<u$, so $m$ lies in the ball about $j$, $p_{jm}=h'$, and $p_{km}=b$. Applying~\eqref{eq:B1} to $\{j,k,l,m\}$, with heights $1,b,h'$,
\[
  2Z_j\le8+12h'-d_l-d_m\le v+w-8b+4h'\le v+w-4b,
\]
which with~\eqref{eq:B9} contradicts $u+v<8+4b$.
\end{proof}

Now assume $u\le v$, so that $B_{ij}=\tfrac12(u+8-v)\le4\le B_{ji}$. Whenever $Z_i\ge4$ is selected, Lemma~\ref{lem:B7} provides a triple containing $j$ that attains it through its raw minimum, with $m_i(h)=u$. The possible derivatives of $U_i$ along a segment are then
\begin{equation}\label{eq:B10}
  \tfrac14(2u'-v'-w'),\qquad \tfrac14(u'-v'),\qquad \tfrac14(u'-w'),
\end{equation}
and likewise with the labels exchanged.

If $Z_i\ge4$, then $U_i$ moves as in~\eqref{eq:B10}, and $U_j$ moves according to the analogous list or, through the constant potential $B_{ji}=4$, with derivative $\tfrac12v'$. For each pairing and each choice of signs, the sum of absolute coefficients in every subset sum is at most one. If $Z_i<4$, then $Z_j\le B_{ji}$. Otherwise a triple $j;i,k$ attaining $Z_j$ would have $A_{j;ik},C_{j;ik}>4$; as $C_{j;ik}=\min(A_{i;jk},A_{k;ij})$, all three values of $A$ exceed $4$, giving $Z_i>4$. In this branch the potentials are $\max(\tfrac12(u+8-v),Z_i)$ and $\min(\tfrac12(v+8-u),8-Z_i)$. Therefore
\begin{equation}\label{eq:B11}
  U_i+U_j=\tfrac12(u+v+8),
\end{equation}
whence $|U_i'+U_j'|\le1$; together with the individual bounds $|U_i'|,|U_j'|\le1$ this gives $\mathcal N(U_i',U_j')\le1$.

\subsection{Three active labels}

Let $i,j$ be a closest pair among the three active labels, rescaled to split $1$, and let $k$ be at split $H\ge1$. Write $u=d_i\le v=d_j$ and $w=d_k$, with $i$ earlier than $j$ in case of a tie. By Lemma~\ref{lem:B-three}, $i$ and $j$ are earliest in their open unit balls, $k$ is earliest in its open ball of radius $H$, and $i$ is earliest in its open ball of radius $H$. We have $u,v<6$ and $w<6H$.

Put $F=8H+12$. All orientations of the triple $\{i,j,k\}$ are on their sources, since any two distances sum to less than $6+6H\le F-8$, and all give the same potential $\tfrac12(F-\text{sum of the two largest distances})$. If $v\ge w$, then $U_j\ge F/4\ge5$. Hence $w>v$, and with $z=\tfrac12(F-v-w)$ we have
\begin{equation}\label{eq:B12}
  z>4,\qquad w-v>8(H-1),\qquad v<8-2H,\qquad H>1 .
\end{equation}
Indeed $\tfrac12(v+z)<5$ gives the second inequality, $w<6H$ then gives the third, and $\tfrac12(w+z)<5H$ gives the fourth.

\begin{lemma}\label{lem:B13}
$2U_i-u=2U_j-v=z$ and $2U_k-w=\max(z,8H-z)$.
\end{lemma}

\begin{proof}
\emph{Triples for $i$ and $j$.} By Lemma~\ref{lem:B7} at split $1$ it suffices to bound raw minima of triples $\{i,j,l\}$. Let $r=d_l$ and let $F'$ be the corresponding constant. Each raw minimum is at most $\tfrac12(F'-v-r)$, using $m_j(h')=v$ for $j$, so we need $r\ge w+F'-F$. If $l$ lies in the open ball of radius $H$ about $k$, then $r\ge w$ and $F'=F$. Otherwise let $e$ be the least split from $l$ to the three active labels, which is its split to the close pair. Then $F'=8\max(1,e)+12\min(1,e)\le8e+12$. By~\eqref{eq:B1},
\[
  r\ge8(1+H+e)-u-v-w,\qquad u+v+2w<12+12H\le8+16H,
\]
so $r\ge w+8(e-H)\ge w+F'-F$. Thus $Z_i=Z_j=z$.

\emph{Triples for $k$.} Apply Lemma~\ref{lem:B7} with the pair $k,i$ at split $H$. The bound $w+u-8H$ in (ii) is below $z$, because $2u+v+3w<3(8-2H)+18H=24+12H\le F+16H$. For a triple $\{k,i,l\}$ the raw minimum is at most $\tfrac12(F'-w-r)$, so we need $r\ge v+F'-F$. If $l$ lies in the open unit ball about $j$, then $r\ge v$ and $F'=F$. Otherwise $e$ is also the least split from $l$ to $\{k,i\}$, and
\[
  F'-F=8(e-1)+4(\min(H,e)-1),\qquad u+2v+w<3(8-2H)+6H=24\le8(1+H+e)-(F'-F).
\]
Apply~\eqref{eq:B1} again. Thus $Z_k=z$.

\emph{Pairs for $i$ and $j$.} Their mutual potentials are at most $4$, since the opposite $Z$ is at least $4$. The same holds for a competitor in either open unit ball: in one's own ball by earliestness, and in the opposite ball because the competitor inherits potential at least $z$ by substitution in $\{i,j,k\}$. For a competitor in the open ball of radius $H$ about $k$, the ordinary potential is at most $\tfrac12(v+8H-w)\le z$ by $2v<12$. For any other competitor the split to both close labels is $e$ and $r\ge w+8(e-H)$ gives the same bound.

\emph{Pairs for $k$.} The pair with $i$ has ordinary potential at least $8H-z$, by $u+v<12$, and second entry $\max(4H,8H-z)$. Competitors in the two open unit balls give at most this second entry by inheritance. Inside the open ball of radius $H$ about $k$ every pair potential is at most $4H$. For any other competitor put $c=p_{kl}\ge H$; then $e\ge1$, and $e=c$ if $c>H$. Since $u+v+2w<2(8-2H)+12H=16+8H\le8(1+H+e)-8(c-H)$, inequality~\eqref{eq:B1} gives $r\ge w+8(c-H)$ and the ordinary potential is at most $4H$.

Finally the singleton potentials are below $4$ for $i,j$ and below $4H$ for $k$.
\end{proof}

Four times the derivatives of the three stops are
\[
  2u'-v'-w',\qquad v'-w',\qquad\text{and}\qquad w'-v'\ \text{ or }\ 3w'+v' .
\]
In either case every subset sum has absolute coefficient sum at most four.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:static}]
Subdivide each segment into finitely many pieces on which the order of labels is fixed and every stop is affine. Identities that persist on a piece may be differentiated. With one active tip the Lipschitz bound suffices; with two or three, the computations above, whose finitely many sign patterns are also checked by the verifier, bound $\mathcal N$ of the tip speeds by one. For the final claim, note that at terminal $i$ we have $U_i=0$ and $U_j\ge\tfrac56d_j\ge\tfrac{20}3p_{ij}>5p_{ij}$ for $j\ne i$. Deleting the coordinates on the path to the root and applying Lemma~\ref{lem:coords} gives $B\ge5V_p(\mathcal R)$.
\end{proof}

{\small
\bibliographystyle{plainnat}
\bibliography{refs}

\begin{thebibliography}{35}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Agrawal et~al.(1995)Agrawal, Klein, and Ravi]{AKR95}
Ajit Agrawal, Philip Klein, and R.~Ravi.
\newblock When trees collide: An approximation algorithm for the generalized
  {Steiner} problem on networks.
\newblock \emph{SIAM Journal on Computing}, 24\penalty0 (3):\penalty0 440--456,
  1995.
\newblock \doi{10.1137/S0097539792236237}.

\bibitem[Alimi et~al.(2026)Alimi, Byrka, and {\L}ukasiewicz]{ABL26}
Morteza Alimi, Jaros{\l}aw Byrka, and Krzysztof {\L}ukasiewicz.
\newblock Rounding the bidirected cut relaxation for {Steiner} forest below
  two.
\newblock arXiv:2612.47077, December 2026.

\bibitem[Byrka et~al.(2013)Byrka, Grandoni, Rothvoss, and Sanit{\`a}]{BGRS13}
Jaros{\l}aw Byrka, Fabrizio Grandoni, Thomas Rothvoss, and Laura Sanit{\`a}.
\newblock {Steiner} tree approximation via iterative randomized rounding.
\newblock \emph{Journal of the ACM}, 60\penalty0 (1):\penalty0 1--33, 2013.
\newblock \doi{10.1145/2432622.2432628}.

\bibitem[Byrka et~al.(2024)Byrka, Grandoni, and Traub]{BGT24}
Jaros{\l}aw Byrka, Fabrizio Grandoni, and Vera Traub.
\newblock The bidirected cut relaxation for {Steiner} tree has integrality gap
  smaller than 2.
\newblock In \emph{Proceedings of the 65th IEEE Annual Symposium on Foundations
  of Computer Science (FOCS)}, pages 730--753, 2024.
\newblock \doi{10.1109/FOCS61266.2024.00052}.

\bibitem[Byrka et~al.(2026{\natexlab{a}})Byrka, Grandoni, and Traub]{BGT26}
Jaros{\l}aw Byrka, Fabrizio Grandoni, and Vera Traub.
\newblock The bidirected cut relaxation for {Steiner} tree has integrality gap
  smaller than 2.
\newblock \emph{SIAM Journal on Computing}, 55\penalty0 (5):\penalty0
  FOCS24--487--FOCS24--533, 2026{\natexlab{a}}.
\newblock \doi{10.1137/24M1717725}.

\bibitem[Byrka et~al.(2026{\natexlab{b}})Byrka, Grandoni, and Traub]{BGTF26}
Jaros{\l}aw Byrka, Fabrizio Grandoni, and Vera Traub.
\newblock On the bidirected cut relaxation for {Steiner} forest.
\newblock \emph{Mathematical Programming}, 2026{\natexlab{b}}.
\newblock \doi{10.1007/s10107-026-02407-4}.

\bibitem[Chakrabarty et~al.(2010)Chakrabarty, K{\"o}nemann, and
  Pritchard]{CKP10}
Deeparnab Chakrabarty, Jochen K{\"o}nemann, and David Pritchard.
\newblock Hypergraphic {LP} relaxations for {Steiner} trees.
\newblock In \emph{Integer Programming and Combinatorial Optimization (IPCO)},
  pages 383--396, 2010.
\newblock \doi{10.1007/978-3-642-13036-6_29}.

\bibitem[Chakrabarty et~al.(2011)Chakrabarty, Devanur, and Vazirani]{CDV11}
Deeparnab Chakrabarty, Nikhil~R. Devanur, and Vijay~V. Vazirani.
\newblock New geometry-inspired relaxations and algorithms for the metric
  {Steiner} tree problem.
\newblock \emph{Mathematical Programming}, 130\penalty0 (1):\penalty0 1--32,
  2011.
\newblock \doi{10.1007/s10107-009-0299-0}.

\bibitem[Chiang(2026)]{Chiang26}
I-Fei Chiang.
\newblock Simplex lower bounds and hypergraphic comparisons for the bidirected
  cut relaxation of {Steiner} tree.
\newblock Zenodo, \doi{10.5281/zenodo.25230380}, December 2026.

\bibitem[Chleb{\'i}k and Chleb{\'i}kov{\'a}(2008)]{CC08}
Miroslav Chleb{\'i}k and Janka Chleb{\'i}kov{\'a}.
\newblock The {Steiner} tree problem on graphs: Inapproximability results.
\newblock \emph{Theoretical Computer Science}, 406\penalty0 (3):\penalty0
  207--214, 2008.
\newblock \doi{10.1016/j.tcs.2008.06.046}.

\bibitem[Edmonds(1967)]{Edm67}
Jack Edmonds.
\newblock Optimum branchings.
\newblock \emph{Journal of Research of the National Bureau of Standards,
  Section B: Mathematics and Mathematical Physics}, 71B\penalty0 (4):\penalty0
  233--240, 1967.
\newblock \doi{10.6028/jres.071B.032}.

\bibitem[Feldmann et~al.(2016)Feldmann, K{\"o}nemann, Olver, and
  Sanit{\`a}]{FKOS16}
Andreas~Emil Feldmann, Jochen K{\"o}nemann, Neil Olver, and Laura Sanit{\`a}.
\newblock On the equivalence of the bidirected and hypergraphic relaxations for
  {Steiner} tree.
\newblock \emph{Mathematical Programming}, 160\penalty0 (1--2):\penalty0
  379--406, 2016.
\newblock \doi{10.1007/s10107-016-0987-5}.

\bibitem[Fulkerson(1974)]{Ful74}
D.~R. Fulkerson.
\newblock Packing rooted directed cuts in a weighted directed graph.
\newblock \emph{Mathematical Programming}, 6\penalty0 (1):\penalty0 1--13,
  1974.
\newblock \doi{10.1007/BF01580218}.

\bibitem[Goemans and Myung(1993)]{GM93}
Michel~X. Goemans and Young-Soo Myung.
\newblock A catalog of {Steiner} tree formulations.
\newblock \emph{Networks}, 23\penalty0 (1):\penalty0 19--28, 1993.
\newblock \doi{10.1002/net.3230230104}.

\bibitem[Goemans and Williamson(1995)]{GW95}
Michel~X. Goemans and David~P. Williamson.
\newblock A general approximation technique for constrained forest problems.
\newblock \emph{SIAM Journal on Computing}, 24\penalty0 (2):\penalty0 296--317,
  1995.
\newblock \doi{10.1137/S0097539793242618}.

\bibitem[Goemans et~al.(2012)Goemans, Olver, Rothvo{\ss}, and
  Zenklusen]{GORZ12}
Michel~X. Goemans, Neil Olver, Thomas Rothvo{\ss}, and Rico Zenklusen.
\newblock Matroids and integrality gaps for hypergraphic {Steiner} tree
  relaxations.
\newblock In \emph{Proceedings of the 44th Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 1161--1176, 2012.
\newblock \doi{10.1145/2213977.2214081}.

\bibitem[Hougardy and Pr{\"o}mel(1999)]{HP99}
S.~Hougardy and Hans~J{\"u}rgen Pr{\"o}mel.
\newblock A 1.598 approximation algorithm for the {Steiner} problem in graphs.
\newblock In \emph{Proceedings of the Tenth Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 448--453, 1999.

\bibitem[Hwang et~al.(1992)Hwang, Richards, and Winter]{HRW92}
F.~K. Hwang, D.~S. Richards, and P.~Winter.
\newblock \emph{The {Steiner} Tree Problem}, volume~53 of \emph{Annals of
  Discrete Mathematics}.
\newblock North-Holland, 1992.

\bibitem[Hyatt-Denesik et~al.(2026)Hyatt-Denesik, {Jabal Ameli}, and
  Sanit{\`a}]{HJS26}
Dylan Hyatt-Denesik, Afrouz {Jabal Ameli}, and Laura Sanit{\`a}.
\newblock Finding almost tight witness trees.
\newblock \emph{Mathematical Programming}, 2026.
\newblock \doi{10.1007/s10107-026-02328-2}.

\bibitem[Karpinski and Zelikovsky(1997)]{KZ97}
Marek Karpinski and Alexander Zelikovsky.
\newblock New approximation algorithms for the {Steiner} tree problems.
\newblock \emph{Journal of Combinatorial Optimization}, 1\penalty0
  (1):\penalty0 47--65, 1997.
\newblock \doi{10.1023/A:1009758919736}.

\bibitem[K{\"o}nemann et~al.(2011)K{\"o}nemann, Pritchard, and Tan]{KPT11}
Jochen K{\"o}nemann, David Pritchard, and Kunlun Tan.
\newblock A partition-based relaxation for {Steiner} trees.
\newblock \emph{Mathematical Programming}, 127\penalty0 (2):\penalty0 345--370,
  2011.
\newblock \doi{10.1007/s10107-009-0289-2}.

\bibitem[Kou et~al.(1981)Kou, Markowsky, and Berman]{KMB81}
L.~Kou, G.~Markowsky, and L.~Berman.
\newblock A fast algorithm for {Steiner} trees.
\newblock \emph{Acta Informatica}, 15\penalty0 (2):\penalty0 141--145, 1981.
\newblock \doi{10.1007/BF00288961}.

\bibitem[Li et~al.(2026)Li, Zeng, Zhang, and Zhang]{LZZZ26}
Aaron Li, Jason Zeng, Ian Zhang, and Shaohuan Zhang.
\newblock An improved {Steiner} tree approximation algorithm.
\newblock arXiv:2612.27841, December 2026.

\bibitem[Lu and An(2026)]{LA26}
Guanhao Lu and Kun An.
\newblock The integrality gap of the bidirected cut relaxation for {Steiner}
  forest is less than two.
\newblock arXiv:2612.40262, December 2026.

\bibitem[Paschmanns and Traub(2026)]{PT26}
Paul Paschmanns and Vera Traub.
\newblock The bidirected cut relaxation for {Steiner} tree: Better integrality
  gap bounds and the limits of moat growing.
\newblock arXiv:2602.19879, 2026.

\bibitem[Pr{\"o}mel and Steger(2000)]{PS00}
Hans~J{\"u}rgen Pr{\"o}mel and Angelika Steger.
\newblock A new approximation algorithm for the {Steiner} tree problem with
  performance ratio 5/3.
\newblock \emph{Journal of Algorithms}, 36\penalty0 (1):\penalty0 89--101,
  2000.
\newblock \doi{10.1006/jagm.2000.1086}.

\bibitem[Qian(2027)]{Qian27bcra2}
Jing Qian.
\newblock Tighter bounds for the {Steiner} tree bidirected cut relaxation:
  Below $\pi/2$ for {MST}-optimal instances and the hypergraphic relaxation,
  and a $1.242874$ lower bound.
\newblock Preprint, accompanying code and certificates at
  \url{https://github.com/Civitasmass/steiner-bcr-bounds}, January 2027.

\bibitem[Rajagopalan and Vazirani(1999)]{RV99}
Sridhar Rajagopalan and Vijay~V. Vazirani.
\newblock On the bidirected cut relaxation for the metric {Steiner} tree
  problem.
\newblock In \emph{Proceedings of the Tenth Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 742--751, 1999.

\bibitem[Robins and Zelikovsky(2005)]{RZ05}
Gabriel Robins and Alexander Zelikovsky.
\newblock Tighter bounds for graph {Steiner} tree approximation.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 19\penalty0
  (1):\penalty0 122--134, 2005.
\newblock \doi{10.1137/S0895480101393155}.

\bibitem[Traub and Zenklusen(2025)]{TZ25}
Vera Traub and Rico Zenklusen.
\newblock Better-than-2 approximations for weighted tree augmentation and
  applications to {Steiner} tree.
\newblock \emph{Journal of the ACM}, 72\penalty0 (2), 2025.
\newblock \doi{10.1145/3722101}.

\bibitem[Vats(2026)]{Vats26}
Jagrit Vats.
\newblock Breaking the $6/5$ and $73/60$ integrality gap barriers for the
  bidirected cut relaxation of {Steiner} tree via partition-lattice simplex
  embeddings.
\newblock Zenodo, \doi{10.5281/zenodo.24632275}, November 2026.

\bibitem[Vicari(2020)]{Vic20}
Robert Vicari.
\newblock Simplex based {Steiner} tree instances yield large integrality gaps
  for the bidirected cut relaxation.
\newblock arXiv:2002.07912, 2020.

\bibitem[Wong(1984)]{Wong84}
Richard~T. Wong.
\newblock A dual ascent approach for {Steiner} tree problems on a directed
  graph.
\newblock \emph{Mathematical Programming}, 28\penalty0 (3):\penalty0 271--287,
  1984.
\newblock \doi{10.1007/BF02612335}.

\bibitem[Zelikovsky(1993)]{Zel93}
A.~Z. Zelikovsky.
\newblock An 11/6-approximation algorithm for the network {Steiner} problem.
\newblock \emph{Algorithmica}, 9\penalty0 (5):\penalty0 463--470, 1993.
\newblock \doi{10.1007/BF01187035}.

\bibitem[Zelikovsky(1996)]{Zel96}
Alexander Zelikovsky.
\newblock Better approximation bounds for the network and {Euclidean} {Steiner}
  tree problems.
\newblock Technical Report CS-96-06, University of Virginia, 1996.

\end{thebibliography}
}

\end{document}